\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[hmargin=.90in,vmargin=.83in,headheight=14pt,headsep=17pt,footskip=26pt]{geometry}
\usepackage[hidelinks]{hyperref}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\1}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\AtBeginDocument{\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\newcommand{\Real}{\operatorname{Re}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Prob}{\mathbb P}

\newcommand{\calE}{\mathcal E}
\newcommand{\calP}{\mathcal P}

\hypersetup{pdftitle={A sharp restricted isometry estimate for the discrete Fourier transform},
             pdfauthor={Mark Lewko}}
\begin{document}
\title{A sharp restricted isometry estimate\\ for the discrete Fourier transform}
\author{Mark Lewko}
\date{}
\begin{abstract}
We prove that $O(s\log N)$ random rows of the $N\times N$
discrete Fourier matrix suffice for restricted isometry of order
$s$. This gives the conjectured order of sampling for uniform
recovery and improves the bound $O(s\log(2s)\log(2eN/s))$ of
Burstein, Iosevich and Krause. For fixed $0<\varepsilon<1/4$ and $A>0$,
the number of rows needed for distortion at most $\varepsilon$ with
probability at least $1-N^{-A}$ is of order $s\log N$ with
replacement and $\min\{N,s\log N\}$ without replacement, for
every $2\le s\le N$. The previous bound is sharp for the Walsh
matrix when $s=\sqrt{N}$. The proof uses a counting estimate
for the frequencies of trigonometric polynomials with large values.
\end{abstract}
\maketitle
\vspace{-10pt}
\section{Introduction}

Let \(G=\Z/N\Z\), \(N\ge2\), and put \(e(t)=\exp(2\pi{\rm i}t)\).
Choose rows \(\xi_1,\ldots,\xi_m\) of the Fourier matrix
\((e(-x\xi/N))_{\xi,x\in G}\) and divide by \(\sqrt m\). The resulting
matrix has the \emph{restricted isometry property} of order \(s\)
with constant \(\eps\) if
\begin{equation}\label{rip}
 (1-\eps)\|y\|_2^2\le
 \frac1m\sum_{j=1}^m\left|\sum_{x\in G}y_x e(-x\xi_j/N)\right|^2
 \le (1+\eps)\|y\|_2^2
\end{equation}
for every complex vector \(y\) with at most \(s\) nonzero entries.

\begin{theorem}\label{main}
Let \(0<\eps<1/4\), \(A>0\) and \(2\le s\le N\). Choose \(m\)
rows independently, each row having probability \(1/N\) at
each choice. If
\[
                         m\ge C_{\eps,A}s\log N,
\]
then with probability at least \(1-N^{-A}\), \eqref{rip} holds
simultaneously for all such \(y\). Conversely, to attain this
probability one needs \(m\ge c_A s\log N\).

For a random set of \(m\) distinct rows, all such sets being equally
likely, the corresponding sufficient and necessary bounds are
\(m\ge\min\{N,C_{\eps,A}s\log N\}\) and \(m\ge c_A\min\{N,s\log N\}\),
respectively.
\end{theorem}

The lower bounds hold for every \(N\), including prime \(N\), at
the stated probability of success. For \(s=1\) a single row suffices.

In 2004 Cand\`es, Romberg and Tao \cite{crt} proved that a given
\(s\)-sparse vector can be recovered from \(O(s\log N)\) random
Fourier coefficients with high probability. The exceptional set
can depend on the vector. The restricted isometry estimates of
Cand\`es and Tao \cite{ct,ctu} give recovery of all such vectors
from the same sample. For this uniform problem Theorem~\ref{main}
gives the order of sampling conjectured in the discussion of
Problem~3.2 in Rudelson and Vershynin \cite{rv}.

The table gives sufficient numbers of rows for fixed distortion.
We suppress constants and differences in the sampling models
and probabilities of success.

\begin{center}
\small
\renewcommand{\arraystretch}{1.19}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\hline
 & General \(s\) & \(s\asymp\sqrt N\)\\
\hline
\noalign{\vskip 1.7pt}
Cand\`es and Tao \cite{ctu} &
 \(s\log^6 N\) & \(\sqrt N\log^6 N\)\\
Rudelson and Vershynin \cite{rv} &
 \(s\log N\log^2(2s)\log(2s\log(2N))\) & \(\sqrt N\log^4 N\)\\
Cheraghchi, Guruswami and Velingker \cite{cgv} &
 \(s\log^3(2s)\log N\) & \(\sqrt N\log^4 N\)\\
Bourgain \cite{bourgain} &
 \(s\log(2s)\log^2 N\) & \(\sqrt N\log^3 N\)\\
Haviv and Regev \cite{hr} &
 \(s\log^2(2s)\log N\) & \(\sqrt N\log^3 N\)\\
Burstein, Iosevich and Krause \cite{bik} &
 \(s\log(2s)\log(2eN/s)\) & \(\sqrt N\log^2 N\)\\
\noalign{\vskip 1.7pt}
\hline
\noalign{\vskip 1.7pt}
Theorem~\ref{main} &
 \(s\log N\) & \(\sqrt N\log N\)\\
\noalign{\vskip 1.7pt}
\hline
\end{tabular*}
\end{center}

For \(s\asymp N^\alpha\), with \(0<\alpha<1\) fixed, the
improvement over \cite{bik} is a factor of order \(\log N\).
For \(s\asymp\log N\) the improvement is a factor of order
\(\log\log N\).

The last two rows of the table can be compared for the same
choice of \(m\le N/2\) distinct rows and the same class of vectors.
Burstein, Iosevich and Krause \cite[Theorem~1.6]{bik} allow the
more general hypothesis \(\|y\|_1\le\sqrt s\|y\|_2\). The upper
bound in Theorem~\ref{main} holds for this class as well, as
we show at the end of Section~\ref{sumerrors}.

Bandeira, Lewis and Mixon \cite[Theorem~16]{blm} proved that
\(m\gtrsim s\log N\) independent samples are necessary even for
probability \(2/3\) when \(s\) is sufficiently large and divides
\(N\). Their argument uses the subgroup of order \(s\). For
the probability in Theorem~\ref{main} an interval of \(s\)
consecutive frequencies gives the lower bound without any
divisibility assumption.

The estimates of \cite{rv}, \cite{hr} and \cite{bik} hold for
every \(N\times N\) matrix with orthogonal columns and entries
of modulus one. To see why an improvement requires more
information about the matrix, take \(N=2^{2d}\) and consider
the Walsh matrix
\[
       \big((-1)^{x\cdot\xi}\big)_{x,\xi\in\mathbb F_2^{2d}} .
\]
By a theorem of B{\l}asiok, Lopatto, Luh, Marcinek and Rao
\cite{bllmr}, with probability tending to one
\(c\sqrt N\log^2N\) random rows annihilate a nonzero vector
supported on at most \(\sqrt N\) points. Thus the bound of \cite{bik}
is sharp in this generality when \(s=\sqrt N\).

To see the distinction between the two groups, consider the
sum of the characters in a subgroup of order \(s\). Its modulus
is \(s\) on a proportion \(1/s\) of the group and zero elsewhere.
In \(\Z/N\Z\) there is just one subgroup of each order dividing
\(N\). In \(\mathbb F_2^{2d}\) there are at least \(2^{d^2}\)
subgroups of order \(2^d\). We will need a quantitative form of
this distinction for sums over arbitrary sets of frequencies.

For \(X\subseteq G\) write
\[
  \chi_x(\xi)=e(-x\xi/N),\qquad F_X=\sum_{x\in X}c_x\chi_x,
                    \qquad |c_x|\le1 .
\]
Write \(I\) for the average on \(G\) and put \(L=\log(2N)\).
Suppose that \(|X|=n\) and \(|F_X|\ge n/2\) at \(N/(2n)\)
or more points, as is the case for the subgroups just considered.
Expanding the fourth moment and using orthogonality gives
\[
 n^3/32\le I|F_X|^4\le
 |\{(x_1,x_2,x_3,x_4)\in X^4:x_1+x_2=x_3+x_4\}|.
\]
By the Balog--Szemer\'edi--Gowers theorem \cite{rs} a subset \(A\) of
\(X\) of size comparable to \(n\) satisfies \(|A-A|\lesssim n\).
In Section~\ref{relations}, following Raghavan \cite{rag},
we give a family of \(N^{O(1)}\) sets of size \(O(n)\),
depending only on \(N,n\), one of which contains at least
\(cn\) points of \(A\). Here we use, in particular, that a
subgroup of a cyclic group is determined by its order. Thus
at a cost of \(O(\log N)\) bits we can reduce the number of
possibilities for each of \(cn\) frequencies from \(N\) to
\(O(n)\).

The fourth moment estimate deteriorates rapidly as we lower
the height \(n/2\). The following proposition is what we use
at an arbitrary height \(u\). We say that a set can be
specified with \(b\) bits if it belongs to a given family of
at most \(2^b\) sets. We call the set a list of possible
frequencies and the number of bits its cost.

\begin{prop}\label{input}
Let \(1\le n\le N\), \(u>0\), and let \(Q\) be larger than
an absolute constant. Suppose that \(|X|\le n\) and
\[
                  I(|F_X|^2\1_{\{|F_X|\ge u\}})>ne^{-Q}.
\]
There is a set \(M\subseteq G\) such that, writing \(w=|M\cap X|\),
\begin{equation}\label{one}
 w\gtrsim u^2/n,\qquad w\ge n e^{-O(Q)},\qquad
 |M|\le we^{O(Q)},\qquad
 \text{bits needed to specify } M\lesssim w n Q L/u^2 .
\end{equation}
The family may depend on \(N,n,u,Q\) alone.
\end{prop}

We specify \(M\) without specifying \(M\cap X\). For
\(u=\sqrt{knQ}\) the cost per point of \(M\cap X\) is
\(O(L/k)\). This is also the cost per point of describing
disjoint progressions of length \(k\) by their initial terms
and common differences.
For \(Q\ge L\) we can simply take \(M=G\), since
\(|X|\ge ne^{-Q}\) by Parseval and \(|X|\ge u\).
We show in Section~\ref{concentration} that
Proposition~\ref{input} fails for the Walsh system.

We first explain the use of Proposition~\ref{input} in the
sampling argument. Burstein, Iosevich and Krause \cite{bik}
approximate a sum at successively smaller heights. At a point
where the approximation is poor one changes a probability
distribution on the frequencies. The decrease in relative
entropy bounds the number of changes over all heights together.
If the frequencies lie on a given list of size \(Cn\), the
initial relative entropy in this argument is bounded by an
absolute constant. Starting with all \(N\) frequencies can
cost a factor of order \(\log(N/n)\). For \(n\) comparable
to \(\sqrt N\) this is precisely the logarithm we wish to save.

There are two difficulties in using the proposition to shorten
the list. First, if very little of the square integral is above
a given height, the proposition tells us very little about the
frequencies. We have to show that the contribution at a somewhat
larger height is small also on the sample, even when the
frequencies are chosen after the sample. This is the content
of Proposition~\ref{tailsampling} below. In
Section~\ref{differences} we illustrate the argument for sets
with small difference set. Choosing several elements of such a
set and fixing their differences leaves many possibilities for
the first element. We use this fact to obtain an inequality
of the form \(\mathcal K\le C+\mathcal K/2\) for the best
constant \(\mathcal K\) in the sampling estimate.

Secondly, even when the proposition applies, using it afresh
for each value of \(Q\) would introduce another logarithmic
loss. In Sections~\ref{decomp} and~\ref{sumerrors} we arrange
that a list obtained for one value of \(Q\) can be used when
passing to the next. The fourth moment estimate of
Section~\ref{fourth} is used to bound the number of additional
choices. This completes the deduction of Theorem~\ref{main}
from Proposition~\ref{input} and its refinement,
Lemma~\ref{refinement}.

The proof of the deterministic estimates starts in
Section~\ref{maxchoice}. We first obtain sets which can be
specified with the required number of bits but are too large.
To reduce their size we use the same argument on the set of
points where the Fourier transform is large. An approximation
there, followed by Fourier inversion, gives a smaller set of
possible frequencies. The difficulty is to repeat this
procedure without losing the saving in the number of choices.

Throughout the paper \(c,C\) denote positive absolute constants
which may change from line to line, \(U\lesssim V\) means \(U\le CV\),
and subscripts indicate additional dependence. Logarithms are
natural unless a base is indicated. We write \(\1_E\) for the
indicator of \(E\) and \(|E|\) for the cardinality of a finite
set \(E\).

\medskip
\noindent\textit{Acknowledgments and AI usage.}
I directed the investigation and made suggestions concerning
both the mathematics and the exposition. In the course of a
series of conversations with me, ChatGPT (OpenAI) found the
argument presented here and drafted the paper. Claude (Anthropic)
reviewed the argument and suggested revisions.

\section{Lower bounds and the Walsh system}\label{concentration}

We first prove the lower bounds in Theorem~\ref{main}.
It suffices to give one polynomial with \(s\) or fewer frequencies
for which the probability that \eqref{rip} fails is at least
\(\tfrac12 e^{-Cm/s}\). For distinct rows we may assume
\(m\le N/12\), since otherwise the lower bound already holds.

Suppose first that \(s\ge36\). Take
\[
 P(\xi)=s^{-1/2}\sum_{x=0}^{s-1}e(-x\xi/N),\qquad
 E=\{\xi:|\xi|\le 4N/s\},
\]
where \(|\xi|\) is the least absolute value of a representative.
The geometric sum gives \(|P(\xi)|\le N/(2\sqrt s|\xi|)\)
for \(\xi\ne0\). Hence
\[
 |E|\le 9N/s,\qquad
 \frac1N\sum_{\xi\notin E}|P(\xi)|^2
 \le\frac{N}{2s}\sum_{j>4N/s}j^{-2}\le\frac16 .
\]
At each choice the conditional probability of missing \(E\),
given that the preceding choices missed it, is at least
\(1-18/s\). Thus all the points miss \(E\) with probability
at least \((1-18/s)^m\ge e^{-36m/s}\). Given this event
each point is equally likely to be any element of \(G\setminus E\).
The conditional expectation of the sample mean of \(|P|^2\)
is therefore at most \(2/9\), and with conditional probability
at least \(1/2\) the lower inequality in \eqref{rip} fails.
For \(2\le s<36\) take \(P(\xi)=(1+e(-\xi/N))/\sqrt2\).
We have \(|P(\xi)|^2\ge3/2\) for \(|\xi|\le N/6\), and
all the points lie in this interval with probability at
least \(12^{-m}\) if \(N\) is sufficiently large. In this event
the upper inequality in \eqref{rip} fails. Thus in either case
the desired probability of success requires
\(\tfrac12 e^{-Cm/s}\le N^{-A}\), or
\(Cm/s\ge A\log N-\log 2\). This proves the lower bounds for
large \(N\). For bounded \(N\) use \(m\ge1\) and decrease \(c_A\).

When \(s\) divides \(N\) one can use a polynomial supported
in frequency on the subgroup \(H\) of order \(s\). Write
\(H^\perp=\{\xi\in G:e(x\xi/N)=1\text{ for all }x\in H\}\).
For \(a\in G\) orthogonality gives
\begin{equation}\label{subgroup}
   \left|s^{-1/2}\sum_{x\in H}e(xa/N)e(-x\xi/N)\right|^2
                   =s\1_{a+H^\perp}(\xi).
\end{equation}
Thus the sample must meet each of the \(s\) cosets of \(H^\perp\).
Bandeira, Lewis and Mixon \cite[Theorem~16]{blm} combined this observation
with the general lower bound for restricted isometry to show
that \(m\gtrsim s\log N\) is necessary for independent sampling
when \(s\) is sufficiently large and divides \(N\), even if we
ask for probability \(2/3\).

The identity \eqref{subgroup} holds also for the Walsh system
\(\{(-1)^{x\cdot\xi}:x\in\mathbb F_2^n\}\), where \(N=2^n\).
Taking \(n=2d\), the graphs of the linear maps from
\(\mathbb F_2^d\) to itself give \(2^{d^2}\) different subgroups
of order \(2^d\). For restricted isometry of this order the
sample must meet every coset
of every one of their annihilators.
More generally, B{\l}asiok, Lopatto, Luh, Marcinek and Rao
\cite[Theorem~3.1]{bllmr} proved that for \(s=2^k\) and
\(\min(k,n-k)\ge12\log_2 n\), if each row is chosen independently
with probability \(p\) and \(pN\le cs\log s\log(N/s)\), then with
probability tending to one the kernel contains a nonzero vector
supported on at most \(s\) points.

This implies the assertion in the introduction for a prescribed
number \(m\) of distinct rows. Take \(pN=2m\) and decrease the
constant in the bound for \(m\). With probability tending to
one there are at least \(m\) rows, as \(m\) tends to infinity.
Choosing \(m\) of them at random gives the required distribution,
and deleting rows preserves a vector in the kernel. The same
conclusion follows for independent draws since, conditional on
their number, the distinct rows form a uniformly chosen subset
of cardinality at most \(m\).

Finally we show that Proposition~\ref{input} itself
fails for the Walsh system. Take \(X\) to be one of the graphs
above, all coefficients one, \(n=u=2^d\) and \(Q\) a large
fixed constant. By \eqref{subgroup} in this group the hypothesis
of the proposition holds, and by \eqref{one} we would
have a family of \(N^{O(1)}\) sets of size at most \(Cn\),
one of which meets \(X\) in at least \(cn\) points. Fix such
a set \(M\). For \(r=d-C_1\), with \(C_1\) a sufficiently
large fixed integer, there are at least \((cn/2)^r\) ordered
linearly independent \(r\)-tuples in \(M\cap X\), since at
each choice the preceding vectors span fewer than \(cn/2\)
points. There are at most \((Cn)^r\) tuples in \(M\), and
any one of them, if independent, belongs to at most
\(N^{d-r}\) subspaces of dimension \(d\), by completing it
to a basis. Thus one \(M\) accounts for at most
\((2C/c)^rN^{d-r}=N^{O(1)}\) graphs. This is impossible
for large \(d\), since there are \(2^{d^2}=N^{d/2}\) graphs.

\section{Counting and entropy}\label{appr}

For a function \(W\) and a set \(E\) in \(G\) we write
\[
 IW=\frac1N\sum_{\xi\in G}W(\xi),\qquad
 SW=\frac1m\sum_{i=1}^m W(\xi_i),\qquad I(E)=I\1_E,\quad S(E)=S\1_E.
\]
We use \(I\{|W|>t\}\) for \(I(\{\xi:|W(\xi)|>t\})\), and
similarly for \(S\). We may assume that \(N\) is sufficiently
large and \(m\le N^4\). We return to the other cases at the
end of Section~\ref{sumerrors}.

We start with the elementary probability estimate which explains
our interest in the number of bits in Proposition~\ref{input}.
Suppose a family of nonnegative functions \(W\) can be specified
with \(D\) bits, that is, the family is fixed in advance and has
at most \(2^D\) members. With probability at least \(1-N^{-A-10}\),
\begin{equation}\label{chernoff}
                  SW\le \log I e^W+C_A(L+D)/m
\end{equation}
for every \(W\) in the family. Indeed for a fixed \(W\) we have
\(\E\exp(mSW)\le(Ie^W)^m\). For independent points this is
an equality. For distinct points the expectation is the average
of the products of \(m\) distinct members of
\((e^{W(\xi)})_{\xi\in G}\), so the inequality follows from
the elementary symmetric mean inequality. By Markov's inequality
the probability of an exception is at most
\(2^D\exp(-C_A(L+D))\). We can sum this over all lengths \(D\)
and allow a fixed power of \(N\) choices of the family by increasing
\(C_A\). We use this convention for the probability of failure
throughout the proof. In particular the family must be fixed
before the points are chosen, but the member of the family need
not be.

Frequently one set of choices specifies several functions.
Suppose \(k\) runs through decreasing powers of two. If \(d_k\)
new bits are used at \(k\), all the choices made down to \(k\)
require \(D_k=\sum_{l\ge k}d_l\) bits. Thus
\[
                 \sum_k kD_k\le 2\sum_k kd_k .
\]
We call the sum on the right without the factor two the cost
with weights \(k\). We will also use this observation with
weights \(t^2\) for heights \(t\) decreasing by a factor of two
or \(\sqrt 2\). We count lengths up to absolute constants.
To distinguish consecutive strings of bits we may double each
bit and end each string with \(01\).

For example, suppose \(q=q_0,2q_0,4q_0,\ldots\), with
\(q_0\ge1\). For each \(k\) suppose \(D_k\) bits specify all
the sets \(G_{q,k}\subseteq G\) together. If
\(\sum_k k I(G_{q,k})\le e^{-10q}\) for each \(q\), then
\begin{equation}\label{maxprob}
 \sum_{q,k} k q S(G_{q,k})\lesssim_A e^{-8q_0}+
       \frac1m\sum_k k(L+D_k).
\end{equation}
To see why we only need to count the choices once, fix \(k\)
and apply \eqref{chernoff} to \(W=\max_q q\1_{G_{q,k}}\).
Pointwise \(\sum_q q\1_{G_{q,k}}\le 2W\), whereas
\(\log I e^W\le\sum_q e^q I(G_{q,k})\). Multiply by \(k\)
and sum. The argument applies unchanged to any sequence of
weights doubling with \(q\).

We recall some elementary facts about entropy. If \(X\) is a
random variable on a finite set with probabilities \(\mu(x)\),
its entropy is \(H(X)=H(\mu)=\sum_x\mu(x)\log(1/\mu(x))\).
We omit terms of probability zero. For a second distribution
\(\nu\) positive on the support of \(\mu\), put
\[
                 D(\mu\|\nu)=\sum_x\mu(x)\log\frac{\mu(x)}{\nu(x)}.
\]
This is the relative entropy of \(\mu\) with respect to \(\nu\).
It is nonnegative by Jensen's inequality. If \(\nu\) assigns
equal mass to the \(M\) possible values, this reads
\(D(\mu\|\nu)=\log M-H(\mu)\). Thus when a frequency is chosen
with equal probability from \(n\) elements of a given \(M\)-element
set, the relative entropy is \(\log(M/n)\).

For two random variables \(X,Y\), the conditional entropy
\(H(X\mid Y)\) is the average of the entropies of the distributions
of \(X\) given \(Y=y\), with weights \(\Prob(Y=y)\).
Writing a joint probability as a marginal probability times
a conditional probability gives the chain rule
\(H(X,Y)=H(Y)+H(X\mid Y)\). We also use
\(H(X\mid Y)\le H(X)\), which follows by concavity.

We next recall the approximation argument of Burstein, Iosevich
and Krause \cite{bik}. Suppose \(X\subseteq M\subseteq G\),
\(|X|\le n\), and only \(M\) is given. We wish to approximate
\(F_X\) on all of \(G\) to within \(u\). For this purpose put
\(\mathcal U=\{1,-1,{\rm i},-{\rm i}\}\) and consider the finite
probability space consisting of the pairs \((x,\omega)\in
M\times\mathcal U\) and one additional point \(*\). For each
\(\xi\) let \(\phi_\xi(x,\omega)=\omega\chi_x(\xi)\) and
\(\phi_\xi(*)=0\).

Choose each \(x\in X\) with probability \(1/(2n)\) and assign
the remaining probability to \(*\). Given \(x\), choose \(\omega\)
so that its mean is \(c_x/2\). This is possible since the convex
hull of \(\mathcal U\) contains the disk of radius \(1/2\).
Write \(\mu\) for this distribution. Then
\[
                   F_X(\xi)=4n\E_\mu\phi_\xi .
\]
We replace \(\mu\) by a distribution \(\nu\) which can be
specified using few bits. Initially put mass \(1/2\) at \(*\)
and mass \(1/(8|M|)\) at each pair, assuming \(M\ne\varnothing\).
On a pair the ratio \(\mu/\nu\) is at most \(4|M|/n\)
and at \(*\) it is at most two. Hence
\(D(\mu\|\nu)\lesssim\log(2+|M|/n)\).

If \(|F_X(\xi)-4n\E_\nu\phi_\xi|>u\), one of the two real
components of \(\phi_\xi\), with a choice of sign, gives
a function \(b\) with \(\E_\mu b-\E_\nu b\gtrsim u/n\).
Replace \(\nu(z)\) by
\(\nu'(z)=\nu(z)e^{\theta b(z)}/\E_\nu e^{\theta b}\).
For any real \(b\) with \(|b|\le1\) and \(0<\theta\le1/2\),
\begin{equation}\label{tilt}
 D(\mu\|\nu)-D(\mu\|\nu')
 =\theta\E_\mu b-\log\E_\nu e^{\theta b}
 \ge\theta(\E_\mu b-\E_\nu b)-2\theta^2\E_\nu b^2 .
\end{equation}
Thus for \(\theta=cu/n\), \(u\le n\), each change decreases
the relative entropy \(D(\mu\|\nu)\) by at least \(c'u^2/n^2\).
The new distribution
is determined by the old one, the point \(\xi\), the component
and its sign. These last three choices require \(O(L)\) bits.

Continue until the error is at most \(u\) at every point.
At the next smaller height start with the distribution just
obtained. Since the relative entropy is nonnegative, the
decreases sum to at most its initial value. Hence the total
cost with weights \(u^2\) is
\begin{equation}\label{uniformcost}
                     O\big(n^2L\log(2+|M|/n)\big).
\end{equation}
The cost of indicating the end of the changes at each height
is \(O(n^2)\) with these weights. Above \(n\) we use zero.

We will also need to count the possible results of a random
choice in a different way. Suppose we choose \(h\) elements of
a given finite set \(\calP\) independently, each element having
probability at most \(1/l\) at each choice. Suppose a subset of \(G\)
has been assigned in advance to each possible \(h\)-tuple. We
want this subset to have a prescribed upper bound on its size
and a prescribed lower bound on its intersection with a set
\(Z\subseteq G\). If the probability of meeting these requirements
is at least a fixed \(c>0\), one such tuple can be specified with
\begin{equation}\label{menu}
                  O_c(L+h\log(2+|\calP|/l))
\end{equation}
bits, without specifying \(Z\) or the distributions of the choices.
Indeed at least \(cl^h\) tuples work. Choosing a tuple with all
\(|\calP|^h\) possibilities equally likely therefore succeeds
with probability at least \(c(l/|\calP|)^h\). Choose
\(\lceil C N^3(|\calP|/l)^h/c\rceil\) such tuples independently.
The probability of missing all the admissible tuples for any
one requirement is at most \(e^{-CN^3}\). There are at most
\(2^N(N+1)^2\) choices of \(Z\) and the two bounds. Consequently
we can fix a collection which works in every case and give
the index of a tuple in it. When some data have already been
specified we fix a collection for each possible value of those data.

\section{Approximation outside an exceptional set}\label{exc}

We now allow the approximation to fail on an exceptional set.
The reason for doing this is that the factor \(\log(2+|M|/n)\)
in \eqref{uniformcost} can be large when the only set \(M\)
available is \(G\). We shall use Proposition~\ref{input} to
find smaller sets of frequencies and omit sums which are large
only on a small set. The following proposition is needed to
estimate the omitted sums on the sample.

\begin{prop}\label{tailsampling}
There are absolute constants \(C_0,q_*\) such that, with the
probability convention above, the following holds simultaneously
for every \(X\subseteq G\), integers \(a,q\) satisfying
\(\max(1,|X|)\le a\le N,\ q\ge q_*\), and \(U>0\).
Suppose that for every \(E\subseteq X\) and every choice of
coefficients of modulus at most one,
\begin{equation}\label{admit}
                I(|F_E|^2\1_{\{|F_E|\ge U\}})\le a e^{-1000q}.
\end{equation}
Then
\begin{equation}\label{target}
 S(|F_X|^2\1_{\{|F_X|\ge C_0 U\}})
               \le \mathcal K(a^2 L/m+a e^{-q}).
\end{equation}
Here one may take \(\mathcal K\lesssim_A1\), independently of the set
and the coefficients.
\end{prop}

The proof will be completed in Section~\ref{sumerrors}. Fix
the sample for now and let \(\mathcal K\ge1\) be the least constant for
which \eqref{admit} implies \eqref{target} in all cases.
Thus \(\mathcal K\) depends on the sample. It is finite since
\(|F_X|\le a\). Indeed the left side of \eqref{target} is at
most \(a^2\), so that \(\mathcal K\le\max(1,m/L)\). We will prove
\(\mathcal K\le C_A+\mathcal K/2\) with high probability. We choose \(C_0\)
in Section~\ref{decomp}, and then \(q_*\) sufficiently large
depending on \(C_0\).

\begin{lemma}\label{approx}
Let \(f=F_X/a\), \(|X|\le a\le N\), and \(Q\ge q_*\).
For \(t=1,1/2,1/4,\ldots\) there are functions \(V_t\) on \(G\)
determined by \(f,X,a,\lceil Q\rceil\) independently of the sample.
If \(d_t\) denotes the number of additional bits needed to specify
\(V_t\) once the choices at larger heights are given, then
\begin{align}
 \sum_t t^2 d_t&\lesssim_{C_0} QL,\label{costv}\\
 \sum_t t^2 I\{|f-V_t|>t/100\}&\le e^{-100Q}/a,\label{popv}\\
 \sum_t t^2 S\{|f-V_t|>t\}
 &\lesssim_{C_0} \mathcal K(L/m+e^{-10Q}/a).\label{samv}
\end{align}
\end{lemma}

\begin{proof}
We need the dependence on \(\mathcal K\) in \eqref{samv} since this
lemma will itself be used to bound \(\mathcal K\). The main point of
bisecting \(X\) is that the first term on the right of
\eqref{target} is quadratic in the size bound \(a\). Applied
to two sets of half the size it contributes only half as much.
We make the choices once for each integer \(Q\), fixing an
ordering to settle all ties. For a nonintegral \(Q\) use the
construction for \(\lceil Q\rceil\). This only improves the
error bounds and at most doubles the bound for the cost.
For \(Q\ge L\) use \eqref{uniformcost} on \(G\) with error
\(t/200\). Otherwise proceed as follows down to the last dyadic
\(t\ge N^{-100}\).

Arrange the elements of \(X\), together with enough empty
places, in the least power of two positions greater than or equal
to \(a\). If this power exceeds \(N\), divide the positions in
two equal parts at the outset. We bisect repeatedly, referring
to a set of positions after \(j\) bisections as a block of
depth \(j\). To determine the two halves of a block we first
order its frequencies according to the height at which we
can include them on a list.

For a block of \(n\) positions at depth \(j\) put
\(\sigma_j=c/(C_0(j+1)^2)\) and \(q_j=\lceil20Q+20(j+1)\rceil\).
Starting at \(t=1\), consider the heights in decreasing order.
If some subset \(E\) of the remaining frequencies, with some
choice of coefficients of modulus at most one, violates
\eqref{admit} with \(a=n,\ q=q_j,\ U=\sigma_j at\), apply
Proposition~\ref{input} to \(E\) with size bound \(n\),
height \(\sigma_j at\) and exponent \(1001q_j\). Remove all
remaining frequencies of the block on the resulting list.
Repeat at the same height until there is no such \(E\).
Order the positions by the time of removal, putting those
never removed last and settling ties in any fixed way. The
first and second halves in this ordering are the two blocks
at the next depth. Repeat the construction on each half,
starting again at height one.

Here is how we use these orderings at a given \(t\). If fewer
than half the positions have been removed, the second half
is contained in the remainder. Omit its contribution and
approximate the first half recursively. Once at least
half have been removed, the first half lies on the union of
the lists obtained so far. Approximate its sum on all of \(G\)
to within \(\sigma_j at\) by \eqref{uniformcost} and approximate
the second half recursively. Once the entire block
has been removed, approximate its whole sum in the same way.
A single frequency is omitted until it is removed. An empty
position contributes zero. Adding the approximations so obtained
and dividing by \(a\) defines \(V_t\).

For clarity, consider the number of choices needed for a
single block. A list obtained at height \(t\) and meeting \(E\)
in \(w\) points costs at most \(Cwnq_jL/(\sigma_j at)^2\)
bits by \eqref{one}. The sum of the \(w\)'s is at most \(n\).
The combined size of the lists is at most \(ne^{O(q_j)}\).
We specify them when the first half has been removed and
specify the additional lists at full removal. This delay
only decreases the weighted cost. The two applications of
\eqref{uniformcost}, first to the half and then to the whole
block, give the same bound as for the lists, namely
\[
                   O\big((n/a)^2Lq_j/\sigma_j^2\big)
\]
with weights \(t^2\). The depth and position of a block,
the height of each of its lists, and the two heights at which
its first half and the whole block have been removed require
\(O(L)\) bits each. These data determine which approximations
enter \(V_t\). This is allowed for the following reason. A
removal requires \(\sigma_j at\le n\), since \(|F_E|\le n\).
Moreover a list obtained at height \(t\) has
\(w\gtrsim(\sigma_j at)^2/n\) by the first bound in \eqref{one},
so that the sum of \(t^2\) over the lists of one block is
\(O(n^2/(\sigma_j a)^2)\).
We may specify the approximations for all blocks, even at
heights at which they are not used. A single end symbol at
each height suffices for the combined description.

At a given height at most one half of a block is treated
recursively. Thus for each of the at most two initial blocks
there is at most one omitted sum at each depth. For each block
of \(n\) positions the set \(E\) omitted at this depth is fixed
for as long as it is omitted. At the last such height \(t_*\)
it satisfies \eqref{admit} with size bound \(n\) and threshold
\(\sigma_j at_*\). Pointwise we have
\[
 \sum_{t\ge t_*}t^2\1_{\{|F_E|>C_0\sigma_j at\}}
 \le \frac{2|F_E|^2}{C_0^2\sigma_j^2 a^2}
       \1_{\{|F_E|\ge C_0\sigma_j at_*\}} .
\]
Consequently \eqref{target} bounds the sample average of this
sum by
\[
          \frac{C \mathcal K}{C_0^2\sigma_j^2 a^2}
             \left(n^2 L/m+n e^{-q_j}\right).
\]
For \(I\) use \eqref{admit} and tolerance \(\sigma_j at\).
For small enough \(c\), the sum of the allowed errors over
all depths is at most \(at\) on the sample and \(at/100\)
on the group. At depth \(j\) the sum of the sizes of the
blocks is at most \(2a\), and the sum of their squares at most
\(4a^2 2^{-j}\). The cost therefore involves the convergent
sum \(\sum_j 2^{-j}q_j/\sigma_j^2\lesssim_{C_0}Q\).
For the two error bounds the exponential factors before
summation are \(e^{-1000q_j}\) and \(e^{-q_j}\), respectively.
Since \(q_j\ge 20(Q+j+1)\), the estimates remain valid with
\(100Q,10Q\) in \eqref{popv}, \eqref{samv} even after a fixed
loss in the constants, taking \(q_*\) sufficiently large.

Below \(N^{-100}\) give the support once and successive binary
approximations to each coefficient to within \(t/400\).
This costs \(O(aL N^{-200})\) with weights \(t^2\). In particular
there can be errors at only \(O(L)\) heights. For a geometric
sequence with boundedly many heights per octave we round down
to the next dyadic height. Between one and 100 we may use the
approximation for one and above 100 we may use zero. These
conventions change the estimates by at most fixed factors.
\end{proof}

We need one observation for fixed large heights. For every
fixed \(\rho>0\), simultaneously with the stated probability,
\begin{equation}\label{fixed}
 \sum_{t\ge\rho}t^2 S\{|f-V_t|>t\}
                   \lesssim_{\rho,C_0,A} L/m+ e^{-10Q}/a .
\end{equation}
Here the constant is independent of \(\mathcal K\). It suffices to
consider one of the boundedly many dyadic \(t\ge\rho\), and,
by our convention, an integer \(Q<L\). Put \(u=t/1000\).
As long as there is a subset \(E\) of the remaining frequencies
and a choice of
coefficients for which
\[
 I(|F_E|^2\1_{\{|F_E|\ge c u^2 a\}})>a e^{-1000Q},
\]
apply Proposition~\ref{input} with \(n=a\) and exponent \(1001Q\).
Remove all the remaining frequencies on the resulting list.
The sum of the numbers \(w\) in \eqref{one} is at most \(a\).
Thus the union of the lists has size at most \(ae^{O(Q)}\)
and costs \(O_\rho(QL)\) bits. Denote by \(R\) the sum over the
remaining frequencies with the original coefficients.
By \eqref{uniformcost} we can approximate \(f-R/a\) to within
\(u\) everywhere by a function \(W\) at the same cost.
On the set \(|W-V_t|>t/2\) either
\(|f-V_t|>t/100\) or \(|R|>ua\). Its measure under \(I\)
is therefore at most \(C_\rho e^{-100Q}/a\). Apply
\eqref{chernoff} to \(10Q\) times the indicator of this set
to obtain a bound \(O_{\rho,A}(L/m+e^{-10Q}/a)\) for its
sample measure. It remains to give the same estimate for the
sample measure of \(\{|R|\ge ua\}\).

Let \(\Gamma=\{j:|R(\xi_j)|\ge ua\}\). We can suppose
\(\Gamma\ne\varnothing\). Choose \(|\omega_j|=1\) so that
\(\omega_j R(\xi_j)=|R(\xi_j)|\) and put
\[
        H(x)=\frac1{|\Gamma|}\sum_{j\in\Gamma}\omega_j\chi_x(\xi_j),
              \qquad \lambda=u/2 .
\]
Summing \(|H|\) over the remaining frequencies gives at least
\(ua\). Since \(|H|\le1\), the set \(D\) of these frequencies
on which \(|H|\ge\lambda\) has size \(\ell\ge ua/2\).

We will find a subset of \(D\) on a list which can be specified
at small cost. Begin with \(P=100Q\). At the beginning of each
step, writing \(\ell=|D|\) for the current size, we have
\begin{equation}\label{roundinvariant}
 I\big(|F_E|^2\1_{\{|F_E|\ge\lambda\ell/100\}}\big)
       \le C_\rho\ell e^{-P}\quad(E\subseteq D),\qquad
 \frac{e^{-P/2}}{\ell}\le C_\rho\frac{e^{-50Q}}{a}.
\end{equation}
The first estimate holds for every choice of coefficients.
Initially it follows from the stopping condition defining \(R\),
since \(cu^2a\le\lambda\ell/100\) for small enough \(c\).

Keep \(\ell\) fixed during the step. If \(P\ge L\), take \(G\)
as the list, put \(B=D\) and stop. Otherwise, as long as some
subset of the points left in \(D\) has square integral above
\(\lambda\ell/200\) greater than \(\ell e^{-4P}\) for some
coefficients, use Proposition~\ref{input} with \(n=\ell\)
and exponent \(5P\). Remove the points left on the resulting
list. Stop as soon as at least \(\ell/2\) points have been
removed in this step, and let \(B\) consist of just those points.

If the test fails before this happens, replace \(D\) by the
remainder of size \(\ell'>\ell/2\) and double \(P\).
Indeed, \(\lambda\ell'/100\ge\lambda\ell/200\),
\(\ell e^{-4P}\le\ell'e^{-2P}\) and
\(e^{-P}/\ell'\le e^{-P/2}/\ell\), proving
\eqref{roundinvariant} for the next step. Since \(P\) doubles,
the procedure terminates.

Only the union of the lists in the last step is needed.
It contains \(B\), has size at most \(\ell e^{O(P)}\) and
costs \(O_\rho(PL)\) bits by \eqref{one}, since the sum of
the \(w\)'s in that step is at most \(\ell\). These bounds
also hold if we used \(G\). We need specify neither \(D\)
nor the preceding lists. For \(x\in B\) choose the coefficient
so that \(c_x H(x)=|H(x)|\). Then
\[
  \sum_{j\in\Gamma}|F_B(\xi_j)|
     \ge\Real\sum_{j\in\Gamma}\omega_j F_B(\xi_j)
     \ge\lambda\ell|\Gamma|/2 .
\]
Since \(|F_B|\le\ell\), at least \(c_\rho|\Gamma|\) of these
indices satisfy \(|F_B(\xi_j)|>\lambda\ell/4\). By
\eqref{uniformcost} we can approximate \(F_B\) uniformly to
within \(\lambda\ell/32\) for \(O_\rho(PL)\) bits. Let \(Y\)
be the set where this approximation exceeds \(\lambda\ell/8\)
in modulus. We have \(S(Y)\ge c_\rho|\Gamma|/m\), while
\(I(Y)\lesssim_\rho e^{-P}/\ell\) by \eqref{roundinvariant}.
Applying \eqref{chernoff} to \((P/2)\1_Y\) gives
\[
 \frac{|\Gamma|}{m}\lesssim_{\rho,A}
       \frac Lm+\frac{e^{-P/2}}{\ell}
       \lesssim_\rho \frac Lm+\frac{e^{-50Q}}a .
\]
Here \(\ell\) and \(P\) require only \(O(L)\) bits. This proves
\eqref{fixed}.

\section{Conditioning on differences}\label{differences}
Our use of Lemma~\ref{approx} would be circular if in estimating
\(\mathcal K\) we obtained a large multiple of the right hand side of
\eqref{samv}. We show here that the coefficient of \(\mathcal K\) can
be made arbitrarily small for a set which is a union of a few
sets with small difference sets.

\begin{lemma}\label{difflemma}
Let \(f,V_t,a,Q\) be as in Lemma~\ref{approx}. Suppose \(X\)
is the disjoint union of at most \(e^Q\) sets \(T\), each
satisfying \(|T-T|\le ae^Q\). For each fixed \(\zeta>0\),
with the probability convention of Section~\ref{appr}, we
have simultaneously for all such sums
\begin{equation}\label{gain}
 \sum_t t^2 S\{|f-V_t|>t\}
 \le \zeta \mathcal K(L/m+e^{-5Q}/a)
       + C_{\zeta,A,C_0}(L/m+e^{-5Q}/a).
\end{equation}
\end{lemma}

\begin{proof}
It suffices to prove \eqref{gain} for integral \(Q<L\).
Indeed rounding \(Q\) up leaves \(V_t\) unchanged, relaxes the
hypotheses on the pieces and decreases the right hand side of
\eqref{gain}. For \(Q\ge L\) the error is uniformly less than
\(t\). Fix an integer \(q_*\le Q<L\) before sampling.
The auxiliary sample below will have a size depending on it.
At the end we sum the exceptional probabilities over at most
\(\lceil L\rceil\) choices, as allowed after \eqref{chernoff}.

For the larger pieces we apply \eqref{samv} to an auxiliary
random polynomial \(g\) at heights of order \(\sqrt r\,t\),
where \(r\) is a large integer. The weights \(t^2\) then give
a factor \(1/r\) in the term involving \(\mathcal K\). For the smaller
pieces the saving will come from their total size.

First assume that \(|T|\ge ae^{-C'Q}\) for every piece \(T\),
where \(C'\) is fixed. Choose \(T\) with probability \(|T|/a\).
With the remaining probability \(1-|X|/a\) take \(g=0\).
Given \(T\), choose \(x_1,\ldots,x_r\) independently from
\(T\), each element having probability \(1/l\), where
\(l=|T|\). Given these points, choose \(\omega_i\) independently
from \(\mathcal U\) with mean \(c_{x_i}/2\), as in
Section~\ref{appr}. All these choices are auxiliary to the
random choice of the rows.

We condition on \(T\) and on the values of
\[
        (x_i-x_1,\ \omega_i/\omega_1),\qquad 2\le i\le r .
\]
Let \(g_0(\xi)\) be the conditional expectation of
\(\omega_1\chi_{x_1}(\xi)\) given this information. To see what
has been gained, fix \(T\) and a possible value of the displayed
tuple, of probability \(\pi>0\) given \(T\). Once \(x_1=x\)
is fixed, each of the other \(x_i\) is determined. Before
conditioning on the tuple, this particular choice of points has
probability \(l^{-r}\). Consequently
\[
 \Prob(x_1=x\mid T,\text{ the given tuple})\le\frac{1}{l^r\pi}.
\]
The coefficient of \(\chi_x\) in \(g_0\) is bounded in
modulus by this conditional probability. Thus the sum of
the moduli of the coefficients is at most one and each is
at most \(1/b\), where \(b=\max(1,\lfloor l^r\pi\rfloor)\le l\).

The important point is that \(b\) is rarely small. There are
at most \((4ae^Q)^{r-1}\) possible tuples. For \(v>1\) any
tuple with \(b<v\) has probability at most \(2v/l^r\).
Summing over the tuples and using the lower bound for \(l\)
gives, for some \(C_r\) depending also on \(C'\),
\begin{equation}\label{deficit}
     \Prob\{b<ae^{-C_r Q}2^{-h}\}\le 2^{-h}\qquad(h\ge0).
\end{equation}
Here and below we put \(b=\infty\) when no piece is chosen.

Write \(g_0=\sum_{x\in T}\alpha_x\chi_x\).
To use Lemma~\ref{approx} with size bound \(b\) we want a
sum with at most \(b\) nonzero coefficients. We can arrange
this by one more random choice. The vector \((b|\alpha_x|)_{x\in T}\) belongs
to the convex hull of the indicators of subsets of \(T\) of
size at most \(b\). Indeed the vertices of \(0\le v_x\le1\),
\(\sum v_x\le b\), are integral, as is seen by perturbing two
fractional coordinates in opposite directions, or the sole
fractional coordinate if there is just one. Choose a subset
\(T'\) according to this convex combination and put
\[
        g=\frac1b\sum_{x\in T'}\frac{\alpha_x}{|\alpha_x|}\chi_x .
\]
Since \(\Prob(x\in T')=b|\alpha_x|\) under this last choice,
zero coefficients are never selected and the conditional
expectation of \(g\) is \(g_0\).

We next explain the choice of the differences and ratios.
Fix a row \(\xi\) and put \(z_i=\omega_i\chi_{x_i}(\xi)\) and
\(v=|\E(z_i\mid T)|\). Since
\[
             z_i/z_1=(\omega_i/\omega_1)\chi_{x_i-x_1}(\xi),
\]
the sum \(Z=\sum_i z_i/z_1\) is fixed by the information on
which we conditioned. Multiplying by \(z_1\) and taking
conditional expectations therefore gives
\[
 rv=|\E(Zg_0(\xi)\mid T)|,\qquad
       (\E(|Z|^4\mid T))^{1/4}\lesssim\sqrt r+rv .
\]
For the second estimate use \(|Z|=|\sum_i z_i|\) and expand
the fourth moment after subtracting the means. H\"older's
inequality and the conditional mean property give
\[
 \E(|g(\xi)|^{4/3}\mid T)\ge \E(|g_0(\xi)|^{4/3}\mid T)
                     \gtrsim\min(1,\sqrt r\,v)^{4/3}.
\]
Set \(v=0\) if no piece is chosen. Averaging the conditional
means of \(z_i\) over \(T\) gives \(f(\xi)/2\).
If \(|f|>t/4\), then \(\E v>t/8\). Either the pieces with
\(v\le1/\sqrt r\) supply half this average, in which case use
Jensen, or the other pieces have probability \(\gtrsim t\).
Thus for \(t\le r^{-2}\),
\begin{equation}\label{amp}
                  \E|g|^{4/3}\gtrsim(\sqrt r\,t)^{4/3}.
\end{equation}
We now choose several independent copies of \(g\). For each
\(i\ge0\) choose \(\lceil C2^{5i/3}\rceil\) copies, using
the same copies for every height \(t\), and put
\(u_i=c2^i\sqrt r\,t\). For each fixed \(t\le r^{-2}\) and
\(\xi\) with \(|f(\xi)|>t/4\), the probability that at least
one copy in some group \(i\) exceeds \(u_i\) in modulus at
\(\xi\) is greater than \(0.99\). Indeed splitting the moment
in \eqref{amp} at the \(u_i\)'s gives
\(\sum_i2^{4i/3}\Prob(|g(\xi)|>u_i)\gtrsim1\) for small \(c\).
Independence gives the assertion on taking \(C\) large.
We need only the indices for which \(u_i\le1\) for some
\(t\ge N^{-100}\), since the original approximation has no
errors below this height.

Set \(B=ae^{-C_rQ}\). Discard outcomes having any draw with
\(b<c'B2^{-3i}\), at probability cost \(<0.01\).
On the remaining draws use \eqref{costv}--\eqref{samv}
at exponent \(Q_i=\lceil C'_r(Q+i+1)\rceil\) and tolerance \(u_i/8\).
Choose \(C'_r\) large so that \(e^{-10Q_i}/b\le e^{-10Q}/a\).
Let \(G_t\) consist of the rows where any predicted modulus
exceeds \(u_i/2\), together with those where \(|V_t|>t/2\).
Only the predictions and \(b\) need to be described, beginning
when \(u_i\le1\). When no piece is chosen use zero as the approximation.
Since \(t^2=4^{-i}u_i^2/(c^2r)\), the combined cost with
weights \(t^2\) is at most
\[
   C_{C_0} QL+\frac{C_{C_0}L}{r}
        \sum_{i\ge0}2^{-i/3}Q_i\lesssim_{r,C',C_0} QL .
\]
By \eqref{popv} and
Parseval the contribution of one draw to \(\sum t^2 I(G_t)\)
is at most \(C4^{-i}/(rb)\). Now
\[
  \E\big[b^{-1}\1_{\{b\ge c'B2^{-3i}\}}\big]
                       \lesssim(1+i)/B
\]
by \eqref{deficit}. By Markov we can further discard outcomes
of probability \(<0.01\) to ensure
\(\sum t^2 I(G_t)\le e^{O_r(Q)}/a\).
On every remaining outcome the sum of the weighted sample
errors of all the draws is at most
\[
             (C_{C_0}/r)\mathcal K(L/m+e^{-10Q}/a)
\]
by \eqref{samv} and the same geometric sum. The constant here
is independent of \(r,C'\). To see how this is used, put \(E_t=\{|f-V_t|>t\}\).
At a point of \(E_t\) either \(|V_t|>t/2\) or \(|f|>t/4\).
In the latter case if a copy exceeds \(u_i\), then its
approximation exceeds \(u_i/2\) or has error greater than
\(u_i/8\). Fix the sample and average over the auxiliary
choices, excluding the two events of probability less than
\(0.01\) above. Summing over the sample points and heights
shows that for some choice
\begin{equation}\label{covered}
 \tfrac9{10}\sum_{t\le r^{-2}}t^2S(E_t)
 \le \sum_t t^2 S(E_t\cap G_t)+
       (C_{C_0}/r)\mathcal K(L/m+e^{-10Q}/a).
\end{equation}
For the other heights we use \eqref{fixed}.

It remains to estimate the first term on the right of
\eqref{covered}. The sets \(G_t\) have short descriptions
but the sets \(E_t\) depend on \(f\). We approximate \(f\)
a second time, now only on the points of \(G_t\) in a larger
random sample. It will be important that the points at which
we correct this approximation are chosen from this smaller set
of possibilities.

Put \(b_0=\lceil100m e^{40Q}\rceil\). In the independent
model choose \(b_0\) independent points as in Theorem~\ref{main}.
In the case of distinct points first replace \(b_0\) by
\(\min(b_0,N)\) and choose \(b_0\) distinct points as in
that theorem. Choose an \(m\)-element
subset of the \(b_0\) indices, all such subsets equally likely.
The points at these indices have precisely the distribution
in the theorem. Denote by \(P\) the average over all \(b_0\)
indices and by \(S\) the average over the \(m\) chosen indices.
Put \(M_t=b_0P(G_t)\), counting repetitions. The proof of
\eqref{chernoff} did not use the assumption \(m\le N^4\), so
it applies to the larger sample. By \eqref{chernoff}
applied to \(\1_{G_t}\) on the larger sample, with the bound
for \(\sum t^2 I(G_t)\) and the combined cost above, we have
simultaneously
\[
                 \sum_t t^2 M_t\le e^{O_{r,A}(Q)}(m/a+L).
\]

Fix the larger sample. Use \eqref{tilt} starting with all
frequencies in \(G\) and correcting the approximation at height
\(t\) until its error is at most \(t/8\) at all \(M_t\)
indices. Write \(W_t\) for the resulting approximation and
\(s_t\) for the number of corrections at this height. The
order of these corrections is immaterial. Indeed the final
density is proportional to the initial density multiplied by
the product of the corresponding exponential factors.
Consequently it suffices to specify a multiset of \(s_t\)
members of a set of size \(4M_t\), one for each index,
component and sign. By the binomial bound this takes
\(O(1+s_t\log(2+M_t/s_t))\) bits, interpreted as \(O(1)\)
when \(s_t=0\). Since \(\sum t^2s_t\lesssim L\), concavity
of the logarithm gives total cost with weights \(t^2\) at most
\[
               C_{r,A}L\big(Q+\log(1+m/(aL))\big).
\]

Let \(H_t=G_t\cap\{|W_t-V_t|>t/2\}\). At every index of
the larger sample we have
\[
         E_t\cap G_t\subseteq H_t\subseteq\{|f-V_t|>t/4\}.
\]
Conditional on this sample apply \eqref{chernoff} to
\(10Q\1_{H_t}\), with \(P\) in place of \(I\). The available
descriptions of \(H_t\) are now fixed, so the conclusion holds
even for the choices in \eqref{covered}. Summing gives
\[
 \sum_t t^2 S(H_t)\lesssim
 \frac{e^{10Q}}{10Q}\sum_t t^2P(H_t)
 +\frac{C_{r,A}L}{m}\left(1+\frac{\log(1+m/(aL))}{Q}\right).
\]

To estimate \(P(H_t)\) it is convenient to make the choices
in the other order. For distinct sampling with \(b_0=N\)
we already have \(P=I\), so \eqref{popv} suffices. In every
other case first choose the \(m\) points. The additional points
are chosen independently from \(G\) in the first sampling
model and without replacement from the complement in the
second. A random permutation gives the same joint distribution
as before. Writing \(P'\) for the average over the additional
points, we have
\[
 P(H_t)\le(m/b_0)S(H_t)+P'\{|f-V_t|>t/4\}.
\]
The first term is absorbed on the left of the preceding
estimate since \(m/b_0\le e^{-40Q}/100\).

If the original sample violates the desired estimate, fix one
choice of \(f,X,a,Q\) witnessing this before making any further
choices. In particular \(f\) and all \(V_t\) are now fixed.
In the distinct case the complement has size at least \(N/2\).
Thus by \eqref{popv} and Markov's inequality, with conditional
probability at least \(1/2\),
\[
          \sum_t t^2P'\{|f-V_t|>t/4\}\le4e^{-100Q}/a .
\]
On this event the preceding bounds and
\(\log(1+x)\le10Q+xe^{-10Q}\) give
\(\sum_t t^2 S(H_t)\lesssim_{r,A}L/m+e^{-5Q}/a\) unless
one of the two simultaneous estimates fails. Together with
\eqref{covered} and \eqref{fixed} this proves \eqref{gain}
for the pieces under consideration on choosing \(r\) large
enough. The probability of a violation is at most twice the
sum of the exceptional probabilities just used.

In general set aside all pieces smaller than \(ae^{-C'Q}\).
Let their union have size \(b'\le ae^{-(C'-1)Q}\). We may
suppose \(b'>0\). Write \(f=f_1+(b'/a)f_2\), dividing the sum
over the larger pieces by \(a\) and that over the smaller ones
by \(b'\). Approximate \(f_1\) at \(t/8\) by the construction
just treated, with a suitably smaller choice of \(\zeta\).
Approximate \(f_2\) by Lemma~\ref{approx} at \(at/(8b')\)
with the rounding convention at the end of its proof.
Call the two approximations \(V^{(1)},V^{(2)}\).
On multiplying by \((8b'/a)^2\), the bound in \eqref{samv}
for the second sum becomes
\[
       C_{C_0}\mathcal K\left((b'/a)^2 L/m+(b'/a)e^{-10Q}/a\right).
\]
For \(W_t=V^{(1)}+(b'/a)V^{(2)}\) the event
\(\{|f-V_t|>t\}\) is contained in the union of these two
error sets and \(\{|W_t-V_t|>t/2\}\). By \eqref{popv} the last
sets have total measure under \(I\), with weights \(t^2\),
at most \(C e^{-100Q}/a\), since the rescaling on the second
part gives \((b'/a)^2/b'\le1/a\). Their weighted cost is
\(O_{C_0}(QL)\). Apply \eqref{chernoff} at \(10Q\) to these
sets. Choosing \(C'\) and then \(r\) sufficiently large gives
\eqref{gain} for the fixed \(Q\). Summing the failure bounds as
above proves the simultaneous assertion.
\end{proof}

\section{The fourth moment and the set of large values}\label{fourth}
For a set \(E\subseteq G\) write \(\calE(E)\) for the number of
solutions of \(x_1+x_2=x_3+x_4\) in \(E^4\). We call this the
additive energy of \(E\). In the previous section we dealt with
sets having small difference set. By the Balog--Szemer\'edi--Gowers
theorem we may remove sets of this type until the remaining set
has small additive energy. We now explain why this helps.

Suppose that \(E\) lies on a list \(M\) already specified.
We would like to locate the large values of \(F_E\) without
specifying the individual elements of \(E\). The following lemma
gives a set of possible locations at each height. The second bound
controls the sizes of these sets and the third bounds the
contribution of the large values we miss. As before \(d_t\)
denotes the number of new bits at height \(t\).

\begin{lemma}\label{kernel}
Let \(E\subset M,\ |E|\le n,\ |M|\le ne^P\) with \(M\) known.
Suppose \(\calE(E)\le n^3 e^{-CP}\), where \(C\) is sufficiently
large and \(P\ge1\). For \(f=F_E/n\) we can describe sets
\(G_t\), \(t=1,1/2,\ldots\), such that
\[
 \sum t^2 d_t\lesssim Le^{-2P},\qquad
 t^2 I(G_t)\le e^{O(P)}/n,\qquad
 \sum t^2 I\{|f|\ge t,\ \xi\notin G_t\}\le e^{-P}/n .
\]
The middle estimate holds separately at each \(t\). An empty
description is permitted. For a single threshold \(t\le1\)
the cost is \(O(t^{-2}Le^{-2P})\).
\end{lemma}
\begin{proof}
We will approximate the sum by linear combinations of translates
of the Fourier sum over \(M\). For this argument it is the
energy of \(M\) that must be small, whereas our hypothesis concerns
only \(E\). We first show how to deal with this distinction.

The known set
can be reduced deterministically to \(M'\) of energy
at most \(n^3e^{-1000P}\), losing at most \(ne^{-100P}\)
points of \(E\). Indeed if the current set \(D\) has larger
energy, then \(p=F_D/n\) with coefficients one satisfies
\(nI|p|^4> e^{-1000P},\ nI|p|^2\le e^P,\ |p|\le e^P\).
The set \(Y=\{|p|\ge e^{-510P}\}\) has
\(I(Y)\ge e^{-1010P}/n\). Phase the mean \(H\) of characters
indexed by \(Y\) so that
\(\sum_{x\in D}\Real H(x)\ge ne^{-510P}\).
Delete the points of \(D\) with \(\Real H(x)\ge e^{-515P}\),
at least \(ne^{-515P}\) points. If \(Z\) is the intersection
with \(E\), Jensen gives
\(\calE(E)\ge\calE(Z)\ge I(Y)(|Z|e^{-515P})^4\).
The assertion follows by summing over at most \(e^{516P}\)
steps. The deleted polynomial has \(nI|f_{\rm del}|^2\le e^{-100P}\).
Thus we can use \(M'\) and the remaining sum, halving the
threshold. Constants below leave room for this change.

We now write \(f\) for the remaining sum divided by \(n\).
Use the norm \(\|h\|^2=nI|h|^2\) on polynomials supported in
\(M'\), whose reproducing kernel is
\(\kappa(y)=n^{-1}\sum_{x\in M'}\chi_x(y)\).
We have \(nI|\kappa|^4\le e^{-1000P}\), \(\|\kappa\|^2\le e^P\).
In particular \(\langle h,\kappa(\cdot-y)\rangle=h(y)\).
We use the convention that the inner product is linear in
its first argument. Begin with \(h=0\), and consider \(v=1,1/2,\ldots\)
in decreasing order. At level \(v\) consider the disjoint
annuli \(v\le|f(y)|<2v\). While \(|h(y)|<v/2\) at a point
of this annulus, add \(z\kappa(\cdot-y)\), choosing a signed
coordinate direction for \(z\) so that
\(\Real(\bar z(f-h)(y))\ge v|z|/4\).
At a fixed \(y\) require the sum of the moduli of all coefficients
used there to be at most \(e^{20P}v n/N\). Choose the largest
\(|z|\le ve^{-P}/8\) consistent with this bound. Once equality
holds in the bound at \(y\), make no more changes there. Each step decreases \(\|f-h\|^2\)
by at least \(v|z|/4\), so
\begin{equation}\label{budget}
                       \sum_{v,y} v|z|\le4
\end{equation}
where repeated visits are counted. The procedure terminates
at every level by the fixed step size apart from the last
step at a point. At the end of level \(v\), \(|h_v|\ge v/2\)
on the annulus except possibly at points where the bound on
the sum of the moduli was attained. By \eqref{budget} the sum
over \(v\) of \(v^2\) times the measure of these points is at
most \(4e^{-20P}/n\).

We next round the coefficients in order to reduce the number
of choices. A large value of the kernel could produce a large
rounding error. For this reason in the formula for \(h_v\)
we replace \(\kappa\) by
\(\kappa_0=\kappa\1_{\{|\kappa|\le e^{-20P}\}}\).
With \(\|g\|=(nI|g|^2)^{1/2}\) also for functions outside
the polynomial space, the pointwise supremum of the changes
has norm at most \(2e^{20P} n I|\kappa-\kappa_0|\le 2e^{-900P}\).
Indeed dominate it by convolution of the absolute omitted
kernel with the accumulated absolute weights at each point,
using normalized convolution and multiplying these weights
by \(N/n\). Their norm is at most \(2e^{20P}\) by the cap
and \(nI|f|^2\le1\). Apply Young's inequality. Geometric
summation bounds the weighted measure lost at tolerance \(v/8\).

At level \(t\) take the clipped formula using all steps at
\(v\ge t\). Independently round each coefficient to multiples
of \(e^{10P}t\) in its own direction, preserving its expectation
by random rounding to the two neighbors. Thus a number between two successive multiples is replaced
by the larger one with probability equal to its fractional
distance from the smaller one. Each nonzero multiple can be
specified by giving the center \(y\) and the direction once
for each unit of \(e^{10P}t\). The expected cost with
weights \(t^2\) is
\[
 \lesssim Le^{-10P}\sum_{v,y}|z|\sum_{t\le v}t
                    \lesssim Le^{-10P}.
\]
For a fixed row the centered summands have modulus at most
\(t\). If \(D\) is the resulting value with mean \(\mu\)
and variance \(V\), expansion gives
\(\E|D|^4\lesssim|\mu|^4+V^2+t^2V\).
When \(|\mu|\ge t/4\), Cauchy--Schwarz gives
\(\Prob\{|D|\ge t/8\}\gtrsim1\).
Repeat independently \(C_1 P\) times. Retain the union of the
successful tests. At each level the expected squared norm
of the noise of one trial is at most
\(e^{11P}\sum_{v\ge t,y}t|z|\lesssim e^{11P}\).
To ensure the size bound for every level, discard any trial
at that level whose squared norm exceeds \(e^{C_2P}\).
This costs less than half the success probability, since
\(\|h_t\|\le2\). Include earlier retained sets at all lower
thresholds. Their sizes sum geometrically. The expected
weighted measure missed on the annuli, and hence on the upper
level sets, is \(O(e^{-10P}/n)\) for \(C_1\) large.
Markov's inequality on this sum and on the cost finishes the
proof, with harmless absolute changes of the constants.
At \(t^2\le1/n\) take \(G_t=G\), which requires no choices.
Above this cutoff the estimate obtained by Markov's inequality
first bounds the number of nonzero units with weights \(t^2\).
Since \(t^2>1/n\) their unweighted number is at most a fixed
power of \(N\). We may therefore specify the level, the trial
and the number of units with the first center for \(O(L)\) bits.
If there is no center we use the empty set and need no bits.
Thus the description consists of labelled records, and no
end symbol is needed at a level without centers.
\end{proof}

We can now state the refinement of Proposition~\ref{input}.
The point is to replace \(QL\) in \eqref{one} by \(QP+Le^{-P}\)
when the set of frequencies is already known to lie on a list
of size at most \(ne^P\).

\begin{lemma}\label{refinement}
Suppose that \(|E|\le n\), \(E\subseteq M\), \(|M|\le ne^P\)
and \(\calE(E)\le n^3e^{-C'P}\), where \(M\) is given. Let
\(Q\) be sufficiently large, \(P\ge CQ\), and
\(1\le Nn/u^2\le N\). If \(I(|F_E|^2\1_{\{|F_E|\ge u\}})>ne^{-Q}\),
we can specify a set \(M'\) such that \(w=|M'\cap E|\) and
\(|M'|\) satisfy the first three bounds in \eqref{one}, using
\[
                   O\big((wn/u^2)(QP+Le^{-P})\big)
\]
bits. The constants in the bounds for \(w\) and \(|M'|\)
are independent of \(P\).
\end{lemma}
We defer the proof to Section~\ref{moments}. The first step
is to use Lemma~\ref{kernel} to locate the large values. The
second is to invert an approximation to the Fourier sum on these
rows. In the latter step the available list permits us to
specify a draw for \(O(P)\) bits on average by \eqref{menu}.

\section{A decomposition of the exceptional set}\label{decomp}
We return to Proposition~\ref{tailsampling}. Fix \(X,a,q_0,U\)
as in \eqref{admit}, with \(q_0\ge q_*\). We shall compare
the sums over a decreasing family of subsets of \(X\).
At each stage we remove some sets with small difference set,
to which Lemma~\ref{difflemma} will apply. The remaining
frequencies have small additive energy. For these we will
use Lemma~\ref{refinement} to reduce the number of choices
needed when we pass from one stage to the next.

We may raise \(U\) to \(N^{-10}\) if necessary,
at loss at most \(C_0^2 N^{-20}\) in \eqref{target}. This
is absorbed by \(a^2 L/m\). For \(q_0\ge L\) the uniform
prediction on the group from \eqref{tilt}, at all heights
above \(C_0 U\), with \eqref{chernoff} at \(q_0\), gives
\eqref{target} with bounded constant. Indeed take \(v=a,a/2,\ldots\) through the first
\(v\le C_0U\), with uniform error \(v/8\), and test at
\(v/2\). We can suppose \(C_0 U\le a\). By \eqref{admit} the sum of \(v^2\) times the measures of
these sets under \(I\) is \(O(ae^{-1000q_0})\),
and the cost \(O(a^2L^2)\). Exponents above \(10L\) need
only be tested at \(10L\), since the population term is then
absorbed by \(a^2 L/m\).

Use \(q=q_0,2q_0,4q_0,\ldots\) through the first \(q\ge 2L\).
Set \(B_{q_0}=X\). At \(q>q_0\) remove pieces from \(B_{q/2}\)
until the remainder \(B_q\) has
\(\calE(B_q)\le a^3 e^{-Hq}\), with \(H\) a sufficiently
large absolute constant. At each removal
the Balog--Szemer\'edi--Gowers theorem \cite{rs} gives a piece of size
\(ae^{-O_H(q)}\) or larger with difference set of size
at most \(ae^{O_H(q)}\). Indeed the current set has size
at least \(ae^{-Hq/3}\) and relative energy at least \(e^{-Hq}\).
Write \(A_q=B_q\setminus B_{2q}\). The last \(B_q\) is empty.
The pieces of \(A_q\) thus satisfy the hypotheses of
\eqref{gain} with exponent \(O_H(q)\).

There are two indices to keep track of. The exponent \(q\)
determines the small exceptional measure we require, and \(k\)
will determine the height of a sum. If we constructed separate
lists of possible frequencies for each \(q\), even a bound
\(O(aL)\) for each would leave a factor of order \(\log L\)
when summed. We give the construction for all \(q\) together.

For \(q>q_0\) and \(x\in B_q\) let \(h_q(x)\) denote the step
at which \(x\) is removed in the construction below. The steps
\(k\) run in decreasing order through the powers of two, starting
at the first one above \(a\) and ending at one. Thus a larger
value of \(h_q(x)\) means earlier removal. For \(x\in B_{2q}\)
we require \(h_q(x)\le h_{2q}(x)\) when both exist.
The lists describing the removals at \(q\) have combined size
\(ae^{O(q)}\). The joint cost with weights \(k\) is \(O(aL)\),
counting a choice used for several \(q\)'s only once. We require for all
\(E\subseteq\{x\in B_q:h_q(x)\le k\}\), \(k\ge1\) dyadic,
\begin{equation}\label{h}
 I\left(|F_E|^2
  \1_{\{|F_E|\ge C_4\sqrt{kq(|E|+a e^{-q})}\}}\right)
             \le (|E|+a e^{-q})e^{-500q}.
\end{equation}
The constant \(C_4\) can be chosen independently of \(H\).

We first make a single construction for all the exponents.
Start with the common set \(B_{2q_0}\). At step \(k>1\) consider
any \(r>q_0\) in our sequence and any nonempty subset \(E\) of
the points still present which belong to \(B_r\). Put
\(n=\max(|E|,\lceil ae^{-r}\rceil)\). If for some coefficients
the square integral above \(\sqrt{krn}\) exceeds \(ne^{-2000r}\),
apply Proposition~\ref{input} with exponent \(2001r\). Remove
from the common set all its points in \(B_r\) on the resulting
list. Give the list and these points index \(r\). Repeat at
this \(k\) until the test fails for every \(r,E\) and every
choice of coefficients. At \(k=1\) give the remaining points
individually, as singleton lists of index zero. Denote the
index and step assigned to \(x\) by \(\iota(x)\) and
\(h_{\rm in}(x)\), respectively.

Each point is removed just once. By \eqref{one} we remove at
least \(w\gtrsim kr\) points at a cost of \(O(wL/k)\) bits,
including the parameters of the list. Thus the cost with
weights \(k\) is \(O(aL)\), and the combined size of all
initial lists of index at most \(q\) is at most \(ae^{Cq}\).

For a given \(q\) the lists of index greater than \(q\) may
be too large. We replace them by induction in decreasing order
of \(q\). Let \(M_q(k)\) be the union of the lists for \(q\)
through step \(k\), including points specified individually.
Our induction assertions are
\begin{align*}
 \{x\in B_q:h_q(x)\ge k\}&\subseteq M_q(k),&
 \sum_{\text{lists for }q}\!|\text{list}|&\le ae^{C_6q},\\
 h_q(x)&=h_{\rm in}(x)\quad(\iota(x)\le q,\ x\in B_q),&
 h_q(x)&\le h_{2q}(x)\quad(x\in B_{2q}).
\end{align*}
The first assertion only asks that the points removed occur
on the lists. Their identities need not be specified. At the
largest \(q\) we have \(B_q=\varnothing\), so there is nothing
to prove.

Suppose the construction has been made at \(2q\). At \(q\)
use the initial lists of index at most \(q\) at their original
steps for the points with \(\iota(x)\le q\). Every other point
of \(B_q\) belongs to \(B_{2q}\), since it was first removed
from \(B_{\iota(x)}\). Make such a point available at step
\(h_{2q}(x)\) and keep it available until removed at \(q\).
At each step \(k\) consider all \(q_0<r\le q\) in the sequence
and all nonempty subsets \(E\) of the available points. Put
\[
     n=\max(|E|,\lceil ae^{-r}\rceil),\qquad
     \delta_q=\tfrac14(q^{-1/8}+(q/L)^{1/8}).
\]
The factor \(\delta_q\) will allow us to add the errors at
successive refinements.
If \(k>\delta_q^{-2}\) and the square integral above
\(\delta_q\sqrt{krn}\) exceeds \(n\delta_q^2 e^{-2000r}\)
for some choice of coefficients, apply
Lemma~\ref{refinement} with
\[
       Q=\lceil2001r+4\log(2/\delta_q)\rceil,\qquad
       P=C_5 q .
\]
To justify this application write \(u=\delta_q\sqrt{krn}\).
We have \(u^2\ge n\) and the test implies \(u\le n\), giving
\(1\le Nn/u^2\le N\). At each \(k\) give the initial lists
first, followed by the refinements in decreasing order of \(q\).
Thus \(M_{2q}(k)\) is known and contains \(E\). Moreover
\[
   |M_{2q}(k)|\le ae^{2C_6q}\le ne^{2C_6q+r},\qquad
   \calE(E)\le a^3e^{-Hq}\le n^3e^{-Hq+3r}.
\]
Here \(Q=O(q)\). By the last assertion of Lemma~\ref{refinement}
we can first choose \(C_6\) so that each new list has size at
most \(we^{C_6q}/2\) and the initial lists of index at most
\(q\) have combined size at most \(ae^{C_6q}/2\). We allow
also for singletons in the former bound. Next take \(C_5\)
large compared with \(C_6\), and finally \(H\) large compared
with \(C_5\). This verifies the remaining hypotheses of the
lemma.

Remove all available points on the new list, giving them time
\(h_q=k\), and repeat at the same step until all tests fail.
When \(k\le\delta_q^{-2}\) simply remove every available point,
giving its index in \(M_{2q}(k)\). Each such point contributes
one singleton to \(M_q(k)\). Since the new removals are disjoint,
the sum of their \(w\)'s, counting singletons, is at most \(a\).
This proves the size bound. No point is removed before it becomes
available, and a point retaining its initial time does so also
at \(2q\) if it belongs to \(B_{2q}\). This proves all the
induction assertions.

For an application of Lemma~\ref{refinement} the cost per
point removed, with weight \(k\), is at most
\[
 C\delta_q^{-2}
      \big(q(1+\log(2/\delta_q))+L e^{-C_5q}\big).
\]
This includes \(O(L)\) bits per application for parameters.
Indeed, the fourth moment gives
\(u^2ne^{-Q}\le I|F_E|^4\le n^3e^{-C'P}\). Since
\(w/n\ge e^{-O(Q)}\), already \((wn/u^2)Le^{-P}\gtrsim L\).
The first term of the cost is
\(O(L^{1/4} q^{3/4}(1+\log(4L/q)))\) by the second summand in
\(\delta_q\), and the other is \(O(Lq^{1/4}e^{-C_5q})\)
by the first. Each sums to \(O(L)\) over the geometric sequence.

For \(k\le\delta_q^{-2}\) specifying a nonempty subset of \(j\)
points by index takes \(O(j(q+\log(ea/j)))\) bits by the
binomial bound, including the count. Since \(j\log(ea/j)\le a\),
the weighted cost of these steps, summed over \(q\), is at most
\[
    C a\sum_q q\delta_q^{-2}
        \lesssim a L^{1/4}\sum_q q^{3/4}\lesssim aL .
\]
Marking the end of every step costs \(O(a)\) per \(q\).
This proves the asserted joint cost.

We now prove \eqref{h}. At the top step the claim follows from
\(|F_E|\le |E|\). Otherwise consider the end of step \(2k\).
For \(E\subseteq\{x\in B_q:h_q(x)\le k\}\), put
\[
 E_{\rm in}=\{x\in E:h_{\rm in}(x)\le k\},\qquad
 E_p=\{x\in E\cap B_{2p}:h_p(x)\le k<h_{2p}(x)\}
       \quad(p=q,2q,\ldots).
\]
These sets partition \(E\). In fact if \(h_{\rm in}(x)>k\)
then \(\iota(x)>q\), and the nondecreasing sequence of times
from \(h_q(x)\) to \(h_{\iota(x)}(x)=h_{\rm in}(x)\) crosses
\(k\) exactly once. Any further times equal \(h_{\rm in}(x)\).

The points of \(E_{\rm in}\) were still present in the initial
construction after step \(2k\). Those of \(E_p\) were available
at \(p\) by step \(2k\) and were left over after that step.
In particular \(2k>\delta_p^{-2}\) if \(E_p\ne\varnothing\).
We may therefore use the failed test with \(r=q\) on each
nonempty part \(T\), retaining the coefficients of \(F_E\).
Write \(\eta_T=1\) for the initial part and \(\eta_T=\delta_p\)
for \(E_p\). With \(n_T=\max(|T|,\lceil ae^{-q}\rceil)\) and
\(v_T=\eta_T\sqrt{2kqn_T}\) we have
\[
       I(|F_T|^2\1_{\{|F_T|\ge v_T\}})
                         \le n_T\eta_T^2 e^{-2000q}.
\]
Put \(D=|E|+ae^{-q}\). We may assume \(E\ne\varnothing\),
so \(n_T\le2D\). Both geometric sums in \(\sum_p\delta_p\)
are bounded. Hence \(\sum_T v_T\le (C_4/2)\sqrt{kqD}\) for an
absolute \(C_4\). On \(\{|F_E|\ge C_4\sqrt{kqD}\}\) it follows that
\[
   |F_E|\le 2\sum_T |F_T|\1_{\{|F_T|\ge v_T\}} .
\]
The \(L^2(I)\) norm of the right hand side is at most
\(2\sqrt{2D}\,e^{-1000q}\sum_T\eta_T\). Squaring gives \eqref{h}.

We next compare two consecutive remainders. The point of
grouping positions into intervals is to limit the number of
different sets that must be tested as the height changes.
Write \(l\) for the least dyadic number at least
\(U^2/(q_0 a)\). We can suppose \(U\le a\).
At \(q>q_0\) order \(B_q\) by increasing \(h_q\), breaking
ties arbitrarily. Divide the ordering into consecutive intervals
of \(\max(1,\lfloor ae^{-q}\rfloor)\) positions, the last
possibly shorter. There are at most \(3e^q\) intervals.
Write \(R_q(k)\) for the union of whole intervals on which
\(h_q\le k\). In particular \(R_q(k)=\varnothing\) if \(k<1\).
At \(q_0\) put \(R_{q_0}(k)=X\) for \(k\ge l\).
Use dyadic \(k\) from \(N^{-30}\) (rounded down) through
the first power of two above \(a\). We consider \(k\ge l\) at \(q_0\), and \(k\ge1\) at larger
values of \(q\). Take
\(k'\in\{k,k/2,k/4,k/8\}\). There is the identity
\begin{equation}\label{diff}
 F_{R_q(k)}-F_{R_{2q}(k')}=F_J+F_E+F_D-F_{D'} .
\end{equation}
Here \(J=R_q(k)\cap A_q\). The set \(E\) consists of
points of \(R_q(k)\cap B_{2q}\) in intervals lying wholly
in \(h_{2q}>k'\). The set \(D\) consists of those in the
one interval straddling that cut, if present. Finally
\(D'=R_{2q}(k')\setminus R_q(k)\) is in the one interval
straddling the current cut, by monotonicity and \(k'\le k\).
If \(k'<1\), then \(E=R_q(k)\cap B_{2q}\) and
\(D=D'=\varnothing\). In every case \(|D|\le ae^{-2q}\),
\(|D'|\le ae^{-q}\), and all four sets lie in \(h_q\le k\)
when \(q>q_0\).
Both cuts are specified by giving the number of whole intervals
below each cut and whether one more interval meets both sides.
For fixed orderings and sets these data determine the four
sets in \eqref{diff}. The two cuts give at most
\(C e^q e^{2q}\le e^{4q}\) possibilities over all \(k,k'\).

We allow rounding by fixed factors in the denominators
\[
 d_J=|A_q|+ae^{-q},\quad d_D=d_{D'}=a e^{-q/2},\quad
 d_E=|E|+a e^{-q}+kq .
\]
For each of the four sets we consider the exceptional set of
rows on which
\begin{equation}\label{bad}
                    |F_T|>C_7\sqrt{kq d_T}
                 \qquad(T=J,E,D,D').
\end{equation}
At \(q=q_0\), replace every \(d_T\) by \(a+kq\).
Let \(G_{q,k}\) be the union of these exceptional sets over
\(T\) and the four choices of \(k'\). Define \(G^*_{q,k}\) in
the same way with \(C_7/10\) in place of \(C_7\). With \(C_7\)
sufficiently large we have
\begin{equation}\label{true}
                   \sum_k k I(G^*_{q,k})\le e^{-400q}.
\end{equation}
Indeed for a fixed set sum the geometric series in \(k\)
at each row and apply \eqref{h} at its least eligible \(k\).
At the first order use \eqref{admit}. The extra \(kq\)
in a denominator may be dropped here. We can ignore \(kq>a\)
in the tests, by the supremum bound.

Put \(Z=\sum_{q,k} kq\1_{G_{q,k}}\). Fix a row \(\xi\).
At a given \(q\) let \(b_q\) be the largest \(k\) with
\(\xi\in G_{q,k}\), or zero if there is none. Start with
\(k_{q_0}=\max(l,2\max_{p\ge q_0}b_p)\) and put
\[
             k_{2q}=\max(k_q/8,2\max_{p\ge2q}b_p).
\]
Then \(k_q/8\le k_{2q}\le k_q\) and \(\xi\notin G_{q,k_q}\). Stop at an empty remainder when \(k_q<1\) after the
first step, or at the last, empty \(B_q\). All necessary
indices are within the indicated range since \(U\ge N^{-10}\).
We have
\[
 \sum q k_q\lesssim q_0 l+Z,\qquad
 \sum_q (|E|+|A_q|+a e^{-q/2})\lesssim a.
\]
For the first estimate sum the recursion using
\(\sum_{q\le p}q\le2p\). For the second, the actual sets
\(B_q\cap\{h_q\le k_q\}\) decrease, starting with \(X\).
Each \(E\) belongs to the difference of two successive
actual sets. In \eqref{bad} one may drop the added \(kq\)
at the cost of an absolute factor in the resulting upper bound for \(|F_T|\),
using \(|F_T|\le |T|\) if \(kq>|T|\).
Cauchy--Schwarz in \eqref{diff} now gives
\begin{equation}\label{row}
                 |F_X|^2\le C_8(U^2+a Z).
\end{equation}
Take \(C_0^2>2C_8\) in \eqref{target}. Neither the size
of \(H\) nor the constants of \eqref{gain} enter this choice.
It remains to show
\begin{equation}\label{goal}
 SZ\le (C_{\theta,A}+\theta \mathcal K)(aL/m+e^{-q_0})
\end{equation}
for an arbitrarily small fixed \(\theta>0\), taking \(q_*\)
large enough. We do this in two steps.

\section{Summing the errors}\label{sumerrors}
We first treat \(J,D,D'\) in \eqref{diff}. For \(J\) we can
use \eqref{gain}. The other two sets are short enough for
\eqref{samv} to suffice. For \(J\) order \(A_q\) by the current cut. For \(D\) take
each interval of the next ordering separately and order its
members by the current cut. For \(D'\) take each interval of
the current ordering restricted to \(B_{2q}\), ordering its
members by the next cut. Omit singleton intervals in the
last two cases, since they cannot straddle a cut. At \(q_0\)
the current cut is trivial. In each case we have disjoint
blocks of sizes \(n_i\), with an initial segment of one block required
for each test. Put \(d=d_T\), using \(a\) at the initial
order. For fixed \(q\) we have
\[
 \sum_i n_i^2/d\lesssim
 \begin{cases}
 |A_q| & (J),\\
 a e^{-q/2} &(D,D').
 \end{cases}
\]
For \(J\) there is just one block.

Pad each block to the next power of two and bisect repeatedly.
An initial segment is a disjoint union of at most one of
the resulting intervals at each depth \(j\). For each such
interval containing \(n>0\) elements use
\eqref{costv} at exponent
\[
      Q=\lceil C_H(q+j+\log(2a/n))\rceil,\qquad
      \text{absolute tolerance } u_j=c(j+1)^{-2}\sqrt{kq d}
\]
in the unnormalized sum. Start when \(u_j<100 n\), giving
zero before that, rounding the tolerance down to the adjacent
grid value. We approximate the sums over whole intervals before choosing
the initial segment. The exponent covers the
number and difference set sizes of the pieces for every
subset of \(A_q\) by intersection. Each interval costs
\(O_{C_0}((j+1)^4 n^2 QL/(qd))\) with weights \(k\),
including its identifier and size at its first request.
The endpoint of the initial segment for each test costs \(O(L)\)
bits and is needed only for \(k\le a/q\). This costs \(O(aL)\)
in all, using \(\sum_q1/q\lesssim1\). At depth \(j\), \(\sum n^2\le 2^{1-j}\sum n_i^2\).
The same bound with logarithms follows from
\(x\log(2a/x)\lesssim y\log(2a/y)\) for \(0<x\le y\le a\),
using \(y=\min(a,2^{1-j}n_i)\). For \(J\) use also
\(n_i^2\log(2a/n_i)/d\lesssim q n_i\), by the floor
\(d\ge ae^{-q}\). For the end intervals the corresponding
sum is \(O(qae^{-q/2})\), using \(n_i\le ae^{-q}\).
Thus over all orders the weighted cost is \(O_H(aL)\).

The error measured by \(I\) with weights \(kq\) for an interval
is at most \(C(j+1)^4 n e^{-100Q}/d\) by \eqref{popv}.
These bounds sum to at most \(e^{-100q}\) at a given order.
Test the predicted sums at half the threshold in \eqref{bad}.
The sum of the tolerances is at most a tenth of that threshold.
Equations \eqref{true} and \eqref{maxprob} bound the predicted
events by \(O_A(e^{-8q_0}+aL/m)\).
The remaining weighted sample error per interval for \(D,D'\)
is bounded by
\[
          C_{C_0} \mathcal K(j+1)^4 (n^2 L/m+n e^{-10Q})/d .
\]
For \(J\) use \eqref{gain}, replacing \(C_{C_0}\mathcal K\) by
\(C_{\zeta,A,C_0}+\zeta \mathcal K\) and 10 by 5 in the exponent,
with an absolute factor for rounding tolerances.
Since the \(A_q\) are disjoint, the coefficient of \(\mathcal K\)
in \eqref{goal} from \(J\) is \(O(\zeta)\). For \(D,D'\) the
factor \(e^{-q/2}\) in the sum of \(n_i^2/d\), together with
the exponential bound for the other term, gives
\(O_{C_0}(e^{-q_*/2})\). Thus we may first take \(\zeta\)
small and then \(q_*\) large. The estimate for \(E\) below
is independent of \(\mathcal K\).

It remains to test \(E\). Here neither of the preceding
savings is available. We shall use two approximations to
the same sum, one accurate on every row and the other
inexpensive to specify. We first use the latter approximation
for all pieces together. Where its error is large we will
compare it to the first approximation, separately for pieces
of a given size. This permits us to use a larger exponent in
\eqref{maxprob} on the set where the two approximations differ.

Every element of \(E\) has \(h_{2q}>k'\ge k/8\). It has
therefore appeared on the lists for \(2q\) through step \(k/8\).
We count these lists once, with at most eight times their
original weighted cost.

For a fixed \(q\), partition \(B_{2q}\) into \(A_p\),
\(p=2q,4q,\ldots\), joining the groups from the first
\(p\ge \sqrt{qL}\) onwards into one group \(B_p\), with
\(p\ge2q\). Denote the resulting sets by \(Y_p\). Write
\[
 r=p/q,\qquad w=r^{-1/4},\qquad b_p=a e^{-q}r^{-4},\qquad
 a_p=|Y_p|+b_p,\qquad d_p=|E\cap Y_p|+b_p+kqw .
\]
We omit empty sets. We have \(\sum_p d_p\lesssim d_E\),
\(\sum_p w\lesssim1\). Use tolerances
\(u_p=c\sqrt{kq w d_p}\). Their sum is at most
\(C c\sqrt{kq d_E}\). The set \(E\cap Y_p\) is one of
at most \(e^{4q}\) fixed sets, determined by its interval
cuts once the orderings and \(Y_p\) are fixed. All sizes in
these tolerances can be given within
a factor two. At each \(k\le a/q\) specify the two cut
indices and dyadic sizes, for all four choices of \(k'\).
Specifying the dyadic sizes and other parameters takes
\(O(\log(2L))\) bits per \(q,p,k\). These choices,
apart from the cut indices of \(O(q)\) bits, cost \(O(aL)\)
in all, since there are \(O(\log^2(2L))\) pairs and
\(\sum_{k\le a} k\le2a\). The cut indices cost
\(O(a)\) per pair. The permitted parameters in a description
are discretized using these dyadic sizes. One can always use
a smaller fixed \(c\) to allow for roundings.

We give two estimates for the same functions. One, \(U_p\),
is accurate everywhere to within \(u_p\). The other, \(V_p\),
costs less and satisfies for a given \(q,p\)
\begin{equation}\label{secondary}
  \sum_k k I\{\text{some }|F_{E\cap Y_p}-V_p|>2u_p\}
                          \le e^{-50p},
\end{equation}
where we take the union over the four tests. Their extra costs
with weights \(k\), apart from the parameters and common lists,
are bounded respectively by
\begin{align}
 &C a_p w^{-1}(1+(\log r)/q)L,\label{unif}\\
 &C a_p w^{-1}(1+(\log r)/q)(p+\log(2L))+C a L e^{-p}.
                                                     \label{cheap}
\end{align}
In addition we will use a single index of \(O(L)\) bits at
each \(k\), common to the approximations \(V_p\) for all
\(q,p\) and all four tests.

We first prove \eqref{unif}. Fix \(q,p\). We want a single
distribution as in Section~\ref{appr} which will approximate
the sums over all the sets \(E\cap Y_p\) as \(k\) decreases.
The two intervals containing a frequency in the orderings
of \(B_q\) and \(B_{2q}\) determine whether it belongs to \(E\).
Accordingly, in addition to the frequency and the choice of
phase in \(\mathcal U\), we include the two interval indices,
which have at most \(e^{O(q)}\) possibilities.

Use \(a_p\) rounded up to a power of two in place of \(n\)
in Section~\ref{appr}. Start both distributions at \(*\).
As soon as a whole interval in \(B_{2q}\) lies in
\(\{h_{2q}>k/8\}\), all its points are on the lists available
at this step. For each such interval use a separate copy of
these lists with all possible first interval indices and phases.
We start at the first \(k\le a/q\), adding at once all
intervals already eligible. The endpoint costs \(O(q)\) bits
per such step. In \(\mu\), move the mass for the actual
points of \(Y_p\) in that interval
from \(*\) to the corresponding positions, with their actual
interval indices and the phase probabilities determined by
the coefficients. In \(\nu\), distribute a fraction \(1/(2J_0)\)
of the mass at \(*\) equally over the new possibilities, where
\(J_0=\lceil3e^{2q}\rceil\) bounds the number of intervals.
Only the latter distribution has to be specified.

The total relative entropy added in this way is
\(O(q+\log r)\). To see this, let \(p_0\ge1/2\) be the mass of
\(\mu\) at \(*\) just before an interval is added. For each
new position \(z\) let \(p_z\) be its new mass under \(\mu\)
and \(\nu'_z\) the fraction of the old mass of \(\nu\) at
\(*\) assigned to \(z\). Subtracting the contributions to the
relative entropy before and after this change gives an increase
of at most
\[
               \sum_z p_z\log(p_z/(p_0\nu'_z))+1/J_0 .
\]
Here we used \(-\log(1-1/(2J_0))\le1/J_0\). Since
\(p_z\le1/(2a_p)\), \(\nu'_z\ge e^{-O(q)}/a\) and
\(a_p\ge ae^{-q}r^{-4}\), the logarithm is bounded above by
\(C(q+\log r)\).
The new masses sum to at most one over all the intervals.
This proves the assertion.

When \(|E\cap Y_p|\le u_p\) we may use the zero approximation.
Otherwise \(kqw\lesssim |E\cap Y_p|\) with a constant depending
on \(c\). Let \(D\) be the set of positions selected by the two
interval cuts. Its probability under \(\mu\) is at most \(d_p/a_p\).
If \(\nu(D)>C d_p/a_p\), use \eqref{tilt} with \(b=-\1_D\)
and a small constant \(\theta\). This decreases the relative
entropy by at least a constant times \(d_p/a_p\).
Once \(\nu(D)\le C d_p/a_p\), an error larger than \(u_p\)
in the sum gives a signed component of \(\phi_\xi\1_D\) for
which the means differ by \(\gtrsim u_p/a_p\). Its second
moment under \(\nu\) is \(O(d_p/a_p)\). With
\(\theta=c'\sqrt{kqw/d_p}\), \eqref{tilt} gives a decrease
of at least \(c''kqw/a_p\). Recheck all four choices of
\(k'\) after each change, repeating the change with
\(b=-\1_D\) whenever the mass bound fails. This too decreases
the entropy by at least \(c''kqw/a_p\), since \(d_p\ge kqw\).
The total number of changes with weights
\(k\) is \(O(a_pw^{-1}(1+(\log r)/q))\). Specifying the row,
component, sign and choice of \(k'\) takes \(O(L)\) bits,
which proves \eqref{unif}.

For \eqref{cheap} we reduce the number of choices of the row
in this argument. We first use Lemma~\ref{kernel} to give
sets in which the large values must lie, apart from a small
exceptional set.
Treat each pair of cuts giving a nonempty \(T=E\cap Y_p\)
separately, even if two pairs give the same set. At its first
use the order \(2q\) lists then available form a known \(M\)
of size \(ae^{O(q)}\). Use a dyadic \(n\) between
\(|T|+b_p\) and twice that number, capped at \(a\) if needed.
This changes comparisons by at most a constant. We have
\(a/n\le e^q r^4\), and \(\calE(T)\le a^3 e^{-Hp}\).
Use Lemma~\ref{kernel} at parameter \(C_9p\), with \(C_9\)
large compared to the list size constant, then \(H\) large
compared to \(C_9\). Specify the sets of rows in that lemma down to the threshold
\[
                     t=c'\sqrt{kqw/n}
\]
rounded down, at every use. We need these only for active
tests and take \(c'\) small. On the complement of these
sets predict zero. The ignored part of the error in
\eqref{secondary} is at most \(e^{-80p}\). Indeed \(u_p\ge nt\)
with the constant chosen appropriately, and
\(k\lesssim nt^2/(qw)\). Thus the missed measure summed with
weights \(k\) is \(O(e^{-C_9p}/(qw))\) per fixed set, and
there are \(O(e^{4q})\) sets. The cost is at most
\(C ae^{4q} L e^{-2C_9p}/(qw)\le C a L e^{-p}\).
With the first center we can specify the two cuts, the step
at which the set was first used and its parameters in \(O(L)\)
bits,
since all lists through that use have already been given.
An empty sequence uses the default in Lemma~\ref{kernel},
the empty set above its cutoff and all rows below it.
The possible row sets at any step have measure
\(O(e^{C_{10}p}/k)\) by the same substitution.

Repeat the construction of the distribution for \eqref{unif}
from the beginning,
only correcting sums on their possible row sets, and stop
when the union of remaining errors on these sets has measure
at most \(e^{-80p}/(k L^2)\). This proves \eqref{secondary}
on summing over the \(O(L)\) heights. We explain why a correction
of a sum now requires only \(O(p+\log(2L))\) bits.

Fix \(k\), the preceding descriptions and the possible row
sets for this step. By a target we mean the sets \(Y_p\),
their interval labels and coefficients, and the cuts determining
all the sums to be approximated at this step. We may round the
coefficients within the closed unit disk to a net of mesh
\(N^{-100}\), using these coefficients throughout the construction
of \(V_p\). Run the corrections at half the tolerance. This
leaves room for the rounding error, since \(k\ge N^{-30}/2\),
\(d_p\ge kqw\) and \(r\lesssim L\). There are at most
\(\exp(N^{O(1)})\) rounded targets, including all labels.

For each \(q,p\), each test and each successive correction of
a sum, prepare a fresh table of \(\lceil e^{C_{11}p}L^4\rceil\)
independent uniform points of its possible row set, omitting
empty sets. Whenever a correction is needed, some test has
error measure greater than \(e^{-80p}/(4kL^2)\). Choose such
a test before reading its next table. Since its possible row
set has measure \(O(e^{C_{10}p}/k)\), the conditional probability
of missing all its errors is at most \(N^{-C_{12}}\) for any
fixed \(C_{12}\), taking \(C_{11}\) sufficiently large.
A point in the table costs \(O(p+\log(2L))\) bits by index.
The changes of mass use only the test number.

The entropy bound and the lower bound on \(k\) give a polynomial
bound in \(N\) for the total number of corrections, including
all \(q,p\) at this \(k\). Thus with probability at least \(1/2\)
one collection of tables works for a fixed target throughout
this step. Among \(N^{C_{13}}\) independent collections, with
positive probability every rounded target has a suitable
collection, by the union bound. Fix such collections for each
possible prior description. Giving one index for the whole
step costs \(O(L)\) bits. This proves \eqref{cheap}.

We now sum the costs. For a fixed ratio \(r\) we have
\begin{equation}\label{ap}
                   \sum_{q:\,p=rq} a_p\lesssim a .
\end{equation}
The unjoined groups are disjoint. For the joined group
\(q\asymp L/r^2\), so it occurs only boundedly many times
at this ratio. The floors sum geometrically. Also
\(p\lesssim L/r\) and \(r\lesssim\sqrt L\).
Thus \eqref{cheap} sums to \(O(aL)\), using
\[
 \sum_{r=2,4,\ldots\lesssim\sqrt L}
 r^{1/4}(1+\log r)(L/r+\log(2L))\lesssim L .
\]
Use as the first event the sum of the \(V_p\)'s exceeding
half the threshold of \eqref{bad} in modulus for any of the
four tests. By \eqref{secondary} and \eqref{true}, its
weighted population bound at \(q\) is less than \(e^{-20q}\).
Formula \eqref{maxprob} controls the first events.

If \eqref{bad} holds for \(E\) but the first event fails, then
for some \(p\) we have
\(|U_p-V_p|>3u_p\), taking \(c\) small. For fixed \(r\)
these difference events at \(q,k\) have population bound
\eqref{secondary} with \(p=rq\). Take the maximum with
weights \(p\) at \(k\) and divide by \(r\), as in
\eqref{maxprob}. By \eqref{ap} and \eqref{unif} the needed
weighted length is at most \(CaL(1+r^{1/4}(1+\log r))\),
including the common lists and the choices for all \(V_p\). After division by
\(r\) this is summable over dyadic ratios. We obtain
\(O_A(aL/m+e^{-8q_0})\) for the remaining tests. This proves
\eqref{goal}. All the probability estimates hold simultaneously
by the string counts, with the rows and coefficients of
each witness allowed to depend on the sample.

On \(|F_X|\ge C_0 U\), inequality \eqref{row} implies
\(|F_X|^2\le2C_8 a Z\). Inserting \eqref{goal}, we obtain
\[
 S(|F_X|^2\1_{\{|F_X|\ge C_0 U\}})\le
 2C_8(C_{\theta,A}+\theta \mathcal K)(a^2L/m+a e^{-q_0}).
\]
The cases reduced at the outset of Section~\ref{decomp} add a bounded
constant. Taking \(\theta<1/(4C_8)\) gives \(\mathcal K\le C_A+\mathcal K/2\)
by the definition of \(\mathcal K\), which is finite since the numerator
is at most \(a^2\). This proves \eqref{target} uniformly.

\begin{proof}[Deduction of the upper bound in Theorem~\ref{main}]
It remains to pass from the predictions to the squared norm.
Fix a small \(\rho>0\). For a unit vector \(y\) on at most
\(s\) frequencies write \(P_y=\sum_x y_x\chi_x\). Put the nonzero entries
of modulus at most \(1/\sqrt s\) in group zero and entries
with \(2^{j-1}<\sqrt s |y_x|\le2^j\) in group \(j\ge1\).
With \(a_0=s,\ a_j=\lfloor4s4^{-j}\rfloor\) for \(j\ge1\),
we can write
\[
             P_y=\sum_j 2F_{X_j}/\sqrt{a_j},\qquad |X_j|\le a_j,
\]
omitting empty groups. Use levels \(t=2\sqrt s(1+\rho)^{-i}\)
for \(i=0,1,\ldots\) through the first \(t<\rho\).
At each level use \eqref{costv}--\eqref{samv} for each
\(F_{X_j}/a_j\) with \(Q=Q_0+j\) at tolerance
\(c\rho t/((j+1)^2\sqrt{a_j})\), rounding down and giving
zero when the tolerance exceeds one. Let \(P'_t\) denote the sum of the rescaled approximations,
\(d_t\) the number of new bits used at height \(t\), and
\(D_t=\sum_{u\ge t}d_u\) the number used through this height.
Then
\begin{align*}
 \sum t^2 d_t&\lesssim_{\rho,Q_0} sL,\\
 \sum t^2 \lambda\{|P_y-P'_t|>\rho t\}
     &\lesssim_{\rho,A} sL/m+e^{-5Q_0},\qquad \lambda=I,S .
\end{align*}
Indeed a dyadic level is used \(O_\rho(1)\) times and
\(\sum_j(j+1)^5a_j\lesssim s\). The same population
estimate, with constants adjusted, follows if the tolerance
is halved. The choices down to height \(t\) determine \(P'_t\).

For \(G_t=\{|P'_t|\ge t\}\), with the same probability
convention, Bernstein's inequality or the exponential bound
with parameters \(\pm c\rho\) gives
\[
         |S(G_t)-I(G_t)|\le \rho I(G_t)+C_{\rho,A}(L+D_t)/m .
\]
Multiply by \(t^2(1-(1+\rho)^{-2})\) and sum. At each row
the sum of these weights over \(t\le u\), for \(0\le u\le
2\sqrt s\), is between \(u^2/(1+\rho)^2-\rho^2\) and \(u^2\).
Off the error at \(t\) the indicator is between the true
tests at \((1+\rho)t\) and \((1-\rho)t\). Thus using
\(I|P_y|^2=1\) and summing the cumulative lengths gives
\[
       \big|S(|P_y|^2)-1\big|
       \le C\rho(1+S|P_y|^2)
          +C_{\rho,A}e^{-5Q_0}
          + C_{\rho,Q_0,A}sL/m .
\]
Choose \(\rho\) small, then \(Q_0\) large, then the sampling
constant large. This proves the upper bound in the range under consideration.
For \(m>N^4\)
only independent sampling applies. Hoeffding's inequality and
a union bound give modulus at most \(\eps/s\) for the average
of every nontrivial character for large \(N\), and expansion of the square
suffices. Bounded \(N\) follows by the same argument after
enlarging the sampling constant. When we choose all \(N\)
distinct rows, \eqref{rip} holds with equality by orthogonality.
\end{proof}

We finish by justifying the assertion in the introduction
concerning the class of vectors in \cite{bik}. Suppose
\(\|y\|_1\le\sqrt s\|y\|_2\). Order the entries of \(y\) by
decreasing modulus and denote by \(y^{(1)},y^{(2)},\ldots\) its
restrictions to successive sets of \(s\) indices, the last
possibly shorter. Each entry after the first set is bounded by
the average modulus on the preceding set. Thus
\[
 \sum_j\|y^{(j)}\|_2\le\|y\|_2+s^{-1/2}\|y\|_1\le2\|y\|_2.
\]
Let \(T\) denote the matrix of sampled rows divided by \(\sqrt m\).
Apply the upper bound with order \(\min(2s,N)\) and constant
\(\eps/4\). On the union of any two of the sets the corresponding
principal submatrix of \(T^*T-\mathrm{Id}\) has norm at most \(\eps/4\).
It follows that
\[
 \big|\|Ty\|_2^2-\|y\|_2^2\big|
 \le\sum_{j,k}|\langle (T^*T-\mathrm{Id})y^{(j)},y^{(k)}\rangle|
 \le\frac{\eps}{4}\Big(\sum_j\|y^{(j)}\|_2\Big)^2
 \le\eps\|y\|_2^2 .
\]
The bound for \(m\) changes only by a constant depending on
\(\eps\) and \(A\).

\section{Large values of a Fourier sum}\label{maxchoice}

It remains to prove Proposition~\ref{input} and Lemma~\ref{refinement}.
In this part of the proof we frequently interchange the roles
of the frequencies and the points at which a sum is large.
It is convenient to use counting measure on both copies of
\(G\) and the normalization
\[
            (Vf)_\xi=N^{-1/2}\sum_{x\in G}f_x e(\pm x\xi/N).
\]
Either sign is allowed. Thus \(V\) is unitary and its inverse
\(V^*\) is obtained by changing the sign.

Suppose \(|f|\le\1_X/\sqrt a\) with \(|X|\le a\), so
\(\|f\|_2\le1\). The number of points at which \(|Vf|\ge1/\sqrt b\)
is at most \(b\). For \(F\subseteq G\) and \(t>0\) put
\[
 W_b(f,F,t)=\sum_{\substack{\xi\in F\\ |(Vf)_\xi|\ge t/\sqrt b}}
                    |(Vf)_\xi|^2,\qquad W_b(f,t)=W_b(f,G,t).
\]
We omit \(t\) when it is one. To recover the notation of
Proposition~\ref{input} take \(a=n,\ f_x=c_x\1_X(x)/\sqrt n\)
and \(b=Nn/u^2\). Then
\[
 W_b(f)=n^{-1}I(|F_X|^2\1_{\{|F_X|\ge u\}}),\qquad
                   ab/N=n^2/u^2 .
\]
Thus it suffices to prove the following proposition.

\begin{prop}\label{normalized}
Suppose \(|X|\le a\le N,\ |f|\le\1_X/\sqrt a\) and
\(W_b(f)\ge e^{-Q}\) with \(Q\ge Q_*\) sufficiently large.
Put \(D=ab/N\). There is a set \(M\) of size at most
\(ae^{O(Q)}\) which meets \(X\) in \(va\) points, where
\[
             v\gtrsim 1/D,\quad v\ge e^{-O(Q)},\qquad
                    \text{cost}\lesssim v D L Q .
\]
\end{prop}

Here \(v\) is a proportion of the size bound \(a\).
In particular the upper bound for \(|M|\) is also
\(va e^{O(Q)}\). With \(w=va\) and \(D=n^2/u^2\) these are the
four bounds in \eqref{one}. Since \(vD\gtrsim1\), the cost
allowed is at least a constant multiple of \(LQ\). Hence a
bounded number of parameters of \(O(L)\) bits each may be
specified freely. We have \(D\ge 1\) and
\(|X|/a\ge\max(e^{-Q},D^{-1/2})\) by unitarity and
\(|(Vf)_\xi|\le |X|/\sqrt{aN}\). If \(b>N\) we have
\(D>a\) and may specify the elements of \(X\) individually. For \(Q\ge L\) use the whole group, and
\(b<1\) is impossible. In intermediate arguments we allow
\(Q\le C L\) for any fixed \(C\), say \(C=100\), to accommodate
\(30Q\) and \(40Q_i\) below when the original \(Q<L\).
We make no attempt to optimize the absolute constant \(Q_*\).
Integers, dyadic exponents, and
counts of polynomial size cost \(O(L)\) bits. We give sizes
and doubling bounds by integers or dyadic upper bounds if
they are not already known. Heights are prescribed by the
parameters of the assertion or by the preceding data.

We first give the version of \eqref{uniformcost} at one
height that will be used repeatedly. The dependence on the
\(\ell^1\) norm is important when this lemma is applied to the
inverse transform.
\begin{lemma}\label{predictlemma}
Suppose a list of size \(M\) and parameters \(R,\delta>0\)
are given. If \(f\) is supported on the list and
\(\|f\|_2\le 1,\ \|f\|_1\le R\), we can specify \(Vf\)
to uniform accuracy \(\delta\) at cost
\[
        O\big(1+(LR^2/(N\delta^2))\log(2+M/R^2)\big).
\]
\end{lemma}
\begin{proof}
Take the positive and negative parts of both components as
masses on four labeled copies of the list, divided by \(2R\).
Distribute the unused mass uniformly. The Fourier sum is
\(2R/\sqrt N\) times the resulting mean of the labeled
character. For the law \(\mu\) just constructed, the entropy
relative to the uniform law is at most
\(\log(4M\sum\mu^2)\lesssim\log(2+M/R^2)\) by Jensen.
At each error use \eqref{tilt} with step \(c\delta\sqrt N/R\)
and specify the row and signed component. For \(\delta\ge
R/\sqrt N\) use zero.
\end{proof}

We explain one difficulty with a direct use of this lemma.
If we know the set where \(Vf\) is large, we can restrict
\(Vf\) to this set and take the inverse transform. The inner
product of the resulting vector with \(f\) can be large even
if most of it comes from very few points of \(X\). To prove
Proposition~\ref{normalized} we need a bound for the number
of points so obtained, since this is what determines how
many bits we can afford. For this reason we first pass to
a subset of \(X\) by the following maximization.
Let \(W_b(f,F,1)\ge e^{-Q}\) for some
\(|f|\le\1_X/\sqrt a\). For each nonempty \(Z\subseteq X\)
and \(|z|\le\1_Z/\sqrt{|Z|}\) write
\[
     n=|Z|,\quad \eta=n/a,\quad t=\tfrac12\eta^{-1/4},
     \qquad w=\sum_{\substack{\xi\in F\\
                 |\Real(Vz)_\xi|\ge t/\sqrt b}}|\Real(Vz)_\xi|^2.
\]
Maximize \(\sqrt\eta\,w\). A maximum exists by upper
semicontinuity. Taking \(Z=X\) and multiplying \(f\) or
\(\mathrm i f\) by \(\sqrt{a/|X|}\) gives
\[
 \sqrt\eta\,w\ge W_b(f,F,1)/4,\qquad
       w\ge e^{-2Q},\qquad \eta\ge e^{-4Q}.
\]
Recalling that \(D=ab/N\), we also have
\begin{equation}\label{eta}
        d=nb/N=\eta D\ge t^2,\qquad
        \eta\ge(4D)^{-2/3},
\end{equation}
by the trivial pointwise bound. For \(T\subseteq Z\) of
relative size \(\alpha=|T|/n\) and \(|v|\le\1_T/\sqrt n\),
apply maximality to \(v/\sqrt\alpha\) on \(T\) if nonempty.
The square sum of \(\Real(Vv)\) on \(F\) above
\(t\alpha^{1/4}/\sqrt b\) is at most \(\sqrt\alpha\,w\).
Applying this also to \(\mathrm i v\) and choosing phases
on \(T\) yields
\begin{equation}\label{spread}
 \frac1{\sqrt n}\sum_{x\in T}|(V^*g)_x|
 \le 2\alpha^{1/4}\left(\sqrt w\|g\|_2+
                                 \frac{t}{\sqrt b}\|g\|_1\right)
             \qquad(\supp g\subseteq F).
\end{equation}
In particular if \(\|g\|_2\lesssim\sqrt w\) and
\(\|g\|_1\lesssim w\sqrt b/t\), a set \(T\) contributing a
fixed positive multiple of \(w\) to \(\langle z,V^*g\rangle\)
must have size comparable to \(n\).

Suppose we are given a set of \(M\) indices containing the
support of a restriction \(g\) of \(\Real(Vz)\) to a subset
of \(\{\xi\in F:|\Real(Vz)_\xi|\ge T_0/\sqrt b\}\), where
\(T_0\ge t\) and \(\|g\|_2^2\ge w/4\). Then we can give a set of size \(O(n/w)\)
containing at least \(cn\) points of \(Z\) at cost
\begin{equation}\label{easy}
       O\left(L+\frac{dL}{T_0^2}
                        \log(2+M T_0^2/(bw^2))\right).
\end{equation}
Here \(T_0\) is given. Specify \(n\) and a dyadic
\(w'\in[w,2w)\). Since \(\|g\|_1\le w\sqrt b/T_0\), use
Lemma~\ref{predictlemma} to estimate \(V^*g\) uniformly
to \(w'/(100\sqrt n)\), using \(w'\) in the norm bound.
Take the set on which the estimate exceeds \(w'/(50\sqrt n)\)
in modulus. Its size follows by unitarity. In
\(\Real\langle z,V^*g\rangle=\|g\|_2^2\), the part off this
set is at most \(3w'/100\). Apply \eqref{spread} to its
intersection with \(Z\).

For \(j\ge2\) let \(E_j(X)\) count the solutions to
\[
          x_1+\cdots+x_j=x_{j+1}+\cdots+x_{2j},\qquad x_i\in X.
\]
We write \(E(X)=E_2(X)\). If the coefficients of \(f\) on \(X\)
are bounded by \(1/\sqrt a\), orthogonality gives
\begin{equation}\label{momenttail}
 \sum_{|(Vf)_\xi|\ge1/\sqrt b}|(Vf)_\xi|^2
     \le b^{j-1}\sum_\xi |(Vf)_\xi|^{2j}
     \le \left(\frac{ab}N\right)^{j-1}
                                    \frac{E_j(X)}{a^{2j-1}}.
\end{equation}
Here \(f\) vanishes off \(X\), and the normalization uses
the upper bound \(a\) for \(|X|\). In particular a lower
bound on the square sum on the left gives a lower bound on
\(E_j(X)\).

Write \(J_{a,h}(X)=E_h(X)/a^{2h-1}\). Notice that
\(E_2(X)=\calE(X)\).

\section{Two estimates for sets of small doubling}\label{relations}
We now prove the assertion in the introduction about sets
with small difference set. We will need two estimates.
In the first we minimize the number of choices needed to
specify a set containing part of \(A\). In the second we allow
more choices in order to obtain a larger part of \(A\).

We give the entropy argument behind both estimates, following
Raghavan \cite{rag}. Let \(n=|A|\ge1,\ |A-A|\le Kn,\ K\ge2\)
and put \(k=\log(3K)\). We may increase \(K\) to any fixed
absolute lower bound in the estimates below, since this changes
\(k\) by at most an absolute factor and only weakens the
conclusions.
With the notation of Section~\ref{appr}, put
\(d(X,Y)=H(X-Y)-(H(X)+H(Y))/2\) with independent copies
used on the right. Conditioning on \(X\) or on \(Y\)
gives \(H(X-Y)\ge\max(H(X),H(Y))\), so \(d(X,Y)\ge0\).
Here \(jX\) denotes a sum of \(j\) independent copies of \(X\).
Given \(0<\lambda\le 1/100\), minimize over laws supported on \(A\)
\[
 d(X,Y)+\lambda(2\log n-H(X)-H(Y)).
\]
A minimum exists by compactness, and comparison with the uniform
laws gives \(d(X,Y)\le\log K\) and
\(\log n-H(X),\log n-H(Y)\le(\log K)/\lambda\). Put \(d_j=d(jX,jY)\).
We need a bound on \(d_j\) in which the error involves only
the increase of the entropies of the two sums. To obtain it,
write \(jX=X_1+\cdots+X_j\) and \(jY=Y_1+\cdots+Y_j\),
all \(2j\) variables independent. For \(j\ge2\) the chain rule gives
\[
 d_j+\E_{s,t}d(X_1\mid jX=s,Y_1\mid jY=t)\le d_{j-1}+d_1,
\]
where \(s,t\) have the joint distribution of \(jX,jY\).
Indeed put \(D_1=X_1-Y_1\) and \(D_2=\sum_{i=2}^j(X_i-Y_i)\).
Independence and the chain rule give
\[
 H(D_1)+H(D_2)=H(D_1+D_2)+H(D_1\mid D_1+D_2)
       \ge H(D_1+D_2)+H(D_1\mid jX,jY).
\]
Given \(jX=s,jY=t\), the first summands remain independent
with the two indicated conditional distributions. Subtracting
the marginal entropy terms gives the asserted inequality since
\(H(jX)+H(X_1\mid jX)=H(X)+H((j-1)X)\), and likewise for \(Y\).
Put \(G_j=H(jX)+H(jY)-H(X)-H(Y)\).
The two conditional distributions are supported on \(A\), so
they are among the pairs over which we minimized. Comparing
with \(X,Y\), averaging in \(s,t\) and using the same chain
rule identity, we obtain
\[
 \E_{s,t}d(X_1\mid jX=s,Y_1\mid jY=t)
       \ge d_1-\lambda(G_j-G_{j-1}).
\]
It follows that \(d_j-d_{j-1}\le\lambda(G_j-G_{j-1})\),
and hence \(d_j\le d_1+\lambda G_j\).
For independent \(U,V,W\), adding \(W\) cannot increase the
information about \(V\) in \(U+V\), so
\[
 H(U+V+W)-H(U+W)\le H(U+V)-H(U).
\]
In particular, taking \(U=-Y\) and \(V,W\) independent copies
of \(X\) gives \(H(2X)\le H(2X-Y)\le 2H(X-Y)-H(Y)\).
Applying the same
estimate to the sums of \(j\) copies gives
\begin{equation}\label{entgrowth}
 G_{2j}\le G_j+4d_j\le (1+4\lambda)G_j+4\log K .
\end{equation}
For the first estimate we choose \(\lambda\) small enough
that the entropy grows slowly for many doublings. For the
second we take \(\lambda\) constant to keep \(H(X)\) closer
to \(\log n\).

\begin{lemma}\label{geometry}
Put \(P=k\log(2k)\). There is a list of size \(ne^{O(P)}\)
meeting \(A\) in at least \(ne^{-O(P)}\) points at cost
\(O(PL)\). Moreover, for some \(S_0\subseteq A\) of size
at least \(ne^{-O(P)}\), a list of size \(ne^{O(P)}\)
containing \(S_0-S_0\) costs \(O(PL)\) bits.
\end{lemma}
\begin{proof}
Increase \(K\) to a large absolute constant if necessary,
so that \(k\) is large.
Use \(\lambda=1/(100\log(2k))\). Iterating \eqref{entgrowth}
from \(G_1=0\) gives
\[
 \log n-H(X)\lesssim P,\qquad
 H(hX)-H(X)\lesssim P\quad(1\le h\le k^{10}),
\]
since \(O(\log k)\) factors \(1+4\lambda\) have bounded
product, and the entropy is nondecreasing in \(h\).

Put \(j=\lceil k^2\rceil\) and let \(Y'=jX\) be independent
of a further copy of \(X\). The successive entropy increments
are nonincreasing by the information inequality above. Thus
\[
 \E_{x\sim X}D\big(\mathcal L(Y'+x)\,\|\,\mathcal L(Y'+X)\big)
   =H(Y'+X)-H(Y')\lesssim P/j .
\]
Here \(\mathcal L\) denotes the law. By Pinsker's inequality
the set \(S_0\) of \(x\in A\) for which the two laws are within
\(1/4\) in total variation has \(X\)-probability at least \(1/2\).
Splitting the entropy of \(X\) according to membership gives
\(|S_0|\ge ne^{-O(P)}\).

The translates just found force the characters with large
mean to be nearly constant on \(S_0\).
Set \(\alpha=k^{-2}\), let \(\Sigma\) consist of the characters
\(\chi\) with \(|\E\chi(Y')|\ge1-\alpha^2\), and write
\(B(v)=\{x:|1-\chi(x)|\le v\ (\chi\in\Sigma)\}\).
For \(x,x'\in S_0\) the laws of \(Y'+x\) and \(Y'+x'\) have
a common submeasure of mass at least \(1/2\). For each
\(\chi\in\Sigma\), choose a unit complex number \(\omega\)
with \(\E|\chi(Y')-\omega|^2\le2\alpha^2\).
By the triangle inequality in \(L^2\) of the common
submeasure, \(|\omega\chi(x)-\omega\chi(x')|\le4\alpha\).
Thus \(S_0-S_0\subseteq B_0=B(\delta)\), with \(\delta=4\alpha\).

For the reverse size estimate let \(\mu\) be the law of
\(mY'-U_A\), with \(m=\lceil k^6\rceil\) and \(U_A\) uniform
on \(A\), independent of all copies. Adding the independent
\(-U_A\) only decreases the entropy gain from the last
\(mj-1\) summands, so
\[
 H(\mu)\le H(X-U_A)+H(mjX)-H(X)\le\log n+O(P).
\]
Consequently \(\sum_x\mu(x)^2\ge n^{-1}e^{-O(P)}\) by Jensen.
For \(\widehat\mu(\chi)=\sum_x\mu(x)\chi(x)\), Parseval
applied to \(U_A\) gives
\[
 N^{-1}\sum_{\chi\notin\Sigma}|\widehat\mu(\chi)|^2
            \le (1-\alpha^2)^{2m}/n\le e^{-2k^2}/n .
\]
Hence for \(x\in B(1/2)\),
\[
 \sum_y\mu(y)\mu(y+x)
 = N^{-1}\sum_\chi|\widehat\mu(\chi)|^2\Real\chi(x)
 \ge n^{-1}e^{-O(P)} .
\]
Summing in \(x\) gives \(|B(1/2)|\le ne^{O(P)}\).
Choose \(r=\lceil CP\rceil\) with \(C\) large. Since
\(P/k^2\) tends to zero we may assume \((3r+1)\delta<1/4\).
Thus \(|B((3r+1)\delta)|<2^r|B_0|\) by the lower bound on
\(|S_0|\).

We still have to count the number of possible sets. Specifying
all the characters in \(\Sigma\) could be far too expensive.
Instead we describe a set containing \(B_0\) by giving a lattice
of small rank and a homomorphism from this lattice into a
quotient of \(G\).

Map the group into \((\R/\Z)^\Sigma\) by the character arguments,
with kernel \(H_0\), and take the inverse image of this finite
image in \(\R^\Sigma\), a lattice. For \(B_0\) use the unique
lifts in the cube of radius
\(u=\pi^{-1}\arcsin(\delta/2)\), in the maximum norm.
The lattice points of the cube of radius \((3r+1)u\)
map injectively modulo \(\Z^\Sigma\) and lie over the enlarged
set, by the triangle inequality for the chordal distance.
Thus their number is strictly less than \(2^r\) times that
for the first cube, dividing both set sizes by \(|H_0|\).

The lifts of \(B_0\) span a space of dimension \(l<r\).
Indeed, if there were \(r\) independent vectors, project
onto \(r\) coordinates retaining rank \(r\), and choose
\(r\) vectors of largest absolute projected determinant.
Every lift in the first cube has projected coordinates of
modulus at most one in this basis, by Cramer's rule.
Translating the first set of lattice points by the sums of
any subset of three times these vectors gives \(2^r\)
disjoint sets in the enlarged cube, a contradiction.

Now choose \(l\) independent lifts of maximal volume in
their span. In this basis the first set lies in \([-1,1]^l\).
Conversely that box lies in the enlarged cube in the original
coordinates. The points of the lattice which lie in this span
form, in these coordinates, a lattice containing
\(\Z^l\). Its index is at most \(N\), since representatives in
\([0,1)^l\) project injectively. Specify the Hermite normal
form of its dual sublattice of \(\Z^l\). The diagonal entries
multiply to the index, and each off-diagonal entry has a
range bounded by its corresponding diagonal entry, so this
costs \(O((1+l)L)\) bits. Indeed the diagonal requires at
most \(l\) integers bounded by \(N\), and the product of the
numbers of choices for the other entries is at most \(N^l\).

It remains to give the map into the original group. Here
we use the fact that \(G\) is cyclic. We need only give
\(|H_0|\) to specify \(H_0\), since
\(H_0=(N/|H_0|)\Z/N\Z\). The lattice in our new coordinates
is now known, so fix a basis for it depending only on this
lattice. Its map to \(G/H_0\) is determined by the images
of the \(l\) basis vectors, with at most \(N\) choices for
each. For each lattice point in the box take the corresponding
coset of \(H_0\). Their union contains \(S_0-S_0\) and
lies in \(B((3r+1)\delta)\). To obtain a set containing \(S_0\) we
need only translate by one element of \(S_0\). The number of
bits used in this last step, including the subgroup and
the map, is \(O((1+l)L)=O(PL)\). If \(l=0\) we use \(H_0\)
and its translate.
\end{proof}

\begin{lemma}\label{finitegrowth}
Let \(|A|=n,\ |A-A|\le Kn,\ K\ge2\), and let \(U\ge 2\) be
given. Put \(k=\log(3K)\) and \(R=k+k^2/\log U\).
There is a list of size \(ne^{O(R)}\) meeting \(A\) in at
least \(ne^{-O(R)}\) points at cost \(O(U^2 k^2 L)\).
\end{lemma}
\begin{proof}
Take \(\lambda=1/100\) in \eqref{entgrowth}. Iterating at
powers of two gives \(G_{2h}\le C\sqrt h\log K\) for dyadic
\(h\), since \(1+4\lambda<\sqrt2\). Thus
\(H(2hX)\le\log n+C\sqrt h\log K\).

We next arrange an upper bound for the probability of any
one point without losing the estimate for the entropy of the
sum. Put
\[
       A'=\{x\in A:\Prob(X=x)\le K^{C_0}/n\}
\]
with \(C_0\) a sufficiently large absolute constant. Then
\(\Prob(X\in A')\ge3/4\). Indeed the relative entropy of
\(X\) with respect to the uniform law on \(A\) is at most
\(100\log K\), and the negative part contributes at most
\(1/e\) in absolute value.

Let \(Z\) have the law of \(X\) conditioned on \(X\in A'\).
For \(2h\) independent copies of \(X\), condition on the set
of indices for which the corresponding point lies in \(A'\).
Given the indices, the summands remain independent. If at
least \(h\) of them lie in \(A'\), the conditional entropy
of the sum is at least \(H(hZ)\). This event has probability
\(\theta\ge1/2\), by Markov's inequality applied to the
number outside \(A'\).

In the other cases we can still use the conditional entropy
of the first summand as a lower bound. Its deficiency from
\(\log n\) is nonnegative and, averaged over all choices of
the indices, at most \(100\log K+\log 2\), since for the first
summand the only information given is membership in \(A'\). Thus
\[
 H(2hX)\ge\theta H(hZ)+(1-\theta)\log n-100\log K-\log 2,
 \qquad H(hZ)\le\log n+C_1\sqrt h\log K .
\]
Put \(p_\xi=\E e(-Z\xi/N)\). Parseval and Jensen give
\[
 \sum |p_\xi|^2\le 2NK^{C_0}/n,\qquad
 \sum |p_\xi|^{2h}\ge N\exp(-H(hZ))
                              \ge N K^{-C_1\sqrt h}/n .
\]
Take \(u=1/\min(U,3K)\) and \(h\) a power of two comparable
to \(C(1+k/\log(1/u))^2\). With \(C\) sufficiently large, terms
with \(|p_\xi|<u\) contribute less than half the last lower
bound. Thus
\[
 \Gamma=\{\xi: |p_\xi|\ge u\},\qquad
 |\Gamma|\ge (N/n)e^{-O(R)}.
\]

If we knew \(\Gamma\), we could average the corresponding
characters with suitable phases and recover a large part of
\(A\). Specifying an approximation to this average directly
from the whole group would cost \(O(u^{-2}L^2)\) bits. The
point is that a small part of
\(A\) suffices to find many elements of \(\Gamma\), and these
in turn give a much larger part of \(A\).
Partition \(A\) into \(\exp(O(k^2))\) pieces, each on a list
of size \(n\exp(O(k^2))\) costing \(O(k^2 L)\).
Indeed take \(S_0\) from Lemma~\ref{geometry}. A maximal
disjoint family of sets \(x-S_0\), \(x\in A\), has size
at most \(|A-A|/|S_0|\). The corresponding sets \(x+S_0-S_0\)
cover \(A\), and the lemma gives a list for each.

Choose phases \(\omega_\xi\) with \(\omega_\xi p_\xi\ge0\).
The average over the pieces, weighted by their probabilities
under \(Z\), of
\[
       |\Gamma|^{-1}\sum_{\xi\in\Gamma}
          \Real(\omega_\xi \E[\chi_Z(\xi)\mid\text{piece}])
\]
is at least \(u\). Thus some piece of probability at least
\(\exp(-O(k^2))\) has average at least \(u/2\).
Its conditional law has largest atom at most \(\exp(O(k^2))/n\).
Give the enclosing list of this piece and estimate its conditional
character mean uniformly to \(u/16\). This costs \(O(u^{-2} k^2 L)\)
by \eqref{tilt}, since the relative entropy from the uniform law
on the list is \(O(k^2)\). Threshold at \(u/8\) in modulus.
The resulting set \(F\) contains at least \(u|\Gamma|/4\)
points of \(\Gamma\) and has size at most \((N/n)\exp(O(k^2))\),
by Parseval at threshold \(u/16\) for the true conditional mean.

Now estimate the mean of \(\omega_\xi\chi_x(\xi)\) over
\(\Gamma\cap F\) uniformly in \(x\) to \(u/8\). Use four
labels of conditional mean \(\omega_\xi/2\). Since
\(R=O(k^2)\), the relative entropy from uniform on the four
copies of \(F\) is \(O(k^2)\), so the cost is again
\(O(u^{-2}k^2L)\). The true mean has real part at least \(u\)
on average under \(Z\), absolute value at most one, and squared
norm \(N/|\Gamma\cap F|\). Taking the estimated real part
above \(3u/8\), the bound on the largest atom of \(Z\) and
the squared norm give the asserted lower bound for the
intersection with \(A\) and upper bound for the size of the list.
\end{proof}

\section{Locating the frequencies by additive relations}\label{firstsection}
Our first objective is to put enough of \(X\) on a list
that the remaining points contribute very little above the
given height. When \(\log D\le\sqrt Q\) the same argument
will also give the desired bound for the size of the list.
We start with this case. The fourth moment alone may be too
small to give a useful estimate for the doubling constant.
We take higher moments and compare successive convolution
powers of the normalized indicator of the set. For some
power \(\nu\) the decrease in the \(\ell^2\) norm in passing
from \(\nu\) to \(\nu*\nu\) is small enough for us to use
Lemma~\ref{geometry} on a level set of \(\nu\).

\begin{lemma}\label{flatten}
Suppose \(Q_*\le Q\le C L\), \(1\le n\le N\),
\(Z\subseteq G\), \(|Z|\le n\), and \(d=nb/N\) satisfies
\(1/4\le d\le \exp(\sqrt Q)\). There is a disjoint decomposition
\(Z=Z_0\cup Z_1\cup\cdots\cup Z_M\) such that
\begin{equation}\label{rem}
 W_b(f,1/4)\le e^{-10Q}
              \quad (|f|\le\1_{Z_0}/\sqrt n).
\end{equation}
We have \(M\le e^{C' Q}\). Each \(Z_i\), \(i>0\), is contained in
a set of size at most \(n e^{C' Q}\) which can be given for
\(O(QL)\) bits.
\end{lemma}
\begin{proof}
Let \(A\) be the remaining set, initially \(Z\). Suppose
\eqref{rem} fails there. We will find one enclosing set containing
at least \(n e^{-C' Q}\) points of \(A\). In this proof
convolutions and norms on the frequency group use counting measure.
Put \(m_1=|A|\), \(\mu=\1_A/m_1\), and let \(h\) be the largest
power of two at most \(\sqrt Q\). Since \eqref{rem} fails,
use \eqref{momenttail} with \(a=n,\ b\) replaced by \(16b\)
and \(j=h\). As \(m_1\le n\) this gives
\[
   \|\mu^{*h}\|_2^2=\frac{E_h(A)}{m_1^{2h}}
       \ge \frac{e^{-10Q}}{n(16d)^{h-1}}
       \ge \frac{e^{-C_4 Q}}{n}.
\]
Here \(h\log(16d)=O(Q)\).
We also have \(m_1\ge ne^{-10Q}\) by unitarity. The squared
norms decrease with convolution. Comparing them at
\(1,2,4,\ldots,h\), we find a \(j<h\) in this sequence for which
\[
 \nu=\mu^{*j},\qquad
 \|\nu*\nu\|_2^2\ge K^{-1}\|\nu\|_2^2,\qquad
 K=\exp(C_5 Q/\log(2Q)).
\]
Indeed the product of the successive ratios is at least
\(e^{-(C_4+10)Q}\) and there are \(\gtrsim\log(2Q)\) ratios.

Write \(M_2=\|\nu\|_2^2\). Discard values below \(M_2/(100K)\).
Their squared norm is at most \(M_2/(100K)\) since
\(\|\nu\|_1=1\). For a function \(u\) the quantity
\(\|u*u\|_2^{1/2}\) is the fourth norm of its unnormalized
Fourier transform with probability measure. The discarded
function has this norm at most \((M_2/(100K))^{1/4}\), by
Young's inequality. Starting the dyadic intervals at the discard threshold leaves
\(O(Q)\) intervals,
since \(\|\nu\|_\infty\le1/m_1\) and \(M_2\ge e^{-C_4Q}/n\).
By the triangle inequality some interval \([\lambda,2\lambda)\)
with set of positions \(S\) satisfies
\[
              \lambda^4 E(S)\gtrsim M_2/(K Q^4).
\]
Indeed the fourth power for \(\nu\1_S\) is at most
\(16\lambda^4E(S)\). Since \(\lambda^2|S|\le M_2\),
\(\lambda|S|\le1\) and \(E(S)\le |S|^3\), this gives
\[
          E(S)\ge K^{-C_6}|S|^3,\qquad
          \lambda|S|\ge K^{-C_6},\qquad
          |S|\le 100K/M_2\le n e^{O(Q)} .
\]
Apply Balog--Szemer\'edi--Gowers \cite{rs} to \(S\), followed
by Lemma~\ref{geometry} on the resulting subset. This gives
an enclosing set \(P\) of size at most \(n e^{O(Q)}\) containing
at least \(e^{-O(Q)}|S|\) points of \(S\). In fact
\(\log(3K)\log\log(3K)=O(Q)\), so the cost is
\(O(QL)\). Thus \(\nu(P)\ge e^{-O(Q)}\).
Fixing the last \(j-1\) summands by averaging gives a translate
of \(P\) containing at least \(e^{-O(Q)}m_1\) points of \(A\).
Giving this translation takes \(O(L)\) bits. Remove the points
obtained and repeat. This proves the lemma.
\end{proof}

When \(\log D\le\sqrt Q\), all the small doubling pieces needed
to describe a large Fourier coefficient have enclosing sets
of modest size. Giving all of them could still be too expensive.
We therefore choose one piece at a time. We will show that the
number of bits needed to specify the large coefficients found
using this piece is proportional to the part of the square
integral accounted for by those coefficients.

\begin{lemma}\label{small}
In this lemma allow \(Q_*\le Q\le C L\).
Suppose \(1\le D=ab/N\le\exp(\sqrt Q)\), \(|X|\le a\),
\(|f|\le\1_X/\sqrt a\) and \(W_b(f,1)\ge e^{-Q}\).
We can give a set \(E\) with
\[
   |E|\le a e^{C Q},\qquad v=|X\cap E|/a\ge e^{-100Q},
               \qquad \text{cost}\lesssim v D L Q .
\]
\end{lemma}
\begin{proof}
If \(b>N\) specify \(X\), since \(|X|/a\ge e^{-Q}\) and \(D>a\).
Otherwise use the maximizing choice above with \(F=G\).
We have \(w\ge e^{-2Q}\), \(\eta\ge e^{-4Q}\) and
\(d=\eta D\ge t^2\ge1/4\). Write \(a_\xi=\sqrt b\,\Real(Vz)_\xi\),
\(Y=\{\xi:|a_\xi|\ge t\}\), and assign mass \(a_\xi^2/b\)
to each \(\xi\in Y\). Its total mass is \(w\).

Apply Lemma~\ref{flatten} to \(Z\) with parameters \(n,b,Q\).
Write \(Z_i\), \(1\le i\le m_1\), for its pieces,
\(n_i=|Z_i|\), and \(z_0\) for the restriction to the remainder.
Here \(m_1\le e^P\), \(P=CQ\), and each enclosing set can be
given at cost \(O(PL)\). Since \(t\ge1/2\), the mass of
\(|Vz_0|^2\) above \(t/(2\sqrt b)\) is at most \(e^{-10Q}\).
Discard from \(Y\) the points where
\(\sqrt b |(Vz_0)_\xi| > |a_\xi|/2\).
The mass discarded is at most four times this last bound,
hence less than \(w/100\).

For a nonempty piece put
\[
    p_i(\xi)=\frac1{n_i}\sum_{x\in Z_i}\sqrt n\,z_x e(\pm x\xi/N).
\]
On the points retained,
\[
       \sum_i (n_i/n)|p_i(\xi)|\ge \frac{t}{2\sqrt d}
                                             \ge\frac1{4\sqrt d}.
\]
As \(|p_i|\le1\), omitting pieces with
\(n_i<n e^{-P}/(16\sqrt d)\) costs at most \(1/(16\sqrt d)\).

As long as the uncovered retained points have mass at least
\(w/4\), normalize their mass to a probability \(\mu\).
Some remaining piece has \(\E_\mu |p_i|\ge c/\sqrt d\).
Thus for a dyadic \(\lambda\in[c'/\sqrt d,1]\),
\begin{equation}\label{selection}
        \beta=\mu\{|p_i|\ge\lambda\}\gtrsim1/(d\lambda^2).
\end{equation}
Indeed, if this failed, integration of the distribution function
would bound the expectation by \(2c'/\sqrt d\) plus the integral
on \((0,\infty)\) of \(\min(1,4c''/(d u^2))\). This is a
contradiction for small enough \(c',c''>0\).

Give the enclosing set, \(n_i\) and \(\lambda\). By
Lemma~\ref{predictlemma} we can specify an estimate for \(p_i\)
uniformly within \(\lambda/4\) at cost
\[
       O\left(\frac{L}{\lambda^2}\log(2+ne^P/n_i)\right)
                     \lesssim \beta d L P .
\]
Indeed apply the lemma to \(\sqrt{n/n_i}\,z\1_{Z_i}\) with
\(R=\sqrt{n_i}\) and accuracy \((\lambda/4)\sqrt{n_i/N}\).
By \eqref{selection}, \(\beta d\gtrsim\lambda^{-2}\ge1\),
so this also pays for the enclosing set and its parameters.
Where the estimate has modulus at least \(\lambda/2\) we have
\(|p_i|\ge\lambda/4\). This gives a set of size at most
\(16N/(n_i\lambda^2)\le b e^{C P}\) by Parseval and it covers
at least \(\beta w/4\) new mass.

The successive values of \(\beta\) sum to at most four,
and there are \(O(d)\) steps by \eqref{selection}. The union
has size at most \(b e^{C P}\) and covers mass at least \(w/2\).
Apply \eqref{easy} with \(T_0=t\) to the restriction to the
covered part of \(Y\), giving \(n\) to specify \(t\).
As \(\log(1/w)+\log(2t)\lesssim Q\), the total cost including
this last operation is \(O(d L P)\). The resulting set has
size \(O(n/w)\) and contains at least \(cn\) points of \(Z\).
Since \(v\ge c\eta\), this proves the lemma.
\end{proof}

In particular \(v\gtrsim 1/D\) in the last lemma, by \eqref{eta}.

We can now treat all products at the cost of allowing more
points in our list.
We shall use the assertion also for the inverse transform.
\begin{lemma}\label{first}
Suppose \(X\subseteq G\), \(|X|\le a\le N\),
\(Q_*\le Q\le C L\) and \(D=ab/N\ge 1\). There is a set
\(M_*\) of size at most \(a(2D)^{C_1Q}\) which can be specified
with \(O(DLQ)\) bits and for which
\[
           W_b(f)\le e^{-Q}\qquad
           \text{whenever } |f|\le\1_{X\setminus M_*}/\sqrt a.
\]
\end{lemma}
\begin{proof}
If \(\log D\le\sqrt Q\), apply Lemma~\ref{small} to the
remaining set as long as the conclusion fails. Each application
removes at least \(ca/D\) points and the proportions removed
sum to at most one. Taking the union of the resulting sets
gives the assertion. For \(b>N\) give \(X\) itself. Otherwise write
\(R=D\), so \(\log R>\sqrt Q\). Start with \(F=X\). Whenever
the required bound on \(W_b\) fails on \(F\), we will partition
most of \(F\) into parts \(F_i\), use some of their enclosing
lists to cover a subset of \(F\), and repeat on the uncovered
points. The partition itself need not be specified.

For one such step remove disjoint parts \(F_i\) from \(F\)
until the remainder has energy
at most \(a^3/(256 R e^Q)\). At each step
Balog--Szemer\'edi--Gowers gives \(A'\) with
\[
 |A'|\ge a e^{-O(Q+\log R)},\qquad |A'-A'|\le e^{O(Q+\log R)}|A'|.
\]
Apply Lemma~\ref{finitegrowth} to \(A'\) with \(U=R^{1/1000}\).
Take \(F_i\) to be the part of \(A'\) on the resulting list
and remove it. Each \(F_i\) lies on a list of size at most
\(ae^P\) and cost
at most \(R^{1/250} L\), and the number \(M\) of parts is
at most \(e^P\), with \(P=C_2 Q\log R\). Indeed
\[
 (Q+\log R)+(Q+\log R)^2/\log R\lesssim Q\log R,
 \qquad U^2(Q+\log R)^2=o(R^{1/250}).
\]
This is the reason for allowing a variable \(U\) in the
preceding argument.

Let \(F_0\) denote the union of these parts. If there is an
\(f\) with \(|f|\le\1_F/\sqrt a\) and \(W_b(f)>e^{-Q}\),
the transform of its restriction to \(F_0\) has squared mass at least
\(e^{-Q}/8\) above \(1/(2\sqrt b)\). Indeed the other part
has mass at most \(e^{-Q}/64\) there by \eqref{momenttail},
and at least one of the two transforms has modulus at least
half the original modulus at each point. Hence for
\(h=\lceil C_3Q\rceil\), with \(C_3\) sufficiently large,
\[
          E_h(F_0)\ge a^{2h-1}e^{-Q}/(8(4R)^{h-1}).
\]
For a nonempty set \(A\) define \(I_h(A)\) by
\[
                      E_h(A)=|A|^h I_h(A)^{h-1}.
\]
The quantity \(I_h(A)\) is nondecreasing in \(h\).
Indeed \(E_i(A)\) is the normalized \(2i\)-th moment of
\(\sum_{x\in A}\chi(x)\) on the dual group. Interpolating between the second and
the \(2h\)-th moments for \(2\le i\le h\) gives
\(E_i(A)\le |A|^i I_h(A)^{i-1}\). Also \(I_h(A)\le |A|\) by counting all but one entry.

The lower bound on \(E_h(F_0)\) implies
\begin{equation}\label{IH}
 I_h(F_0)(|F_0|/a)^{1/4}\ge a/(C_0 R),\qquad
 P\le h\log R/100 .
\end{equation}
Here \(C_0\) is absolute. Choose a nonempty
\(A\subseteq F_0\) maximizing \(I_h(A)|A|^{1/4}\), and put
\[
 n=|A|,\qquad J=I_h(A),\qquad d=n/J,\qquad
 u=C_1 R n/a .
\]
Taking \(C_1\) large in terms of \(C_0\) gives
\begin{equation}\label{u}
  1\le d\le C_0 R(n/a)^{5/4}\le u,\qquad
              u\ge (2R)^{1/5}.
\end{equation}
In particular \(u\ge(2h)^{100}\) since \(\log R>\sqrt Q\).
We cover half of \(A\) at cost \(O(hu L)\) by the following
sampling argument. We use the many representations of an element \(x\in A\)
as a signed sum of \(2h-1\) elements of \(A\). In each of
the first \(2h-2\) positions we will choose a small subset
of \(A\). In the last position we choose some of the sets
\(F_i\) and specify their enclosing lists. We need fewer
choices in this last position since a single list can contain
many of the possible last summands. This compensates for
the larger number of bits needed to specify such a list.
If \(n<h\) give \(A\) directly, at cost \(O(hL)\).

Suppose \(n\ge h\), \(k=2h-1\). Fix \(x\in A\). Choose one
of the representations
\[
           x=y_1+\cdots+y_h-y_{h+1}-\cdots-y_k,\qquad y_i\in A,
\]
with all \(W_x\) such ordered representations equally likely. Each
solution counted by \(E_h(A)\) which uses \(x\) in a specified
position gives one such representation, interchanging the
two sides if necessary. Since there are \(2h\) positions,
\[
 W_x\ge\frac{E_h(A)-E_h(A\setminus\{x\})}{2h}
                      \ge\frac{E_h(A)}{8n}.
\]
Indeed the ratio of the second energy to the first is at most
\((1-1/n)^{h-(h-1)/4}\) by maximality. For \(1\le l\le k-2\),
the number of completions at \(l\) fixed positions is at most
\(n^{(k-l)/2}J^{(k-l-2)/2}\), by Fourier inversion and
interpolation between moments two and \(2h\). After division
by \(W_x\), the probability of prescribed entries is at most
\(8d^{(l+1)/2}n^{-l}\). For \(l=k-1\) it is at most
\(8d^{h-1}n^{-l}\) since the last point is determined.
The last position needs a better estimate than the one just
obtained with \(l=1\). We can arrange this by excluding
some possible last entries. The one-position distributions
agree within each sign. Let \(S\)
be the union over the two signs of the values having probability
more than \(C_2 u^{9/10}/n\). Thus \(\gamma=|S|/n\le 2/(C_2u^{9/10})\).
By the completion bound at two positions, the probability
that they both belong to \(S\) is at most
\(8d^{3/2}\gamma^2\lesssim u^{-3/10}\). If \(J'\) is the
number of entries in \(S\), then
\[
        \E J'\le 1+\E\binom{J'}2
                    \le 1+C k^2 u^{-3/10}\le2 .
\]
The uniform law on the ordered representations is invariant
under permutations of the positions having the same sign.
There are at least \(h-1\) such positions for either sign.
Thus \(\Prob(y_k\in S)\le \E J'/(h-1)\le1/2\).
Condition on \(y_k\notin S\). For the conditional probabilities
\(p_j(y)\) that \(y_j=y\) given \(y_k\notin S\), \(j<k\), we have
\begin{equation}\label{single}
 \sum_{j<k}\sum_{y\in A}p_j(y)^2
        \lesssim k u^{9/10}/n+(u/n)\E J'\lesssim u/n .
\end{equation}
Indeed we use the small pointwise bound off \(S\) and
\(O(d/n)\) on \(S\), allowing a factor two for conditioning.

Replace the last entry of the tuple by the index \(i\) of the
part \(F_i\) containing it. To select the possible values of
the entries we use the reference probabilities
\(\mu_i=(|A\cap F_i|/n+1/M)/2\) there and \(1/n\)
elsewhere. The last marginal on parts is bounded by
\(C u^{9/10}\mu_i\). For any \(2\le l<k\) positions the joint
probabilities are at most \(C d^{(l+1)/2}\) times the product
of the reference probabilities. This follows from the completion
bounds, summing over the points in a part when necessary.
For all \(k\) positions the factor is at most \(C M d^{h-1}\)
since the other entries determine the last.

We now make a second random choice. For \(j<k\) include each
\(y\in A\) in a set \(B_j\) with probability \(\min(1,C_3u/n)\).
Include each index \(i\) in \(B_k\) with probability
\(\min(1,C_3u^{19/20}\mu_i)\). All these decisions are
independent. The sets \(B_1,\ldots,B_k\) are the same for
every \(x\), although the conditional distribution of a
representation depends on \(x\). A tuple is retained when
its \(j\)th entry lies in \(B_j\) for all \(j\).

For fixed \(x\) let \(\rho_x(\mathbf y)\) be the probability
of the tuple \(\mathbf y\) under the conditional distribution
just constructed, with the last entry now a part index. Write
\(q_j(z)=\Prob(z\in B_j)\). Consider the random variable
\[
     Z'=\sum_{\mathbf y}\rho_x(\mathbf y)
            \prod_{j=1}^k\frac{\1_{B_j}(y_j)}{q_j(y_j)}.
\]
Its expectation over the sets \(B_j\) is one. If \(Z'>0\),
at least one representation of \(x\) has been retained.
To estimate its second moment, fix two tuples \(\mathbf y\)
and \(\mathbf y'\). A position in which the entries differ
contributes one to the expectation of the product. A position
where they agree contributes \(1/q_j(y_j)\), since the same
choice is used twice. Expanding each such factor as
\(1+(1/q_j(y_j)-1)\) gives
\[
 \operatorname{Var}(Z')=
 \sum_{\varnothing\ne I\subseteq\{1,\ldots,k\}}
 \sum_{\substack{\mathbf y,\mathbf y'\\y_j=y'_j\ (j\in I)}}
  \rho_x(\mathbf y)\rho_x(\mathbf y')
       \prod_{j\in I}(1/q_j(y_j)-1).
\]
The advantage of this expansion is that the term for \(I\)
involves only the probabilities at the positions in \(I\).

For singleton subsets the total is \(O(1/C_3)\) by
\eqref{single} and the last marginal bound. For \(2\le l<k\)
it is at most
\[
      C\binom{k}{l} C_3^{-l}d^{(l+1)/2} u^{-l+1/20},
\]
by fixing one tuple and using the joint bound for the other.
These sum to \(O(C_3^{-2})\) by \(u\ge k^{100}\).
For all positions the bound is
\(C C_3^{-k}M d^{h-1}u^{-k+1/20}\), which is smaller still
by \eqref{u} and \eqref{IH}. Thus \(\Prob(Z'=0)\le1/8\)
for \(C_3\) large. The expected number missed is at most
\(n/8\), and the expected sample sizes are \(O(hu)\) in the
first \(k-1\) positions together and \(O(u^{19/20})\) in the last.
Markov's inequality gives these size bounds with larger constants
and at most \(n/2\) missed points. Give the sampled points and
the enclosing lists for the sampled parts in the last position.
The cost is at most
\[
     C L(hu+R^{1/250}u^{19/20})\lesssim (n/a)R QL
\]
by \eqref{u}. Taking the indicated signed sums gives a set
of size at most \(a\exp(P+O(h\log R))\), by the arithmetic
and geometric mean inequality on the sample sizes.
Remove from \(F\) all its elements in this set of signed sums
and repeat on the remainder. By \eqref{u},
\(1\le C_0R(n/a)^{5/4}\), so each step removes at least
\(n/2\gtrsim a R^{-4/5}\) points. There are \(O(R^{4/5})\)
steps, and \(\sum n\le2a\) gives total cost \(O(RQL)\).
\end{proof}

\section{Inverting an approximation on prescribed rows}\label{moments}
Lemma~\ref{first} gives the required bound for the number of
bits but the set it produces can be much too large. We now
suppose that a set of rows on which the transform is large
has been specified. We will approximate the transform there
and apply \(V^*\) to the approximation. An estimate for the
error in \(\ell^2\) alone would allow too many large values on
returning to the original group. Instead we arrange that the
error contains products of independent random variables, and
use the additive relations in the original set to bound high
moments of these products after inversion.

Suppose \(Z\subseteq G\), \(|Z|\le n\), \(|z|\le\1_Z/\sqrt n\)
and put
\[
     d=nb/N,\qquad a_\xi=\sqrt b\,\Real(Vz)_\xi.
\]
We describe one random vector \(B=(B_\xi)_{\xi\in G}\). Choose
each \(x\in Z\) with probability \(1/n\). With the remaining
probability \(1-|Z|/n\) take \(B=0\). When \(x\) is chosen,
choose \(\omega\in\mathcal U\) with conditional mean
\(\sqrt n z_x/2\), as in Section~\ref{appr}, and put
\[
        B_\xi=2\sqrt d\,\Real(\omega e(\pm x\xi/N)),
\]
with the sign in \(V\). Then \(\E B_\xi=a_\xi\) and \(B\)
can be specified with \(O(L)\) bits. For independent copies
\(B_{i,j}\) of this vector let
\[
            X_i(\xi)=\frac1{m'}\sum_{j=1}^{m'}B_{i,j}(\xi)-a_\xi .
\]
The vectors \(X_i\) are independent for different \(i\). The
coordinates of a single vector are generally dependent.

\begin{lemma}\label{chaos}
Let \(H\ge2\), \(J_{n,H}(Z)\le1/r\), \(r\ge1\),
\(d\ge1\), \(m'\ge d/K\), \(K\ge1\).
Fix \(F'\subseteq G\) of size at most \(M_0\le br\) before
choosing the vectors \(B_{i,j}\). Put
\[
   T=b^{-1/2}V^*(\1_{F'}c\prod_{i=1}^k X_i),\qquad
   |c_\xi|\le A.
\]
For \(k\ge 2H\), \(d^{2H-1}\ge r^2\), and integers \(q\ge1\),
\begin{equation}\label{simplemoment}
 \sup_x\|T_x\|_{2q}\le \frac A{\sqrt n}
                  (C K q)^k (M_0/(br))^{1/2}.
\end{equation}
Here \(\|T_x\|_{2q}=(\E|T_x|^{2q})^{1/(2q)}\). We can also
use random coefficients, independent of the \(B_{i,j}\), with \(\|c_\xi\|_{2q}\le A\) at
each index. If \(k\ge4H,\ M_0\ge b\sqrt r\) and
\begin{equation}\label{room}
 d\ge (2q)^{1000},\qquad
 d^{2H-1}/r^2\ge(2q)^{1000 k},\qquad
 d\sqrt r\ge (2q)^{1000 k},
\end{equation}
then we have the stronger estimate
\begin{equation}\label{high}
       \sup_x\|T_x\|_{2q}\le \frac A{\sqrt n}
                         (C K)^k q (M_0/(br))^{1/2}.
\end{equation}
\end{lemma}
\begin{proof}

For a single draw write \(C_\xi=(B_\xi-a_\xi)/(C_0\sqrt d)\),
where \(C_0\) is a sufficiently large absolute constant.
For a block \(I\) of \(l\ge2\) indices let
\(K_I=|\E\prod_{j\in I}C_{\xi_j}|\le1\).
With all but one frequency in the block fixed,
\begin{equation}\label{block}
       \sum_{\xi_{j_0}}K_I^{2H}\le R:=N/(nr),\qquad
       \sum_{\xi_{j_0}}K_I^2\le N/n,\qquad j_0\in I.
\end{equation}
Indeed, before taking absolute values this is a sum of
character sums on \(Z\) and \(-Z\), with coefficients bounded
by \((C_1/C_0)^l/n\), by expanding the centered factors and
averaging the label. For a centered term independent of the
draw use the expansion of \(a_{\xi_{j_0}}/\sqrt d\).
Orthogonality gives the first estimate by \(E_H(Z)\)
and the second by Parseval, absorbing constants into \(C_0\).
The expectation includes the possibility \(B=0\).

For every partition \(\pi\) of \(2q\) indices into \(v\)
blocks of size at least two put
\[
      l_\pi=q-v,\quad w_\pi=d^{-l_\pi}\prod_{I\in\pi}K_I.
\]
Grouping by repeated draws and omitting singleton blocks
whose expectation vanishes gives
\[
 \left|\E\prod_{j=1}^{2q}X_1(\xi_j)\right|
 \le(C_0 K)^{2q}\sum_\pi w_\pi ,
\]
since \(d^q(m')^{v-2q}\le K^{2q}d^{v-q}\).
Expanding the \(2q\)-th moment of \(T_x\) gives a factor
\(A^{2q}(Nb)^{-q}\) by H\"older and the \(k\)-th power of
this joint moment, summed over the frequencies in \(F'\).
For any one partition, summing one index per block by
\eqref{block}, we have
\begin{equation}\label{oneblock}
 \sum w_\pi^{2H}\le d^{-2H l_\pi}M_0^{2q-v}R^v
         =(M_0R)^q(d^{-2H}M_0/R)^{l_\pi}\le(M_0R)^q .
\end{equation}
Here \(d^{-2H}M_0/R\le d^{1-2H}r^2\).
To prove \eqref{simplemoment} just use the triangle
inequality in the counting \(\ell^k\) norm, \(w_\pi\le1\)
and the bound \((2q)^{2q}\) for the number of partitions.

This argument counts the partitions separately in each of
the \(k\) copies of the moment and gives \(q^k\) where we
need \(q\). We explain why, under \eqref{room}, it suffices to
count them once. The main contribution comes from pairings
in which each index has just one possible partner with large
covariance. We count the exceptions using the second estimate
of \eqref{block}.
Fix a tuple of frequencies in \(F'\). For a partition \(\pi\),
mark all indices in blocks of size at least three. In a pair,
mark an index if its covariance \(K_{\{i,j\}}\) with some
index outside that pair exceeds \((2q)^{-20}\). Denote the
number of marks by \(z_\pi\). We claim
\begin{equation}\label{paircount}
       \sum_\tau \sqrt{w_\tau}\le C^{2q}(2q)^{2z_\pi}.
\end{equation}
To see this, let \(u\) be the number of indices in larger
blocks of \(\tau\) and \(v'\) the number of its pairs with
covariance at most \((2q)^{-20}\). Then \(l_\tau\ge u/6\).
The larger blocks can be specified in at most
\(2^{2q}(2q)^u\) ways by giving their indices and a partition.
The small covariance pairs cost at most \((2q)^{2v'}\) choices.
For the remaining pairs give the partners of all remaining
marked indices in at most \((2q)^{z_\pi}\) ways. Any two
unmarked indices left to be paired must be original partners.
The factor \(d^{-u/12}(2q)^{-10v'}\) in \(\sqrt{w_\tau}\)
pays for the first two powers of \(2q\). This gives
\eqref{paircount} after summing over \(u,v'\).

Since \(w_\pi\le1\) and \(k\ge4H\), taking a partition
maximizing \(w_\pi\) in \eqref{paircount} gives
\begin{equation}\label{onepartition}
    \left(\sum_\tau w_\tau\right)^k
       \le C^{2qk}\sum_\pi w_\pi^{2H}(2q)^{2kz_\pi}.
\end{equation}
We now sum for a fixed \(\pi\). Without the marks the bound
from \eqref{block} is
\[
     d^{-2H l_\pi}M_0^{2q-v} R^v
      =(M_0R)^q\left(d^{-2H}M_0/R\right)^{l_\pi}.
\]
The factor in parentheses is at most \(d^{1-2H}r^2\).
This pays for the at most \(6l_\pi\) marks in larger blocks.

For the remaining marks form a graph on the blocks, joining
two different blocks if some two of their indices have
covariance exceeding \((2q)^{-20}\). If \(u\) pair blocks
meet an edge, they account for at most \(2u\) further marks.
Take a forest in which at least \(u/2\) of these pair blocks
have a parent, and no larger block has a parent. Indeed in
components containing larger blocks start from all of them,
and in any other nontrivial component start from one pair.
Specify one witnessing edge of indices for each parent relation.

Sum the variables of the children before those of the parents.
In a pair with a parent the index witnessing the edge has at
most \((2q)^{40} N/n\) choices, by the second part of
\eqref{block}. The other index still sums at cost \(R\).
Thus each such pair gains a factor
\[
              \frac{(2q)^{40}N}{n M_0}
                          \le \frac{(2q)^{40}}{d\sqrt r}.
\]
A child has two choices of its
own index and \(2q\) of its parent's index. Summing over
forests with \(j\) children thus costs at most
\(2^{2q}(4q)^j\), which is absorbed along with the marks by
\eqref{room}, since \(u\le 2j\). We have proved
\[
   \sum_{\xi_1,\ldots,\xi_{2q}\in F'}
             w_\pi^{2H}(2q)^{2kz_\pi}
                           \le C^{2q}(M_0R)^q .
\]
Finally expand \(\E |T_x|^{2q}\). The \(k\) independent
averages give the \(k\)-th power of the same real joint
moment. Apply \eqref{onepartition}, summing over at most
\((2q)^{2q}\) choices of \(\pi\). After taking the root we
obtain \(A (C K)^k q (M_0 R/(Nb))^{1/2}\), as desired.
\end{proof}

We use this moment bound to return from a prescribed set of
rows to a list of frequencies. The following estimate serves both to prove
Lemma~\ref{refinement} and to shorten the first lists.
We first introduce a polynomial which will also be used in
Section~\ref{est}. Write \([m]=\{1,\ldots,m\}\). For integers
\(1\le l\le m\) let
\[
 \mathcal B_{m,l}(y)=\sum_{\substack{I\subseteq [m]\\ |I|\ge l}}
             \prod_{j\in I}y_j\prod_{j\notin I}(1-y_j).
\]
This is the probability of at least \(l\) successes for
independent trials of probabilities \(y_j\). We also use it
at arbitrary real arguments. Its expansion at zero starts
in degree \(l\), and \(1-\mathcal B_{m,l}(y)=
\mathcal B_{m,m-l+1}(1-y)\). The sum of the absolute values of its coefficients is at most
\(3^m\). We use this polynomial because at arguments near zero
each term contains many small factors, while near one the same
is true of its difference from one. The terms containing many
independent errors can then be treated by Lemma~\ref{chaos}.

\begin{lemma}\label{inverse}
Suppose \(|X|\le a,\ |f|\le\1_X/\sqrt a,\ W_b(f,F)\ge e^{-P}\)
for \(P\) sufficiently large. Assume \(X\subseteq M\) with
\(M,F\) known. Use the maximizing choice of
Section~\ref{maxchoice} at \(P\), with notation
\(Z,n,\eta,w,t,d\). Suppose that for some \(2\le H\le P\)
and integer \(q\ge1\) we have \(J_{n,H}(Z)\le1/r\) and
\[
 C_0(P+\log(2q))\le\Delta\le\tfrac12\log r,\qquad
 |F|\le br e^{P}.
\]
Here \(C_0\) is a sufficiently large absolute constant.
Require either \(\Delta\le 3C_0 P\) or \(|F|\le br e^{-\Delta}\).
Assume \eqref{room} for \(k=16H\), or just \(d\ge1,\ d^{2H-1}\ge r^2\)
if \(q=1\). Then a list meeting \(Z\) in at least \(cn\)
points has size and cost bounded respectively by
\begin{equation}\label{return}
     ae^{C P}+|M|e^{-q\Delta/4},\qquad
     C(L+d P\log(2+|M|/n)).
\end{equation}
In particular it costs \(O(d L P)\).
\end{lemma}
\begin{proof}
Use the draws of Section~\ref{moments} for \(z,Z\).
Write \(a_\xi=\sqrt b\,\Real(Vz)_\xi\). Average
\(\lceil C_1 dP\rceil\) draws to obtain \(\widetilde a\),
so that \(\Prob(|\widetilde a_\xi-a_\xi|>v)\le
2\exp(-cC_1 P v^2)\).
Fix a small absolute \(\gamma>0\), to be chosen below. Set
\[
       F'=\{\xi\in F:|\widetilde a_\xi|\ge t/2\},
       \qquad G'=\{\xi\in F':|\widetilde a_\xi-a_\xi|\le\gamma\}.
\]

With probability close to one
\[
 |F'|\le M_0=br e^{-\Delta},\qquad
 w_1=b^{-1}\sum_{\xi\in G'}a_\xi^2\ge w/2,\qquad
 b^{-1}\sum_{F'\setminus G'}a_\xi^2\le e^{-100 C_0 P}.
\]
Indeed at most \(64b\) coordinates have \(|a_\xi|\ge1/8\),
and the others are retained with probability at most
\(e^{-200 C_0 P}\) for large \(C_1\). This gives the size
bound when \(\Delta\le 3C_0P\). Otherwise the bound is
immediate from \(F'\subseteq F\) and \(|F|\le br e^{-\Delta}\).
The other assertions follow by Markov since
\(\sum_\xi a_\xi^2\le b,\ t\ge 1/2\) and the probability
of an error larger than \(\gamma\) is at most \(e^{-200 C_0P}\)
by increasing \(C_1\).

The first average determines \(F'\). The subset \(G'\)
depends also on the unknown values \(a_\xi\). Our aim is to
estimate
\[
           v_0=b^{-1/2} V^*(\1_{G'}\widetilde a).
\]
On \(G'\), \(|a_\xi|\ge t/4\) and the two values agree in sign
and are within a factor two in modulus. Therefore
\begin{equation}\label{signal}
 \Real\langle z,v_0\rangle\ge w_1/2,\qquad
 \|v_0\|_2\le2\sqrt{w_1},\qquad
 \frac1{\sqrt n}\sum_{x\in T}|v_0(x)|
                  \lesssim w_1(|T|/n)^{1/4}\quad(T\subseteq Z).
\end{equation}
The last bound follows from \eqref{spread}, since the vector
inside \(V^*\), after division by \(\sqrt b\), has \(\ell^1\) norm at
most \(8w_1\sqrt b/t\).

We now fix the first average satisfying the three estimates
above. Independently of it and of one another, choose
\(p=16H-1\) new averages, each of \(\lceil8d\rceil\)
copies of \(B\). Denote these by \(A_i\), so
\(A_i(\xi)=a_\xi+X_i(\xi)\).
On \(F'\) compute
\[
 Y_\xi=\widetilde a_\xi
       \mathcal B_{p,8H}\big((A_i(\xi)/\widetilde a_\xi)_{i=1}^p\big)
       =\sum_I c_I(\xi)\prod_{i\in I} X_i(\xi)
\]
and put \(Y=0\) elsewhere. Only the analysis uses the
expansion. We first set aside \(U_0=\{\xi\in F': |a_\xi|>
2|\widetilde a_\xi|\}\). On this event \(|a_\xi|>1/2\),
and the conditional second moment of \(Y_\xi\) is at most
\([C(1+|a_\xi|)]^{C p}a_\xi^2\) since
\(|\widetilde a_\xi|\ge 1/4\) and \(\E X_i^2\le1\).
The event has probability at most \(2e^{-c C_1P a_\xi^2}\).
As \(p\le16P\), by increasing \(C_1\) we may therefore
require \(\|\1_{U_0}Y/\sqrt b\|_2\le e^{-10P}\) except
with probability \(1/100\).

On \(G'\) expand at one. For \(|I|<4H\) at least \(4H\)
factors \(1-a_\xi/\widetilde a_\xi\) occur in the error.
Each has modulus at most \(4\gamma\). Thus
\[
 |c_I-\1_{\{I=\varnothing\}}\widetilde a_\xi|
           \le C^p(4\gamma)^{4H}|a_\xi|\le e^{-300H}|a_\xi|
\]
for \(\gamma\) sufficiently small. By independence the error
\(g\) from these terms divided by \(\sqrt b\) has
\(\E\|g\|_2^2\le e^{-400H}w_1\) conditional on the first
average. Require \(\|g\|_2\le e^{-100H}\sqrt{w_1}\).
As \(|G'|\le16bw_1/t^2\), we have
\(\|g\|_1\le 4e^{-100H}w_1\sqrt b/t\), and \eqref{spread}
gives
\[
      n^{-1/2}\sum_Z |V^*g|\le12e^{-100H}w_1 .
\]
On \(F'\setminus(G'\cup U_0)\) expand at zero. At least one
factor \(a_\xi/\widetilde a_\xi\) remains in each low degree
term, so \(|c_I|\le C^p |a_\xi|\) there. The squared norm
bound on \(F'\setminus G'\) makes their total error in norm
after division by \(\sqrt b\) at most \(e^{-10P}\) with
probability close to one.

For degrees at least \(4H\) on \(F'\setminus U_0\) we have
\(|c_I|\le C^p\). Conditional on the first average these
coefficients and the set are fixed. The inequalities in
\eqref{room} at \(k=16H\) imply those for every smaller
degree used here, and \(M_0=br e^{-\Delta}\ge b\sqrt r\).
By \eqref{high} (or \eqref{simplemoment} for \(q=1\)) the
\(2q\)-norm of the sum of these terms after applying
\(b^{-1/2} V^*\) at
each point is at most
\[
 C^p q e^{-\Delta/2}/\sqrt n\le e^{-\Delta/3}/\sqrt n .
\]
The probability of exceeding \(e^{-10P}/\sqrt n\) is at most
\(e^{-q\Delta/2}\). By Markov we can require at most
\(|M|e^{-q\Delta/4}\) exceptional points in \(M\) and
\(ne^{-q\Delta/4}\) in \(Z\), simultaneously with the
previous bounds.

Give a dyadic \(w'_1\in[w_1,2w_1)\) and take the set on
\(M\) where \(|b^{-1/2} V^*Y|\ge w'_1/(20\sqrt n)\).
Besides the exceptions this has size \(O(n/w_1)\) by the
norm bounds. The contribution of \(v_0\) on the exceptional
part of \(Z\) to its pairing with \(z\) is \(o(w_1)\) by
\eqref{signal}. On the remaining missed points it is at
most \(w'_1/20+12e^{-100H}w_1+3e^{-10P}<w_1/4\).
It follows from the last bound in \eqref{signal} that the
selected set contains at least \(cn\) elements of \(Z\).

To count the choices, allow every value of the first average
satisfying the stated estimates. The conditional probability of
the remaining requirements is bounded below by a positive
absolute constant. Thus the same holds for all the requirements
together. Here \(n=|Z|\) by the maximizing choice, so each
pair \((x,\omega)\in M\times\mathcal U\) has probability at
most \(1/n\), and no additional outcome is needed.
Once \(M,F\), the parameters of the lemma, \(n\) and the
dyadic threshold \(w'_1\) are given, the tuple of draws
determines \(F'\), the polynomial \(Y\) and the selected
subset of \(M\). No knowledge of \(Z\) or \(G'\) is required.
Apply \eqref{menu} to the \(O(dP)\) independent choices,
allowing also the \(O(P+1)\) possible dyadic thresholds and
\(O(L)\) bits for \(n\). This proves \eqref{return}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{refinement}]
Write \(a\) for the size parameter in that lemma and
\(P_0\) for its list exponent. Put \(b=Na/u^2,\ D=ab/N\).
By \eqref{momenttail}, \(D\ge e^{C'P_0-Q}\).
Lemma~\ref{kernel} supplies \(F\) of size at most
\(b e^{C_2 P_0}\) at cost \(O(DLe^{-2P_0})\), retaining
at least half the specified squared mass. Indeed use its
upper sets down to the dyadic level just below \(u/a\), and
sum the missed annuli. Use Lemma~\ref{inverse} with
\(f_x=c_x\1_E(x)/\sqrt a,\ P=Q+1,\ H=2,\ q=1,\)
\(\Delta=C'P_0/8,\ r=\exp(2\Delta)\).
The maximizing set has \(n\ge ae^{-4P}\), hence
\(J_{n,2}(Z)\le e^{12P-C'P_0}\), and \(d=(n/a)D\).
Thus the hypotheses hold for \(C'\) sufficiently large.
In more detail, we use the second alternative
\(|F|\le bre^{-\Delta}\). It holds when \(C'\ge8C_2\), since
\(re^{-\Delta}=e^{C'P_0/8}\) and the constant \(C_2\) of
Lemma~\ref{kernel} does not depend on \(C'\). Moreover
\(d\ge e^{C'P_0-5Q-4}\) by the bounds for \(n\) and \(D\),
so that \(d\ge1\) and \(d^3\ge r^2\).
The resulting set has size at most \(ae^{O(Q)}\) and
meets \(E\) in \(w\ge cn\) points. In particular its size
is at most \(we^{O(Q)}\). The cost in \eqref{return} is
\(O(L+d QP_0)\). Both the first term and the cost of \(F\)
are \(O(dLe^{-P_0})\) by the lower bounds on \(n\) and \(D\).
Since \(d=na/u^2\) this gives the required cost. Finally
\(d\ge1/4\) by \eqref{eta}, so \(w\gtrsim u^2/a\).
\end{proof}

\section{Using both sides of the transform}\label{two}
We return to Proposition~\ref{normalized}. Lemma~\ref{small}
settles the case \(\log D\le\sqrt Q\). For larger \(D\)
Lemma~\ref{first} gives a list of size \(a(2D)^{O(Q)}\).
We must replace the factor \((2D)^{O(Q)}\) by \(e^{O(Q)}\)
without increasing the order of the cost. We will first show
that it suffices to shorten the list on the other side of the
Fourier transform, one height at a time.

Put \(B=\log(2L)\), and suppose \(\log D>\sqrt Q\). Make the maximizing
choice in Section~\ref{maxchoice} for \(F=G\).
For the remainder of the proof write \(\alpha_\xi=\Real(Vz)_\xi\)
and \(Y=\{\xi:\sqrt b|\alpha_\xi|\ge t\}\).
Recall that \(w=\sum_Y \alpha_\xi^2\ge e^{-2Q}\),
\(n/a=\eta\ge e^{-4Q}\), and \(d=\eta D\). In particular
\(\log d\ge(\log D)/4\) by \eqref{eta}. Our aim is to cover
\(cn\) points of \(Z\) by a list of size \(ne^{O(Q)}\)
and cost \(O(dLQ)\).
If \(10^6b>N\), then \(n\lesssim d\) and we can specify \(Z\)
itself. Otherwise apply Lemma~\ref{first} with parameters
\(n,10^6b,30Q\). Let \(Z'\) be the intersection of its list
with \(Z\). The cost is \(O(dLQ)\), and
\(z_0=z\1_{Z\setminus Z'}\) satisfies \(W_{10^6 b}(z_0)\le e^{-30Q}\).
The list has size at most \(nd^{C Q}\).
Put \(z'=z-z_0\). Remove from \(Y\) the points with
\(|(Vz_0)_\xi|>|\alpha_\xi|/4\), losing at most \(16 e^{-30Q}\)
of the mass \(w\).

For \(i\ge0\) put \(T_i=2^it\) and let \(Y_i\) be the set of
remaining points with \(T_i\le\sqrt b|\alpha_\xi|<2T_i\).
Keep \(Y_i\) if \(\sum_{\xi\in Y_i}\alpha_\xi^2\ge w/(100(i+1)^2)\).
For a retained interval put
\[
 l=|Y_i|,\quad T=T_i,\quad
 \gamma=T\sqrt{l/b},\qquad Q_i=Q+\lceil\log(2+i)\rceil .
\]
Thus
\begin{equation}\label{gamma}
      \frac{w}{400(i+1)^2}\le\gamma^2\le w,\qquad
      nl/N=d\gamma^2/T^2 .
\end{equation}
There are \(O(\log d)\) intervals and \(Q_i\le Q+O(B)\).
For every subset of \(Y_i\) of size \(l/100\) or more the
inner product of \(Vz'\) with the vector of corresponding
signs of \(\alpha_\xi\) divided by \(\sqrt l\) has real part
at least \(3\gamma/400\).

We may enclose all but \(l/100\) points of \(Y_i\) for
\(O((d/T^2)L Q_i)\) bits. Use Lemma~\ref{first} for
\(V^*\) with parameters \(l,\ 10^6 n/\gamma^2,\ 40Q_i\).
If at least \(l/100\) points are missed, the preceding
inner product is at most \(\gamma/1000+e^{-20Q_i}\) by
splitting at \(\gamma/(1000\sqrt n)\), which is impossible.
This first list has size at most \(l d^{C Q_i}\). For
\(T>(\log d)^2\) use instead a single uniform estimate for
\(Vz'\) to accuracy \((\log d)^2/(4\sqrt b)\) by
Lemma~\ref{predictlemma} on its given list. This costs
\(O(dLQ)\). The points above twice this tolerance in the
estimate number \(O(b)\) and contain the required points at
all these heights.

For the remaining intervals we need the following assertion.
We first show how it completes the proof of
Proposition~\ref{normalized}, and then prove it in
Sections~\ref{part}--\ref{balance}.
\begin{lemma}\label{both}
For each retained \(T_i\le(\log d)^2\) a list containing
at least \(l/2\) points of \(Y_i\) can be given for
\(O((d/T_i^2)(i+1)^4LQ_i)\) bits. Its size is at most
\begin{equation}\label{tinysize}
 \begin{cases}
 l e^{O(Q)}, & Q\ge100B,\\
 l\exp(B^C), & Q<100B,\quad d>\exp(L^{1/6}),\\
 l\exp(L^{1/4}), & Q<100B,\quad d\le\exp(L^{1/6}).
 \end{cases}
\end{equation}
\end{lemma}
The last line already follows from the first list since
\(Q_i=O(B)\) there. The next sections treat the other two
cases. In each case the total cost is \(O(dLQ)\) by
\(\sum (i+1)^4 Q_i/T_i^2\lesssim Q\).
Let \(F\) be the union of the lists on the transform side.
Since \(\sum l\le b/t^2\), the same bounds hold for
\(|F|\) with \(l\) replaced by \(O(b)\).
Let \(g\) be the restriction of \(\alpha_\xi\) to the retained
points on \(F\). Then
\[
 \|g\|_2^2\ge w/10,\quad \|g\|_2^2\le w,\quad
 \|g\|_1\le w\sqrt b/t,\quad
 \Real\langle z',V^*g\rangle\ge 3w/40 .
\]

Indeed the initial discard loses at most \(16e^{-30Q}\)
and the small intervals less than \(w/50\). Keeping half
the points in each remaining interval retains at least an
eighth of its mass. For \(Q\ge100B\) use \eqref{easy} with
\(T_0=t\) and the original \(z\), replacing \(w/4\) by \(w/10\)
and decreasing the error and test thresholds by a fixed factor.
This gives the required conclusion.

Suppose \(Q<100B\). If \(d\le\exp(L^{1/6})\), put \(Z''=Z'\).
Otherwise we will show in Section~\ref{est} that for another
\(O(dLQ)\) bits we may restrict \(Z'\) to a set \(Z''\)
on a list of size at most \(n\exp(2L^{1/4})\) with
\[
          \Real\langle z\1_{Z''},V^*g\rangle\ge w/20 .
\]
We explain how to finish with these two lists.
Take \(R=4w'\sqrt b\), where \(w\le w'<2w\) is dyadic.
Represent \(V^*g\) by the mean of labeled characters on \(F\)
times \(2R/\sqrt N\), as in Lemma~\ref{predictlemma}. The entropy relative
to the uniform law is at most
\(C\log(2+|F|\|g\|_2^2/R^2)\lesssim L^{1/4}\),
by Jensen applied to the sum of squared atom masses.
Take \(\lceil C d L^{1/4}\rceil\) independent draws.
By Hoeffding and Markov, with probability at least \(1/2\)
the estimate is within \(c w'/\sqrt n\) outside at most
\(c^2 w'n\) points of the list for \(Z''\), for a small
absolute \(c>0\). Indeed the error probability per point
can be made at most \(\exp(-10L^{1/4})\).

In fact the draws can
be specified for \(O(L+d L^{1/2})\) bits. For completeness,
round the target values to a mesh of spacing \(cw'/(10\sqrt n)\)
and double the tolerance in the test. There are at most
\(\exp(O(NL))\) rounded tests. By the log-sum inequality,
a test with success probability at least \(1/2\) has success
probability at least \(\exp(-C d L^{1/2})\) under uniform
draws, using additivity of relative entropy. A fixed collection
of \(C N^3\exp(C d L^{1/2})\) strings of draws meets all
such tests by the union bound. Give the index in this collection,
allowing three times the original tolerance after rounding.
The collection can be fixed separately for each pair of lists.

On the list for \(Z''\) take the points where the estimated
modulus is at least \(10cw'/\sqrt n\). By unitarity and
the exceptional point count there are \(O(n/w)\) points.
Off these points the contribution to the inner product is at
most \(13cw'+c\sqrt{ww'}\), using Cauchy--Schwarz on the
exceptions. By \eqref{spread} the new list contains at least
\(c'n\) points of \(Z\). Thus \(v\ge c'\eta\). The total cost
is \(O(dLQ)=O(\eta DLQ)\), and \eqref{eta} gives the required
lower bound for \(v\). This finishes the deduction of
Proposition~\ref{normalized} from Lemma~\ref{both}, subject
to the assertion about \(Z''\) proved in Section~\ref{est}.

\section{A partition by additive moments}\label{part}
Fix a retained interval as in Lemma~\ref{both}, and write
\(T=T_i\). We have a list for \(Z'\) and one for \(Y_i\)
containing all but at most \(l/100\) of its points. We want
a shorter list containing at least \(l/2\) points of \(Y_i\).
Recall the quantity \(J_{a,H}(X)=E_H(X)/a^{2H-1}\) from
Section~\ref{maxchoice}. If it is large, we can include
a substantial part of \(X\) on a short list by a direct
argument. If it is small, the moment estimate of
Lemma~\ref{chaos} can be applied. We need to make this
distinction for subsets of \(X\) as well as for \(X\) itself,
since Lemma~\ref{inverse} involves a maximizing subset.
On either side of the transform use \(a\) for the local size
bound and \(X\) for the set in question. The initial lists
have sizes at most \(a d^{C_* Q_i}\) with \(C_*\) absolute.
The same convention will be used for subsets, increasing
\(C_*\) by a fixed factor to allow for changes of scale.
In both ranges \(\log d\gtrsim\sqrt Q\) and
\(Q_i\lesssim(\log d)^2\).

\begin{lemma}\label{cover}
Suppose \(|X|\le a\) and \(X\) is contained in a given list
of size at most \(ad^{2C_*Q_i}\). Let \(1\le r\le d^{2C_*Q_i}\) and
\(H\ge 10^6(1+\log r/\log d)\) be an integer. We can give
a list \(P\) of size \(O(ar)\), costing \(O(d^{1/20}L)\),
so that
\begin{equation}\label{regular}
 J_{a,H}(X\setminus P)\le1/r,\qquad
 J_{|Z|,H}(Z)\le1/r\quad
 (Z\subseteq X\setminus P,\ |Z|\ge a d^{-2\cdot10^{-5}}).
\end{equation}
\end{lemma}
\begin{proof}
Let \(P_0\) be the initial list. Set \(\delta=10^{-4}\).
If the second assertion fails for a subset \(Z\) of size \(n\),
then \(n\ge ad^{-\delta}\). Write
\[
 p_\xi=n^{-1}\sum_{x\in Z\cap P_0} e(-x\xi/N),\qquad
 J_{n,H}(Z\cap P_0)=\frac nN\sum_\xi |p_\xi|^{2H}.
\]
Since \(\sum|p_\xi|^2\le N/n\), the terms with
\(|p_\xi|\le d^{-\delta}\) contribute at most
\(d^{-\delta(2H-2)}\le1/(4r)\). For some dyadic
\(\lambda\ge d^{-\delta}/2\), \(\lambda\le1/2\), we have
\[
        |\Gamma|\gtrsim N/(nr\lambda^4),\qquad
        \Gamma=\{\xi:\lambda< |p_\xi|\le2\lambda\}.
\]
Indeed \(\sum_\lambda (2\lambda)^{2H}\lambda^{-4}\lesssim1\).

Choose phases \(\omega_\xi\) making \(\omega_\xi p_\xi\)
nonnegative. The function
\[
      G(x)=|\Gamma|^{-1}\sum_{\xi\in\Gamma}
                            \omega_\xi e(-x\xi/N)
\]
has modulus at most one, sum of real parts on \(Z\cap P_0\)
at least \(\lambda n\), and squared norm at most \(Cnr\lambda^4\).
Thus at least \(\lambda n/2\) points there have real part
at least \(\lambda/2\). Estimate \(G\) on the known set \(P_0\)
using the mean of
\[
      O\big(\lambda^{-2}\log(2+|P_0|/(n\lambda^2))\big)
\]
independent samples. One may represent \(G/2\) by a random
character times \(0,\pm1,\pm\mathrm i\), by splitting the real
and imaginary parts of each phase, and then double the average
to estimate \(G\). Each draw costs \(O(L)\).
By Hoeffding and expectation we can attain error at most
\(\lambda/8\) except at \(\lambda^2 n/100\) points of \(P_0\).
The set there where the estimated real part is at least
\(3\lambda/8\) therefore has size \(O(nr\lambda^2)\) and
contains at least \(c\lambda n\) points of \(Z\).
Repeat on the remaining points until the second bound holds.
The sum of the successive \(\lambda n\) is \(O(a)\), giving
the required total size. At most \(O(d^{2\delta})\)
removals are needed, each costing at most
\(C d^{2\delta} L(1+Q_i\log d)\) including the counts and
parameters, since \(|P_0|/n\le d^{2C_*Q_i+\delta}\).
These costs are admissible. Finally, if a
remainder of size \(n\) violates the first bound, then
\((n/a)^{2H-1}>1/r\), hence \(n/a>d^{-2\cdot10^{-5}}\).
It would violate the second bound as well.
\end{proof}

Since \(E_H\) is monotone in the set, both bounds in
\eqref{regular} are inherited by every subset of
\(X\setminus P\), with the same size bound \(a\).

We will use Lemma~\ref{cover} at successive values \(r_j\)
doubling from \(r_0\ge1\). The \(j\)th piece consists of the
points in the remaining set which belong to the list supplied
at \(r_j\). Remove this piece before proceeding to \(r_{j+1}\).
At the first \(j\) with \(ar_j\ge |P_0|\) take all remaining
points as the \(j\)th piece, using \(P_0\) itself. The lists through \(j\)
have total size \(O(ar_j)\), and the tail after \(j\)
satisfies \eqref{regular} at \(r_j\). The number of indices
is \(O(1+Q_i\log d)\). All covers together cost \(O(d^{1/10}L)\).

We now prove the first line of \eqref{tinysize}.
Suppose \(Q\ge100B\). Write \(X=Z'\) and let \(Y_*\) consist of the points of \(Y_i\)
on its first list. Use \(f=z'\) and \(g_\xi=\operatorname{sgn}(\alpha_\xi)/
\sqrt l\) on \(Y_*\), zero elsewhere. Thus the size bounds
are \(n,l\) and the pairing on any subset of \(Y_*\) of size
at least \(l/3\), with the full \(f\), has real part at least
\(\gamma/4\). Partition both sets as above with \(r_0=1\)
and \(H(r)=\lceil 10^6(1+\log r/\log d)\rceil\).
One may take piece zero empty since \(r_0=1\).
Write \(M_1=O(1+Q_i\log d)\) for a common bound for the
number of indices. The assumption \(Q\ge100B\) will be used
to bound \(\log(2q)\) in the moment estimate below and to
absorb the loss \(\log M_1\) when we choose one pair of pieces.

Here is the estimate used in this range. In local notation
suppose \(X_1\) on a known list of size \(a_1d^{C_*Q_i}\)
satisfies \eqref{regular} at \(r\) with size bound \(a_1\).
For \(r=1\) this follows by choosing all but one entry of an
additive relation, since the last entry is then determined.
Suppose
\[
 |f_1|\le\1_{X_1}/\sqrt{a_1},\quad
 W_{b_1}(f_1,F)\ge e^{-P},\quad |F|\le b_1 r e^P,
 \qquad d^{1/2}\le D_1=a_1b_1/N\le d^2 ,
\]
with \(P=C Q_i\). Here we fix \(C\) large enough that
\(P\ge H(r)\) for \(r\le d^{2C_*Q_i}\) and that the lower
bound for the mass obtained below is at least \(e^{-P}\).
Then we can give a list of size \(a_1e^{O(P)}\) meeting
\(X_1\) in \(v a_1\) points, \(v\ge e^{-O(P)}\), for \(O(vD_1 L P)\)
bits. Here \(F\) is given.

Indeed, use the maximizing choice with proportion \(\eta_1\).
If \(\eta_1<d^{-10^{-5}}\) use \eqref{easy}. The factor
\(4\sqrt{\eta_1}\) absorbs the extra \(\log d\) in
\(\log r\le 2C_*Q_i\log d\). The same conclusion follows
from \eqref{easy} if \(\log r\le 4C_0 P\), where \(C_0\)
is the constant in Lemma~\ref{inverse}. Otherwise take
\(q=\lceil(P\log d)^2\rceil,\ \Delta=2C_0P\) there.
We have \(\log(2q)\le P\) since \(Q\ge100B\), and
\(\log(2q)=o(\log d)\) as \(Q_*\) increases.
The local product on the maximizing set is at least \(d^{0.49}\).
These facts and the formula for \(H(r)\) imply \eqref{room},
since \(H(r)\log(2q)=o(\log d+\log r)\).
The exceptional term in \eqref{return} is at most \(a_1\),
which proves the estimate. The case \(b_1>N\) also follows
by giving \(X_1\) itself.

We now apply the preceding estimate successively to \(X\)
or to \(Y_*\). Each time we remove the points of the set
under consideration which belong to the new list. Stop when
at least \(l/2\) points of \(Y_i\) have been covered. Before that time
at least \(l/3\) points of \(Y_*\) remain. If the covered
portion of \(X\) pairs with the remaining \(g\) to modulus
at least \(\gamma/8\), split \(V^*g\) on its accumulated
list at height \(\gamma/(100\sqrt n)\), using the remaining
\(g\). The squared mass above this height is
\(\gtrsim\gamma^2\). Apply \eqref{easy} on this list to
the maximizing choice for the remaining \(Y_*\), with
\(a_1=l,\ b_1=10^4 n/\gamma^2\).
The accumulated list here has size \(ne^{O(Q)}\), as
verified below. We cover \(vl\) new points of \(Y_*\), with
\(v\ge e^{-O(Q)}\),
at cost \(O(v(d/T^2)LQ)\).

Otherwise the two remainders have pairing of modulus at least
\(\gamma/8\). Write \(f_j,g_j\) for the restrictions to
remaining points in piece \(j\), and use subscripts \(\ge j\)
or \(>j\) for the corresponding sums. To exploit \eqref{regular} we pair each piece on one side
with the union of the pieces of larger index on the other,
including equal indices just once. Since the two sums below
add to the remaining inner product, at least one sum in
\[
 \sum_j\langle V f_{\ge j},g_j\rangle+
 \sum_j\langle f_j,V^*g_{>j}\rangle
\]
has modulus at least \(\gamma/16\).
In the first sum entries with \(|V f_{\ge j}|<
\gamma/(100\sqrt l)\) contribute at most \(\gamma/100\)
in all, since the supports of the \(g_j\) are disjoint.
Thus if this sum is large, for some \(j\) the squared mass
of \(V f_{\ge j}\) on that piece above the cutoff is
\(\gtrsim\gamma^2/M_1^2\ge e^{-C Q_i}\).
Apply the estimate just proved with
\(a_1=n,\ b_1=10^4 l/\gamma^2,\ r=r_{j-1}\),
and \(F\) the lists through \(j\) on the other side.
The second sum gives exactly the reverse estimate, using
\(a_1=l,\ b_1=10^4 n/\gamma^2,\ r=r_j\).
Both products equal \(10^4d/T^2\). The lists used as \(F\)
have the required sizes since adjacent \(r_j\)'s differ by two.

The proportions removed from \(X\), measured relative to
\(n\), sum to at most one. Similarly the proportions removed
from \(Y_*\), relative to \(l\), sum to at most one. Thus the
total cost is \(O((d/T^2)LQ)\). Giving the choice of set,
index and case, together with the parameters of each step,
takes \(O(L)\) bits per step and is covered by the same bound,
since \(v\ge e^{-O(Q)}\) and in each use of the maximizing
choice the local product times \(v\) is bounded below by an
absolute constant. Lists on the first side come
only from the two sums above, each covering at least
\(ne^{-O(Q)}\) new points. Their union therefore has the asserted
size. This also bounds the size and number of the lists given
on the second side by \(le^{O(Q)}\) and \(e^{O(Q)}\)
respectively. This proves the first line of \eqref{tinysize}.

\section{Shortening the two lists}\label{est}
It remains to prove the middle estimate in \eqref{tinysize}.
Here \(Q<100B\) and \(d>\exp(L^{1/6})\), so that any fixed
power of \(B=\log(2L)\) is \(o(\log d)\). The argument at
the end of the preceding section loses a factor of \(M_1^2\)
in the lower bound for the squared mass, where \(M_1\) is
the number of pieces in the partition. When \(Q\) is small
we can no longer absorb \(\log M_1\) in \(O(Q_i)\).

We first give two estimates for a single pair of sets.
The first is useful when the two lists have comparable sizes
relative to the sizes of the sets. The second allows us to
take advantage of a saving already obtained on one of the
lists. We will see in Section~\ref{balance} how to sum these
estimates without the dependence on \(M_1\).

Fix a retained interval and take \(H=\lceil C_H Q_i\rceil\),
with \(C_H\) large enough for Lemma~\ref{cover} throughout
the range \(1\le R\le d^{2C_*Q_i}\). Write \(J_a(X)=J_{a,H}(X)\).
On the two sides we use size bounds \(a,b\) satisfying
\(d^{1/2}\le D_1=ab/N\le d^2\). By the size factor of a list
we mean its cardinality divided by the corresponding size
bound. Both initial factors are at most \(d^{2C_*Q_i}\).
Below, to say that \eqref{regular} holds on \(X\) at \(R\)
means that \(J_a(X)\le1/R\) and \(J_{|Z|,H}(Z)\le1/R\) for
\(Z\subseteq X\) with \(|Z|\ge ad^{-10^{-5}}\). We only
need this weaker cutoff in the last two sections. More generally
the proofs allow any integer \(H=O(B)\) with
\(H\ge10^6(1+\log R/\log d)\) at the values of \(R\) used.

\begin{lemma}\label{near}
Let \(|X|\le a\), \(d^{1/2}\le D_1=ab/N\le d^2\),
\(1\le R\le d^{2C_*Q_i}\), and suppose \eqref{regular} holds
on \(X\) at \(R\) with \(H\) as above. Take \(H\le P=O(B)\)
sufficiently large. Put \(s_0=P^{C_3}\), where \(C_3\ge3\)
is fixed, and assume \(\log R\ge20s_0\). Suppose we are given
a list containing \(X\) of size at most \(aR e^{2s_0}\)
and a set \(F\) of size at most \(bR e^P\), and that
\[
         |f|\le\1_X/\sqrt a,\qquad W_b(f,F)\ge e^{-P}.
\]
There is a list meeting \(X\) in \(v a\) points, \(v\ge e^{-CP}\),
of size at most \(a e^{CP}+aR e^{-4s_0}\)
and cost \(O(v D_1 L P)\).
If \(|F|\le bR\exp(-B^4)\) and \(\log R\ge 10B^4\),
the list for \(X\) can be the whole group and the output
has size at most \(ae^{CP}\). In this case we omit
\(s_0\) and the condition \(\log R\ge20s_0\).
\end{lemma}
\begin{proof}
Use Lemma~\ref{inverse} with \(r=R\) and with \(M\) the given
list for \(X\). Since \(|M|\le N\), the logarithm in
\eqref{return} is at most \(L\). The maximizing set has
\(n/a\ge e^{-4P}>d^{-10^{-5}}\) and local product at
least \(d^{0.49}\). In the first case take
\(q=\lceil e^P\rceil,\ \Delta=3C_0P\). The exceptional
term in \eqref{return} is at most \(aR e^{-4s_0}\) since
\(P\) is sufficiently large depending on the fixed power
\(C_3\). In the second take \(q=\lceil L\rceil,\ \Delta=B^4\).
The exceptional term is then less than one even on the whole
group. In both cases \eqref{room} holds since
\(H\log(2q)=O(B^2)=o(\log d)\) and \(H\) is sufficiently
large compared to \(1+\log R/\log d\). The estimates for
\(v\) and for the cost now follow from \eqref{return}.
\end{proof}

We can already justify the assertion about \(Z''\) in
Section~\ref{two}, assuming the middle line of \eqref{tinysize}.
The union \(F\)
there has size at most \(b\exp(B^{C_5})\) for a fixed \(C_5\),
by \(\sum l\le 4b\) and the separate estimate above \((\log d)^2\).
Use Lemma~\ref{cover} on \(Z'\) with size bound \(n\) at
\(R=\exp(B^{C_5+6})\), keeping the covered portion.
Here one may take \(H\) a sufficiently large constant
times \(Q\). Apply the separated case of Lemma~\ref{near}
with parameters \(n,10^6 b,P=CQ\) to the remainder
as long as \(W_{10^6 b}(z_{\rm rem},F)\ge e^{-P}\).
At each step remove from the remainder the points on the
new list and include them in \(Z''\), together with the portion
covered initially. At least \(ne^{-CP}\) points are removed
at each step, and their total number is at most \(n\).
Thus all the lists together have size at most \(n\exp(2L^{1/4})\) and cost \(O(dLQ)\).
The final remainder contributes at most
\(w/(1000t)+e^{-P/2}\sqrt w\) to the pairing with \(g\).
This proves the assertion there about \(Z''\).

The next estimate is used only after a substantial saving
in one of the two list sizes. We need the new saving on the
other side to be larger, so that we can repeat the argument
with the roles of the two sets interchanged. In the following
lemma \(K\) specifies a saving in the cost. Taking fewer draws
increases their typical error by a factor of order \(\sqrt K\).
A large cutoff \(T\) in the convex function below controls
the error in the constant term. We will use the small size of the given list for \(Y\) to
control the terms of high degree. For those of low degree
we only need to retain a large value with positive probability.

\begin{lemma}\label{far}
Suppose \(d^{1/2}\le D_1=ab/N\le d^2\),
\(1\le R\le d^{2C_*Q_i}\) and \(H=\lceil C_H Q_i\rceil=O(B)\)
with \(C_H\) as above. Let \(|X|\le a,\ |Y|\le b\) and
\(|f|\le\1_X/\sqrt a,\ |g|\le\1_Y/\sqrt b\).
Assume \(J_a(X)\le1/R,\ J_b(Y)\le\exp(-B^{C_6})\),
where \(C_6\) is sufficiently large. Suppose we are given
lists containing \(X,Y\) of sizes at most \(ad^{2C_*Q_i}\)
and \(bR e^{-u}\), respectively. For
\[
     0<\delta\le1/2,\quad 1\le K,\qquad
     H+\log(2K/\delta)\lesssim B^2,\qquad
     u\ge (H+\log(2K/\delta))^{C_7},
\]
there is a list \(A\) and a subset \(X'\subseteq X\cap A\)
satisfying
\begin{align}
 |\langle V(f\1_{X\setminus X'}),g\rangle|&\le\delta,\notag\\
 |A|&\le a\exp(B^{C_8})+aR e^{-8u},
          &\text{cost}&\lesssim D_1 L/K .\label{farcon}
\end{align}
The constants \(C_6,C_7,C_8\) can be fixed independently of
\(u,R\). Only \(A\) is specified. The choice of \(X'\)
is for the pairing estimate.
\end{lemma}

\begin{proof}
We first obtain a list containing a positive proportion of
\(X\) by estimating the gradient of a convex function. We
then apply this estimate to successive pieces of \(X\), using
the available saving in the size of the list for \(Y\) at
each step.

Write \(F\) for the given list for \(Y\). Suppose first that
the list for \(X\) has size at most \(aR e^{2u}\). We will
show how to cover a part of \(X\) at the required cost
whenever the remaining pairing is large. In this first step we use
\(\beta\) for a lower bound on the modulus of the pairing
and \(K'\ge1\) in place of \(K\). We assume
\[
 H+\log(2K'/\beta)=O(B^2),\qquad
 u\ge(H+\log(2K'/\beta))^{C_9}.
\]
Put
\[
 p=2H+3,\quad M=\exp(Cp^2)K'/\beta,\quad T=M^{10},\qquad
 \tau=e^{-Cp^2}\beta^{p+1}.
\]
We claim that a list containing at least \(e^{-Cp^2}\beta^2 a\)
points of \(X\) can be given at cost \(O(pD_1 L/K')\), with
size at most
\begin{equation}\label{firstfar}
                 a\exp(B^{C_{10}})+aR e^{-40u}.
\end{equation}
Here and below all powers on \(B\) are fixed. Constants denoted
by \(C_p\) below are bounded by
\((Cp)^{Cp}\), and \(c_p\) can be taken at least \((Cp)^{-Cp}\).
We may take the coefficient of \(p^2\) in \(\log M\)
larger than the one in \(\log(1/\tau)\).

Replacing \(g\) by its real or imaginary part leaves one
pairing of modulus at least \(\beta/2\). Multiply \(f\)
by a scalar of modulus one to make this pairing positive.
Thus \(g\) is real and \(\Real\langle Vf,g\rangle\ge\beta/2\).
We will minimize a convex function of \(Vz\) subject to
\[
        |z|\le\1_X/\sqrt a,\qquad
        \Real\langle Vz,g\rangle\ge\beta/4 .
\]
The spare factor of two permits us to delete a few coordinates
of \(f\) and still satisfy the constraint. It will follow that
the gradient at a minimum must be large at many points of \(X\).
We choose the function so that its derivative can be estimated
using independent averages as in Section~\ref{moments}.

Put \(j=(p-1)/2,\ m=j+5p-1\). Use the polynomial of
the proof of Lemma~\ref{inverse} on the diagonal,
\(P_*(x)=\mathcal B_{m,j}(x,\ldots,x)\). Set
\[
 \Phi(0)=0,\qquad
 \Phi'(r)=T^{p-1}r\,P_*(\min(1,r^2/T^2)).
\]
Requiring the first \(j\) successes and using the union bound
give \(x^j\le P_*(x)\le 2^m x^j\) on \([0,1]\). Differentiating gives
\[
  P_*'(x)=m\binom{m-1}{j-1}x^{j-1}(1-x)^{5p-1}.
\]
Thus \(P_*\) is increasing there, and \(1-P_*\) vanishes to
order \(5p\) at one. This vanishing permits us to estimate
the cutoff from a sample. Monotonicity makes \(\Phi\) convex. By integration
\[
 \Phi(r)\asymp_p r\Phi'(r)
       \asymp_p |r|^2\min(|r|,T)^{p-1},
 \qquad |\Phi'(r)|^2\lesssim_p T^{p-1}\Phi(r).
\]

Start with \(F'=F\). Minimize
\[
    W=\frac1b\sum_{\xi\in F'}\Phi(U_\xi),\qquad
             U_\xi=\sqrt b\,\Real(Vz)_\xi
\]
on the specified compact feasible set. We will delete portions
of \(F'\), always keeping \(|Y\setminus F'|\le b(\beta/100)^2\).
Then the constraint implies
\(b^{-1}\sum_{Y\cap F'}|U_\xi|\ge\beta/5\).
Thus \(c_p\beta^{p+1}\le W\le C_p T^{p-1}\) by Jensen and
unitarity. The gradient in the real inner product is
\[
               v=b^{-1/2}V^*(\1_{F'}\Phi'(U)).
\]
For every feasible \(z'\) we have
\(\Real\langle v,z'\rangle\ge\Real\langle v,z\rangle\ge W\).
Consequently
\begin{equation}\label{many}
 \#\{x\in X:\sqrt a\,|v_x|\ge 4\tau\}
               \ge c\beta^2 a
\end{equation}
for sufficiently large \(C\). Otherwise zero out those
entries of \(f\). Its inner product with \(V^*g\) changes by
at most \(\sqrt c\,\beta\), leaving a feasible vector whose
inner product with \(v\) has modulus at most \(4\tau<W\).

There is one difficulty with applying Lemma~\ref{chaos}
to the estimate of the gradient. That lemma requires a product
of at least \(2H\) centered averages. For the terms of lower
degree we will need a bound for the additive energy of the set
of \(\xi\) on which \(|U_\xi|\) is appreciable. The hypothesis
of the lemma gives such a bound for \(Y\), whereas we are given
only the larger set \(F\). We therefore remove from \(F'\)
sets of large additive energy, checking that they contain very
few points of \(Y\).

More precisely, fix \(C_{11}\) and put
\(E=\{\xi\in F': |U_\xi|\ge\exp(-B^{C_{11}})\}\).
Given \(C_{12},C_{13}\), there is a list \(P\) requiring
at most \(\exp(B^{O(1)})\) bits such that
\[
 E_H(E\setminus P)\le b^{2H-1}\exp(-B^{C_{12}}),\qquad
          |P\cap Y|\le b\exp(-B^{C_{13}}),
\]
provided \(C_6\) in the lemma is sufficiently large. Indeed
\(|E|\le b\exp(2B^{C_{11}})\). As long as the energy is too
large apply the proof of Lemma~\ref{cover} to the entire
remainder of size \(n\) with \(r=(n/b)^{2H-1}\exp(B^{C_{12}})\).
Use the full group and uniform approximation by Hoeffding.
The normalized character sum cutoff can be \(\exp(-B^{C'})\)
for a sufficiently large fixed \(C'\), since
\(\log r\le4H B^{C_{11}}+B^{C_{12}}\). Also
\(n\ge b\exp(-B^{C_{12}})\). Thus the number of lists, their
costs, \(1/\lambda\), and \(N/(b|\Gamma|)\) in that proof
are at most \(\exp(B^{O(1)})\), independently of \(C_6\).
On each list the true phased mean \(G\) there satisfies
\(\Real G\ge\lambda/4\). For its intersection \(Z\) with \(Y\),
Jensen gives
\[
           N E_H(Y)\ge |\Gamma|(\lambda |Z|/4)^{2H}.
\]
This proves the deletion assertion by taking \(C_6\) last.

If the sum defining \(W\) on \(P\) is greater
than \(M^{-200p}\), delete \(P\) from \(F'\) and minimize again.
This lowers the minimum by at least \(M^{-200p}\) by testing the
old minimizer. In the last application also delete \(P\), keeping
the old minimizer and writing \(F''=F'\setminus P\).
There are at most \(1+C_p T^{p-1}M^{200p}\) applications, so
\(C_{13}\) can be fixed to ensure the stated loss on \(Y\) throughout.
The last deletion changes the gradient in squared norm by
\(O_p(T^{p-1}M^{-200p})\). All the deletions cost \(\exp(B^{O(1)})\)
bits. Only the lists removed from \(F\) need to be specified.
In particular \(F''\) is determined before any of the random
choices below. We need not specify the minimizing vectors.

Use the draws from Section~\ref{moments} on \(X\) with size
parameter \(a\), product \(D_1\), and vector \(z\). Form
independent averages of \(m_0=\lceil D_1/K'\rceil\) draws,
the first denoted by \(w\), the others by \(A_i=U+X_i\)
for \(0\le i\le 2m\). They cost \(O(pD_1 L/K')\), since
\(\log K'=O(B^2)=o(\log D_1)\). Fix a coordinate \(\xi\) and
suppress the subscript \(\xi\), so that \(U\) is the common
mean of these averages at this coordinate. By Hoeffding's
inequality \(\Prob(|w-U|>t)\le2\exp(-ct^2/K')\), and similarly
for \(|X_i|\). Put \(c_*=\max(T,|w|)\).
On \(F''\) compute
\begin{equation}\label{poly}
  \widetilde Y = T^{p-1} A_0\,\mathcal B_{m,j}
   \left(\left(\frac{A_{2i-1}A_{2i}}{c_*^2}\right)_{i=1}^m\right)
    = \sum_{I\subseteq\{0,\ldots,2m\}} c_I\prod_{i\in I}X_i .
\end{equation}
Use zero off \(F''\). The coefficients in the expansion are
fixed given \(w\). To bound the constant term put \(z_0=|w-U|/T\).
If \(c_*=\max(T,|U|)\) it is exactly \(\Phi'(U)\). Otherwise
the two arguments \(U^2/c_*^2\) and \(\min(1,U^2/T^2)\)
are both within \(2z_0+z_0^2\) of one. Thus
\[
 |c_\varnothing-\Phi'(U)|\le C^p |U| T^{p-1}
                  z_0^{5p}(1+z_0)^{2m}.
\]
For \(k=|I|\ge1\) expansion at zero gives
\begin{equation}\label{coeff}
 |c_I|\le C^p T^{p-1}(1+z_0)^{2m+1},\qquad
 |c_I|\le C^p |U|^{p-k}\quad (|U|\le1,\ k<p).
\end{equation}
Indeed \(|U|/c_*\le1+z_0\), and each monomial before
expansion has degree at least \(2j+1=p\). To see the first
bound, a monomial of degree \(2h+1\) contributes the factor
\(|U|^{2h+1-k}/c_*^{2h}\le(1+z_0)^{2m+1}\).
The tail bound gives \(\|z_0\|_v\le C\sqrt{vK'}/T\) for
all \(v\ge1\). In particular for \(v\le 800\),
\(\|c_I\|_v\le C_p T^{p-1}\) if \(k\ge1\).
The constant term has squared error in expectation at most
\[
   C_p |U|^2 T^{2p-2}(C\sqrt{pK'}/T)^{10p}
              \le |U|^2 M^{-50p}.
\]
Here \(T=M^{10}\) and \(K'\le M\). Sum over the coordinates,
using \(\sum|U_\xi|^2\le b\), and include the last deletion.
For the nonconstant terms we consider separately \(1\le k<2H\)
and \(k\ge2H\). In the former range discard the coefficients
at \(|U|< \exp(-B^{C_{11}})\). By \eqref{coeff} and independence of the
averages the expected squared norm discarded after inversion is
at most
\[
      C_p(1+K')^{2H} \exp(-2(p-2H)B^{C_{11}})\, b^{-1}\sum_\xi |U_\xi|^2.
\]
Take \(C_{11}\) large enough that this is at most \(M^{-100p}\).
Denote the sum of the remaining terms of degrees \(1,\ldots,2H-1\)
after inversion by \(R_*\), and the sum for \(k\ge2H\) by \(S\).
We have
\begin{equation}\label{expand}
 b^{-1/2}V^*\widetilde Y = v+R_*+S+e_0,\qquad
 \E\|e_0\|_2^2\lesssim_p M^{-50p},\qquad
 \E\|R_*\|_2^2\le M^{Cp} .
\end{equation}
The last estimate follows from \eqref{coeff}, since for
\(1\le k<2H\) the coefficients have second norm at most \(C_p T^{p-1}|U|\).

We first show that, for every \(x\) counted in \eqref{many},
\begin{equation}\label{survive}
             \Prob\{\sqrt a\, |v_x+(R_*)_x|\ge 2\tau\}\ge c(p)>0 .
\end{equation}
First fix \(w\). Since the \(X_i\) are independent and
centered, the conditional mean of \(\sqrt a(v_x+(R_*)_x)\)
at this stage is \(\sqrt a\,v_x\). Now fix \(X_0,X_1,\ldots,X_{2m}\)
in order. At each stage the conditional mean is given by the
monomials in which all the factors have been fixed. The
change in the mean when we fix \(X_i\) is linear in \(X_i\),
since each index occurs at most once in a monomial. Thus,
given the preceding choices, the change is a sum of \(m_0\)
independent centered variables. Except with probability
\(O(pN e^{-cL^4})\), \(w-U\) and the already exposed \(X_i\) are bounded
by \(L^2\sqrt{K'}\) everywhere by the tail bound.
Whenever the preceding choices satisfy these bounds, the
increment is
\[
   \sqrt{\frac{a}{bN}}\sum_{\xi\in E\setminus P}
        d_\xi X_i(\xi),\qquad |d_\xi|\le D_*=(CpML)^{Cp}.
\]
The bound follows by expanding the low degree terms and
is independent of the energy cutoff \(C_{12}\).

Let \(\Delta\) be one summand from one draw, including the
factor \(1/m_0\). Before centering it is a sum of two expressions
of the form
\((D_1/(bm_0))\omega'\sum d_\xi e(\pm y\xi/N)\),
where \(|\omega'|\le1\) and \(y\) denotes the drawn point.
Using the bound \(1/a\) on each point mass and expanding the
\(2H\)-th power gives
\[
  m_0\E|\Delta|^{2H}
   \le C_p m_0(K'/b)^{2H} D_*^{2H}
                    (N/a) E_H(E\setminus P)
   \le C_p (K')^{2H-1} D_*^{2H}\exp(-B^{C_{12}}).
\]
Centering changes only the constant. Take \(C_{12}\) large enough
that this is at most \(\nu^{2H}\), where
\(\nu=\tau/(10(2m+1))\). This specifies the order of the
choices in the deletion above.

If \(Z\) is the centered increment with variance \(\sigma^2\),
then \(\E|Z|^4\lesssim \sigma^4+\nu^4\). Indeed expansion
gives a bound \(C(\sigma^4+m_0\E|\Delta|^4)\), and splitting
at \(\nu\) gives \(m_0\E|\Delta|^4\le\nu^2\sigma^2+\nu^4\).
For any current value \(\zeta\) of modulus at least \(2\tau\),
the second moment of \(\zeta+Z\) is \(|\zeta|^2+\sigma^2\) and
the fourth moment is at most a constant times its square.
Paley--Zygmund therefore gives conditional probability at
least \(c/p^2\) of retaining a fraction \(1-1/(4(2m+1))\) of
\(|\zeta|\). Explicitly, with \(\kappa=1/(4(2m+1))\),
\[
 \Prob\{|\zeta+Z|\ge(1-\kappa)|\zeta|\}
 \ge\big(1-(1-\kappa)^2\big)^2
     \frac{(\E|\zeta+Z|^2)^2}{\E|\zeta+Z|^4}\ge c\kappa^2 ,
\]
where we used \(\nu\le|\zeta|\) for the fourth moment.
The initial modulus is at least \(4\tau\), and
\((1-1/(4(2m+1)))^{2m+1}\ge3/4\). Multiplying the
conditional lower bounds and subtracting the probability
that one of the preceding bounds on the averages fails gives
\eqref{survive}, in fact with \(3\tau\) in place of \(2\tau\)
and \(c(p)\ge\exp(-Cp\log(2p))\), independently of \(K'\).
Take \(q=400\) and use \eqref{simplemoment} with \(K'\),
\(M_0=|F''|\), and \(R\) in place of \(r\).
Here \(D_1^{2H-1}\ge R^2\) by the choice of \(H\).
The set \(F''\) was fixed before any draws, and \(w\)
is independent of the \(X_i\). Thus the \(800\)-norm bound
on the random coefficients in \eqref{coeff} suffices.
Summing over at most \(2^{2m+1}\) terms gives
\[
 \sup_x\|\sqrt a S_x\|_{800}
       \le (CpM)^{Cp}(|F''|/(bR))^{1/2}
       \le (CpM)^{Cp}e^{-u/2}.
\]
By Markov's inequality and the choice of \(C_9\), the
probability that \(\sqrt a|S_x|>\tau/4\) is at most
\(e^{-100u}\) for each \(x\).

On the given list for \(X\) select the points where
\(\sqrt a |b^{-1/2}(V^*\widetilde Y)_x|\ge\tau\). Let \(n_1\) denote
the number selected and \(n_2\) the number of these in \(X\).
By \eqref{many}, \eqref{expand} and \eqref{survive},
\[
 \E n_2\ge \rho a,\qquad \rho=e^{-C p\log(2p)}\beta^2 .
\]
Indeed the expected number lost to \(e_0\) is at most
\(C_p a M^{-50p}/\tau^2\), which we can absorb by the choice
of the constant in \(M\). The norm estimates for \(v,R_*,e_0\)
and the pointwise estimate for \(S\) give
\(\E n_1\le aM^{Cp}+aR e^{-98u}\), since
\(\tau^{-2}=e^{O(p^2)}\beta^{-2p-2}\le M^{Cp}\).
Since \(n_2\le a\), the probability that \(n_2\ge\rho a/2\)
is at least \(\rho/2\). The probability that
\(n_1>4\E n_1/\rho\) is at most \(\rho/4\). This proves
\eqref{firstfar} with the asserted number of points of \(X\).

We now dispense with the extra bound \(aR e^{2u}\) on the
given list for \(X\).
Put \(R_j=R\exp((2^j-1)u)\), \(u_j=2^j u\).
At step \(j\) take out a piece with list of size \(O(aR_{j+1})\)
by \eqref{regular}, leaving \(J_a\le1/R_{j+1}\).
Stop with the entire remaining set whenever its initial list
suffices, in particular if \(R_{j+1}\) exceeds the permitted
range. In that case we need the moment bound only at \(R_j\). The piece has \(J_a\le1/R_j\) and the given list
on the other side has size at most \(bR_j e^{-u_j}\).
There are \(O(B+1)\) steps. On the piece use the preceding
argument repeatedly, removing the points of the piece
on the new list each time, with
\[
 \beta_j=\delta/(4(j+1)^2),\qquad
 K'_j=K\exp(Cp^2)\delta^{-2}(j+1)^8.
\]
Stop as soon as the modulus of its remaining pairing is at
most \(\beta_j\). At most \(e^{Cp^2}\beta_j^{-2}\)
applications occur, with the constant in \(K'_j\) chosen
larger. Since \(p=2H+3=O(B)\) and \(j=O(B+1)\),
\[
 H+\log(2K'_j/\beta_j)
   \lesssim H^2+\log(2K/\delta)+\log(j+1)=O(B^2).
\]
Taking \(C_7\) sufficiently large in terms of \(C_9\) ensures
\(u_j\ge(H+\log(2K'_j/\beta_j))^{C_9}\) at every step, by
\(u_j=2^ju\). The costs sum to \(O(D_1L/K)\), since the
factor \(p\) in the cost per application is absorbed in
\(\exp(Cp^2)\) and the remaining series is \(O(\sum_j(j+1)^{-4})\).
The covers cost \(O((B+1)d^{1/20}L)\), which is admissible
as \(D_1\ge d^{1/2}\) and \(\log K=O(B^2)=o(\log d)\).
The first terms of \eqref{firstfar}
sum to \(a\exp(B^{C_8})\) after enlarging the fixed power,
and the second terms sum to at most \(aR e^{-8u}\)
since \(R_j\le R e^{u_j}\). Take \(A\) to be the union
of these lists and \(X'\) the union of the sets removed.
A list for one piece may contain points in a different piece.
We include such points in \(X'\) only if they are removed
when treating that piece. The remaining pairing is
bounded by \(\sum_j\beta_j\le\delta\), proving the lemma.
\end{proof}

\section{Summing the costs for two sets}\label{balance}

We now have to sum over the pieces of the partition in
Section~\ref{part}. We first show that if two restrictions
have a large inner product then, on at least one of the two
sets, we can give a short list accounting for a substantial
part of this inner product. We may apply this assertion in
either order since all the preceding estimates hold for
\(V\) and \(V^*\).

We specify the order of the choices used here. After fixing
\(C_*\) and then \(C_H\), take \(C_9,C_{10}\) for the estimate
\eqref{firstfar}. Choose \(C_{11}\) for the truncation,
\(C_{12}\) for the moment of a single draw, and \(C_{13}\)
for the total loss on \(Y\). We may now take \(C_6\) sufficiently
large in the deletion argument, then \(C_7,C_8\) for
\eqref{farcon}. Take \(C_3>2C_7+10\) in Lemma~\ref{near},
then \(C_{14}>\max(C_8,C_3)+3\), and finally
\(C_{15}>\max(C_{14},C_6,C_7)+10\). Put \(R_0=\exp(B^{C_{15}})\).
All powers here are fixed. The depth constant \(C_{16}\) used
below depends only on the lower bound for \(\gamma\) in
\eqref{gamma} and may be fixed at the outset. Constants in
\(O(B)\) and \(O(B^2)\) may depend on these fixed choices.

Call a list small if it has at most \(a\exp(B^{C_{14}})\)
elements on the first side or \(b\exp(B^{C_{14}})\) on the second.

\begin{lemma}\label{cut}
Let \(|X|\le a,\ |Y|\le b\), with given initial lists of sizes
at most \(ad^{2C_*Q_i},bd^{2C_*Q_i}\), respectively. Suppose
\(D_1=ab/N\ge d^{1/2}\) and \(H=\lceil C_HQ_i\rceil=O(B)\)
as in Lemma~\ref{far}. Assume \eqref{regular} holds on \(X\)
at \(R_0\le R\le d^{2C_*Q_i}\), and \(J_b(Y)\le\exp(-B^{C_6})\).
Suppose \(Y\) lies on a given list of size at most \(bR M_1\),
where \(M_1\ge1\). Let \(0<\delta\le1/2\) and assume
\[
 C(H+\log(2M_1/\delta))\le P=O(B),\qquad 10^4D_1/\delta^2\le d^2
\]
with \(C\) sufficiently large. If
\[
 |f|\le\1_X/\sqrt a,\quad |g|\le\1_Y/\sqrt b,\qquad
 |\langle Vf,g\rangle|\ge\delta,
\]
we can specify a small list \(A\) for \(O(D_1LP/\delta^2)\)
bits with the following property. There are \(U\subseteq X\)
and \(W\subseteq Y\) such that
\[
       |\langle V(f\1_U),g\1_W\rangle|\ge\delta/2
\]
and either \(U\subseteq A\) or \(W\subseteq A\), according
to the side on which the list is given. The description of \(A\)
need not identify \(U\) or \(W\).
\end{lemma}
\begin{proof}
We first shorten the list for \(X\). If it is still too large
we shorten the list for \(Y\) and then the one for \(X\) again.
Each such pair of steps doubles the saving in the logarithm of
the size of the first list. We keep the restrictions of \(f,g\)
on the sets covered at each step, controlling the change in
their pairing.

Put \(s_0=P^{C_3}\). Since \(R\ge R_0\), we have
\(J_a(X)\le1/R\le\exp(-B^{C_6})\) and \(\log R\ge20s_0\)
for sufficiently large \(N\). Split \(X\) by Lemma~\ref{cover}
at \(R e^{s_0}\), using the whole initial list if this exceeds
its size factor. In the latter case there is no second piece,
so we never need the lemma outside its stated range. The
first piece has a list of size
at most \(aR e^{2s_0}\). While its remaining pairing exceeds
\(\delta/32\) in modulus, use Lemma~\ref{near} with the
given list for \(Y\) and \(b'=10^4 b/\delta^2\).
Indeed splitting at \(1/\sqrt{b'}\) gives
\(W_{b'}(f_{\rm rem},F)\ge c\delta^2\), where \(F\)
is the given list. The local product after this change
is \(10^4D_1/\delta^2\), which is in the required range.
If a list contains \(va\) new points, its cost is
\(O(vD_1LP/\delta^2)\). Since \(\sum v\le1\) and each
\(v\ge e^{-CP}\), the costs sum to \(O(D_1LP/\delta^2)\)
and at most \(e^{CP}\) lists are needed. Together they
have size at most \(a\exp(B^{C_{14}-2})+aR e^{-3s_0}\).

For the second piece use Lemma~\ref{far} with
\(R e^{s_0}\), \(u=s_0/2,\ \delta/32\) and \(K=1\).
The new list has size at most \(a\exp(B^{C_8})+aR e^{-3s_0}\).
The subsets removed on the two pieces thus have joint
pairing with \(g\) within \(\delta/16\) of the original
one. Use their union for \(U\) and put \(W=Y\). The union of
the two lists contains \(U\). It can also contain other
points of \(X\), which is why the lemma is stated for
restrictions.

If the list is small we are done. Otherwise its size is at
most \(aR e^{-s_0}\). We show that two applications of
Lemma~\ref{far} replace a bound \(aR e^{-s}\) by
\(aR e^{-2s}\), unless we obtain a small list in the process.
Start with \(s=s_0\). We specify each intermediate list in
the order it is obtained, since it is part of the given data
for the next application. Unless a small list is obtained,
the two steps of round \(j\) give successively
\[
 \begin{array}{c|cc|c}
     &\text{list size for }X&\text{list size for }Y&
       \text{change in pairing at this step}\\ \hline
  \text{first step}& aR e^{-s} & bR e^{-s/3}&\delta/(100(j+1)^2)\\
  \text{second step}&aR e^{-2s}& bR e^{-s/3}&\delta/(100(j+1)^2).
 \end{array}
\]
The entries are upper bounds. Only the last list is used in
the conclusion.
Apply Lemma~\ref{cover} to the other side at \(R'=R e^{-s/2}\)
and retain the covered part. On the remainder apply
Lemma~\ref{far} in reverse with \(R'\), \(u=s/2\),
tolerance \(\delta/(100(j+1)^2)\) and \(K=(j+1)^2\)
at round \(j\ge1\). The union is of size at most
\[
              b\exp(B^{C_{14}-2})+C b R e^{-s/2}.
\]
If this is small stop. Otherwise this list has size at most \(bR e^{-s/3}\).
The first side still has \(J_a\le1/R\) by restriction.
Apply Lemma~\ref{far} to this side with \(R,\ u=s/3\)
and the same tolerance and \(K\). Its output is small or
has size at most \(aR e^{-2s}\). Thus we can double \(s\)
and continue. At each use of Lemma~\ref{far} we retain precisely
the restriction supplied by that lemma, together with any
portion set aside by \eqref{regular} in the same step.
The pairing changes by at most the indicated tolerance.
The inequality \(R'\ge1\) follows from \(R e^{-s}>1\)
when the first list is still too large. All low energy
conditions persist by restriction with the same size bounds.
The lower bound on \(u\) in Lemma~\ref{far} holds by the
choice of \(C_3\) and doubling. The procedure stops after
\(O(B+1)\) rounds, since \(2^js_0\) eventually exceeds
\(\log R=O(Q_i\log d)\). Including the intermediate lists,
the subsequent costs sum to
\(O(D_1L\sum_{j\ge1}(j+1)^{-2})\), as the \(O(B+1)\) covers
cost only \(O((B+1)d^{1/20}L)\). The total change in
the pairing is at most
\(\delta/16+2\sum_{j\ge1}\delta/(100(j+1)^2)<\delta/2\).
\end{proof}

We apply this lemma to give the lists in \eqref{tinysize}.
Return to a retained interval \(i\), with \(T\le(\log d)^2\)
and \(d>\exp(L^{1/6})\).
Use \(X=Z'\) and let \(Y_*\) consist of the points of \(Y_i\)
on its given list. Take \(f=z'\) and
\(g_\xi=\operatorname{sgn}(\alpha_\xi)/\sqrt l\) on \(Y_*\),
zero off it. The original size bounds are \(n,l\).
We will remove points from either set by giving lists.
Once at least \(l/2\) of \(Y_i\) are covered we stop.

A difficulty is that the lemma may give the new list on
either set. A list containing very few points may still account
for much of the pairing, so counting the points removed does
not give a useful bound for the total cost. We use Grothendieck's
inequality to choose a probability measure on each set once
and for all.

For any multipliers of modulus at most one on the two sets,
the modulus of the pairing after multiplication is at most
\(Cw/\gamma\). In fact \(\gamma|g_\xi|\le |\alpha_\xi|\)
on \(Y_i\), so applying \eqref{spread} to the product of
\(\gamma g\) and the second multiplier gives this bound.
The factorization form of Grothendieck's inequality
(see Pisier \cite{pisier}) gives probability
measures \(\pi,\nu\) on the two sets such that
\begin{equation}\label{groth}
       |\langle V(f\1_U),g\1_W\rangle|
           \le C(w/\gamma)\sqrt{\pi(U)\nu(W)}
               \quad (U\subseteq X,\ W\subseteq Y_*).
\end{equation}
For precision, apply the inequality to the matrix
\(V_{\xi x} f_x\overline{g_\xi}\). The usual vector form
implies the factorization by separation. Indeed for any
finite family of pairs of functions \(u_j,v_j\), phases
make the pairings nonnegative, and their sum is at most
the Grothendieck constant times the scalar bound times
\(\|\sum|u_j|^2\|_\infty^{1/2}\|\sum|v_j|^2\|_\infty^{1/2}\).
Bound the product by half the sum of the two squared norms
of the vectors at their maximizing points. Separation on
the two probability simplices gives a common pair of measures
for the resulting additive inequalities, since a nonnegative
weighted sum of any finite family obeys the same bound.
Reciprocal rescaling of the two functions gives the product
form. These measures are used only to estimate the sum of
the costs.

Use Lemma~\ref{cover} successively on each side at \(R_j=2^j R_0\)
up to the first \(R_j\) exceeding both initial list factors.
At this final index take all remaining points on the initial
lists. Write \(X_j,Y_j\) for the pieces removed, using \(Y_j\)
here only as an index for the partition within the fixed
interval. Their accumulated lists have sizes \(O(nR_j),O(lR_j)\).
There are \(O(LB)\) indices and the total cost is
\(O(d^{1/5}L)\). Put \(X_0\) on the first list of covered
points, and cover on the second side all pieces through
the largest \(R_j\le R_0^3\). If the procedure has not stopped,
all remaining points on the second side satisfy \eqref{regular}
at some \(R\ge R_0^3/2\). Below, whenever we obtain a small
list, remove all the remaining points of the corresponding
set which lie on it. The accumulated list
on the first side will have size at most \(n R_0^2\), as
verified below.

At any stage before stopping, the uncovered portion of
\(Y_*\) has size at least \(l/3\). Its pairing with the full
\(f\) has real part at least \(\gamma/4\).
If its pairing with the covered first side has modulus
at least \(\gamma/8\), use the separated case of
Lemma~\ref{near} for \(V^*\), with \(a=l,\ b'=10^4 n/\gamma^2\),
\(P=C Q_i\), using the accumulated first list. Indeed the
pairing gives \(W_{b'}\ge c\gamma^2\) on that list, and
the separation follows from \(R_0^3/2\) versus \(R_0^2\).
If the new list meets the remaining second side in \(v l\)
points its cost is \(O(v(d/T^2)L Q_i)\), and \(v\ge e^{-C Q_i}\).
The sum of these costs has the required bound.

Otherwise the two remainders have pairing of modulus at
least \(\gamma/8\). Instead of selecting one of the individual
pieces as in Section~\ref{part}, we group consecutive pieces.
We want to use a smaller size bound each time we subdivide.
To this end give index \(j\) the weight
\[
       (|X_j|/n+|Y_j|/l+\pi(X_j)+\nu(Y_j))/4 ,
\]
using the sets before any removals and taking missing pieces
to be empty. These weights are fixed and sum to at most one.
Choose an index so that the weights strictly below and
strictly above it are each at most half the total. This divides
the indices into three intervals, the middle one consisting of
the chosen index. Repeat on the two outer intervals.

At depth \(h\) there are at most \(2^h\) intervals still to
be divided, each of weight at most \(2^{-h}\). When dividing
an interval take the six ordered pairs of distinct subintervals
and also pair the middle index with itself. These seven products
cover the square of the interval except for the two outer
squares to be subdivided next. More explicitly, write \(f_I\)
for the restriction of the current remainder of \(f\) to the
pieces with indices in \(I\), and use \(g_J\) similarly. Let
\(\mathcal P_h\) be the pairs taken at depth \(h\) and
\(\mathcal I_h\) the intervals still to be divided at that depth.
For any stopping depth \(h_0\), bilinearity gives
\[
 \langle V f_{\rm rem},g_{\rm rem}\rangle
   =\sum_{h<h_0}\ \sum_{(I,J)\in\mathcal P_h}
          \langle V f_I,g_J\rangle
      +\sum_{I\in\mathcal I_{h_0}}\langle V f_I,g_I\rangle .
\]
Indeed each division replaces one square by the seven indicated
products and the two outer squares. Empty intervals contribute
zero.

Put \(m_h=\min(1,4\cdot 2^{-h})\) and
\(\theta_h=c\,2^{-h/10}\) with small fixed \(c\).
On each side of any of these pairs the normalized cardinality
and the measure are at most \(m_h\).
For a sufficiently large fixed \(C_{16}\) we may stop at depth
\(\lceil C_{16}\log_2 L\rceil\). By unitarity each unfinished
square contributes at most \(m_h\), and there are only \(O(LB)\)
nonempty squares, while \(\gamma\ge L^{-C}\)
by \eqref{gamma}. Taking \(C_{16}\) large, the unfinished squares together
contribute less than \(\gamma/32\). Consequently for one
pair of intervals at some depth \(h\) the pairing of the
current remainders has modulus at least
\(m_h\gamma\theta_h\). Otherwise their sum is bounded by
\(\sum_h 7\cdot2^h m_h\gamma\theta_h<\gamma/16\), in
addition to the unfinished squares.

We may assume that the higher indices come first by
interchanging \(V\) and \(V^*\) if necessary. Let \(j\)
be the least index of the first interval. Its pieces lie
in the remainder after \(j-1\), while those of the other
interval lie on the lists through \(j\). This also holds
when the two intervals consist of the same index. Use the size
bounds \(m_h n,m_h l\) in the appropriate order and divide
both vectors by \(\sqrt{m_h}\).
Here \(j\ge1\) since the pieces of index zero have already
been removed. The first set satisfies \eqref{regular} at \(R_{j-1}\),
with the subset cutoff there adjusted from the original
scale if necessary. More explicitly, use cutoff
\(d^{-2\cdot10^{-5}}\) in constructing the partitions.
Since \(d>\exp(L^{1/6})\) and \(m_h\ge L^{-C_{16}-1}\),
we have \(m_hd^{-10^{-5}}\ge d^{-2\cdot10^{-5}}\) for
large \(L\), which gives the required cutoff at the new size. For the bound at the new denominator,
each set has at least \((\gamma\theta_h)^2\) times its
new size bound by unitarity, so we can apply the estimate
at the actual cardinality and increase the denominator.
The low energy conditions follow on both sides since
\(R_{j-1}\ge R_0\) and both tails start after index zero.
Also \(m_h^{-1}\le L^{C_{16}+1}\), so the original list
factors \(d^{C_*Q_i}\) become at most \(d^{2C_*Q_i}\).
The value \(R_{j-1}\) is within this range by the stopping
rule for the partition.

Apply Lemma~\ref{cut} with
\(\delta=\gamma\theta_h,\ M_1=C/m_h\), and \(P=C'(Q_i+h)\).
The product before the change of threshold is
\(m_h^2 d\gamma^2/T^2\), and after it the product is a
constant times \(m_h^2d/(T^2\theta_h^2)\), within the
required margins. We obtain a list on one side at cost
\[
       C(d/T^2)L (Q_i+h) m_h^2\theta_h^{-2}.
\]
The restrictions furnished by the lemma have pairing in
the original normalization at least
\(m_h\gamma\theta_h/2\) in modulus. Let \(\mu\) be the
\(\pi\)-measure of the new points covered if the list is on
\(X\), and the \(\nu\)-measure if it is on \(Y_*\). The
measure of the restriction on the other set is at most
\(m_h\). Hence by \eqref{groth} and \eqref{gamma},
\[
 \frac{m_h\gamma\theta_h}2\le C\frac w\gamma\sqrt{\mu m_h},
 \qquad
 \mu\gtrsim m_h\theta_h^2\gamma^4/w^2
      \gtrsim m_h\theta_h^2/(i+1)^4 .
\]
Thus the cost divided by the newly covered measure is at most
\[
       C(d/T^2)L (i+1)^4(Q_i+h)m_h\theta_h^{-4}
                 \lesssim (d/T^2)L (i+1)^4 Q_i .
\]
Each point is removed at most once and each measure has
total mass one. Thus \(\sum\mu\le2\). Also, each \(\mu\)
is at least a fixed inverse power of \(L\), since
\(h\le\lceil C_{16}\log_2 L\rceil\). In the earlier case
when Lemma~\ref{near} was applied directly we covered a
fraction \(v\ge e^{-CQ_i}\) of the size bound \(l\) each
time. As \(Q_i=O(B)\), both procedures together require at
most a fixed power of \(L\) lists.
This verifies the bound for the accumulated first list since
\(R_0\) dominates the small list factors. The accumulated
second list has size \(l\exp(B^C)\). The stopping condition
must be reached, and the indices of all intervals and cuts,
and the counts needed in the descriptions, cost at most
\(L^{C}\) in total, absorbed by \(dL\). Unspecified thresholds
depending on \(\gamma\) can use \(T\) and \(l\), both known
once \(n,i,l\) are given. All choices of list families are
made for these prescribed parameters.

The bound for all the intervals is
\[
 \sum_{i\ge0}(d/T_i^2)L(i+1)^4 Q_i
   \lesssim d L Q ,
\]
since \(t\ge1/2\). This proves the assertion needed in
\eqref{tinysize}, completing the proof of Lemma~\ref{both} and
hence of Proposition~\ref{normalized}. The change of
normalization in Section~\ref{maxchoice} gives
Proposition~\ref{input}. Together with Lemma~\ref{refinement}
and the argument of Sections~\ref{appr}--\ref{sumerrors}
this proves Theorem~\ref{main}.


\begin{thebibliography}{99}
\raggedright
\bibitem{blm}
A.~S.~Bandeira, M.~E.~Lewis and D.~G.~Mixon,
\href{https://doi.org/10.1007/s00041-017-9550-x}{\emph{Discrete uncertainty principles and sparse signal processing}},
J. Fourier Anal. Appl. \textbf{24} (2018), 935--956.

\bibitem{bllmr}
J.~B{\l}asiok, P.~Lopatto, K.~Luh, J.~Marcinek and S.~Rao,
\href{https://arxiv.org/abs/1903.12135}{\emph{An improved lower bound for sparse reconstruction from subsampled Walsh matrices}},
Discrete Anal. (2023), Paper No.~3, 9 pp.

\bibitem{bourgain}
J.~Bourgain, \href{https://doi.org/10.1007/978-3-319-09477-9_5}{\emph{An improved estimate in the restricted isometry problem}},
in Geometric Aspects of Functional Analysis, Lecture Notes in Math.
\textbf{2116}, Springer, 2014, 65--70.

\bibitem{bik}
W.~Burstein, A.~Iosevich and B.~Krause,
\emph{Fourier ratio and restricted isometry via entropic descent},
\href{https://arxiv.org/abs/2609.22568v3}{arXiv:2609.22568v3} (2026).

\bibitem{crt}
E.~J.~Cand\`es, J.~Romberg and T.~Tao,
\href{https://arxiv.org/abs/math/0409186}{\emph{Robust uncertainty principles: exact signal reconstruction from highly incomplete frequency information}},
IEEE Trans. Inform. Theory \textbf{52} (2006), 489--509.

\bibitem{ct}
E.~J.~Cand\`es and T.~Tao,
\href{https://arxiv.org/abs/math/0502327}{\emph{Decoding by linear programming}},
IEEE Trans. Inform. Theory \textbf{51} (2005), 4203--4215.

\bibitem{ctu}
E.~J.~Cand\`es and T.~Tao,
\href{https://arxiv.org/abs/math/0410542}{\emph{Near-optimal signal recovery from random projections: universal encoding strategies?}},
IEEE Trans. Inform. Theory \textbf{52} (2006), 5406--5425.

\bibitem{cgv}
M.~Cheraghchi, V.~Guruswami and A.~Velingker,
\href{https://arxiv.org/abs/1207.1140}{\emph{Restricted isometry of Fourier matrices and list decodability of random linear codes}},
SIAM J. Comput. \textbf{42} (2013), 1888--1914.

\bibitem{hr}
I.~Haviv and O.~Regev,
\href{https://arxiv.org/abs/1507.01768}{\emph{The restricted isometry property of subsampled Fourier matrices}},
in Geometric Aspects of Functional Analysis, Lecture Notes in Math.
\textbf{2169}, Springer, 2017, 163--179.

\bibitem{pisier}
G.~Pisier,
\href{https://arxiv.org/abs/1101.4195}{\emph{Grothendieck's theorem, past and present}},
Bull. Amer. Math. Soc. (N.S.) \textbf{49} (2012), 237--323.

\bibitem{rag}
R.~Raghavan, \emph{Improved bounds for the Freiman--Ruzsa theorem},
\href{https://arxiv.org/abs/2512.11217v2}{arXiv:2512.11217v2} (2026).

\bibitem{rs}
C.~Reiher and T.~Schoen,
\href{https://arxiv.org/abs/2308.10245}{\emph{Note on the theorem of Balog, Szemer\'edi, and Gowers}},
Combinatorica \textbf{44} (2024), 691--698.

\bibitem{rv}
M.~Rudelson and R.~Vershynin,
\href{https://doi.org/10.1002/cpa.20227}{\emph{On sparse reconstruction from Fourier and Gaussian measurements}},
Comm. Pure Appl. Math. \textbf{61} (2008), 1025--1045.
\end{thebibliography}
\end{document}